\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,needspace}
\newcommand{\paperthmname}{Theorem}
\newcommand{\lemname}{Lemma}
\newcommand{\propname}{Proposition}
\title{Generic global rigidity in three dimensions}
\author{Tomohiro Sugiyama}
\date{}
\usepackage[a4paper,hmargin=29mm,top=28mm,bottom=30mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,tikz,fancyhdr}
\usepackage[unicode,hidelinks,pdfusetitle]{hyperref}
\definecolor{ink}{HTML}{183C51}
\definecolor{accent}{HTML}{00675F}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cl}{\operatorname{cl}_3}

\newcommand{\M}{\mathcal M}
\newcommand{\T}{\mathcal T}
\newcommand{\sig}{\sigma}
\newcommand{\ph}{\varphi}
\newcommand{\Tor}{\operatorname{Tor}}
\newtheorem{theorem}{\paperthmname}
\newtheorem{lemma}[theorem]{\lemname}

\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
    {\LARGE\bfseries\color{ink}\@title\par}
    \smallskip
    {\large\@author\par}
  \end{center}}

\AtBeginDocument{%
  \let\article@cite\@cite
  \renewcommand{\@cite}[2]{\mbox{\article@cite{#1}{#2}}}}
\makeatother

\newtheorem{conjecture}[theorem]{Conjecture}
\AddToHook{env/theorem/before}{\Needspace{10\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{6\baselineskip}}
\begin{document}
\maketitle
\begin{abstract}
We give a combinatorial characterization of generic global rigidity in
$\mathbb{R}^3$. Hendrickson's necessary conditions of $4$-connectivity and
redundant rigidity do not suffice, as Connelly showed with the example of
$K_{5,5}$. We prove that $K_{5,5}$ is the only $5$-connected redundantly
rigid graph in three dimensions that is not generically globally rigid.

To eliminate a vertex, delete it and join every pair of its neighbors. We
prove that a graph $G$ on at least five vertices is generically globally
rigid in $\mathbb{R}^3$ if and only if $G$ is $4$-connected, $G\not\cong
K_{5,5}$, and every graph on at least five vertices obtained from $G$ by
zero or more vertex eliminations is redundantly rigid.

We also give an equivalent characterization in terms of thin covers of the
edge set, as proposed by Cruickshank, Jackson, Jordán and Tanigawa. Our
proof yields a deterministic polynomial-time recognition algorithm using
$O(n^2)$ rigidity rank queries on an input with $n$ vertices. Both
characterizations have been formally verified in Lean 4.
\end{abstract}

\section{Introduction}\label{intro}

A bar-and-joint framework in three dimensions may be rigid even when
its bar lengths do not determine the positions of its joints up to
congruence. To see how this can happen, consider a chain of rigid bodies. Two consecutive bodies joined along a common edge
can rotate relative to one another about that edge. Closing the chain into a ring can eliminate all continuous relative motion without
determining the shape of the ring uniquely.

In each graph in Figure~\ref{fig:rings}, consecutive copies of $K_5$
share an edge, and these edges are pairwise vertex-disjoint. Both
graphs are $4$-connected and remain rigid after the deletion of any
one edge. For a generic placement in $\R^3$, the edge lengths determine
the ring of four cliques up to congruence. The ring of six admits a
noncongruent realization with the same edge lengths. This latter
example is due to Jordán, Király and Tanigawa~\cite{JKT}
(see also \cite[Figure~7]{survey}). Each clique has a unique vertex outside the two shared edges. These vertices have degree four and are shown in red. In the ring of six, deleting any one of them leaves a graph in which the removal of a single edge can destroy
rigidity. In the ring of four the graph left after deleting a red vertex is still redundantly rigid. Our criterion tests for such failures of redundant rigidity after
deleting vertices and completing their neighborhoods to cliques.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[scale=.73]
\foreach \x/\k in {0/4,8/6}{
\begin{scope}[xshift=\x cm]
\foreach \i in {1,...,\k}{
\pgfmathsetmacro{\a}{90+360*(\i-1)/\k}
\pgfmathsetmacro{\b}{90+360*\i/\k}
\pgfmathsetmacro{\c}{(\a+\b)/2}
\foreach \r in {1.28,2.18}{
\foreach \s in {1.28,2.18}{\draw[gray!75] (\a:\r)--(\b:\s);}
\draw[gray!75] (\a:\r)--(\c:2.95)--(\b:\r);}
\draw[very thick,blue!75!black] (\a:1.28)--(\a:2.18);
}
\foreach \i in {1,...,\k}{
\pgfmathsetmacro{\a}{90+360*(\i-1)/\k}
\pgfmathsetmacro{\c}{\a+180/\k}
\foreach \r in {1.28,2.18}{\fill[blue!75!black] (\a:\r) circle (2.3pt);}
\fill[red!80!black] (\c:2.95) circle (2.5pt);}
\node at (0,0){$k=\k$};
\end{scope}}
\end{tikzpicture}
\caption{Rings of four and six copies of $K_5$. The heavy blue edges are the shared edges (hinges). Each red vertex belongs to a single clique. The drawings indicate
adjacency only.}
\label{fig:rings}
\end{figure}

\subsection{Local and global rigidity}

Let $G=(V,E)$ be a finite simple graph on $n$ vertices. A framework
$(G,p)$ in $\R^d$ consists of $G$ and a placement $p:V\to\R^d$.
Two placements $p$ and $q$ are \emph{equivalent} on $G$ if
$\|q_i-q_j\|=\|p_i-p_j\|$ for every edge $ij\in E$. They are
\emph{congruent} if the same equality holds for every pair of vertices,
or equivalently if an isometry of $\R^d$ takes $p$ to $q$. A placement
is \emph{generic} if its $dn$ coordinates are algebraically independent
over $\Q$. We say that $G$ is \emph{globally rigid} (or
\emph{generically globally rigid}) in $\R^d$ if, for every generic
$p$, every placement equivalent to $p$ on $G$ is congruent to $p$.
Only $p$ is required to be generic. Gortler, Healy and
Thurston~\cite[Corollary~1.15]{GHT} proved that if a graph fails to be
globally rigid, then every generic placement admits a noncongruent
equivalent placement.

Requiring uniqueness up to congruence only among placements sufficiently
close to $p$ gives \emph{local rigidity}, or simply \emph{rigidity}.
By a theorem of Asimow and Roth~\cite{AR}, for $n\ge d+1$ a graph
is rigid in $\R^d$ if and only if the differential of the squared
edge-length map has rank $dn-\binom{d+1}{2}$ at a generic placement.
Here $\binom{d+1}{2}$ is the dimension of the space of infinitesimal
translations and rotations. We write $r(G)$ for this generic rank
in three dimensions, where the criterion is $r(G)=3n-6$ for $n\ge3$.
For $n=3$, outside the range of the theorem, this follows directly: the three sides of a noncollinear
triangle have independent length differentials, and any missing side
can vary. In general the rigidity matrix is half the differential above.
Its row for $ij$ acts on a velocity assignment $u$ by
$(p_i-p_j)^\top(u_i-u_j)$. Its kernel consists of the infinitesimal
motions. A set of edges is independent if its rows are independent at
a generic placement, and a circuit is a minimal dependent set.
These independent sets define the generic rigidity matroid.

A graph is \emph{redundantly rigid} if it is rigid and remains rigid
after the deletion of any one edge. A graph is $k$-connected if it has more
than $k$ vertices and remains connected upon deletion of any set of
fewer than $k$ vertices.

\subsection{Combinatorial characterizations of rigidity}

The planar rigidity theorem of Pollaczek-Geiringer~\cite{PG} (1927),
rediscovered by Laman~\cite{Laman} in 1970, characterizes rigidity by
an edge count.
A graph on $n\ge2$ vertices is rigid in the plane if and only if it
has a spanning subgraph with $2n-3$ edges in which every set of
$k\ge2$ vertices spans at most $2k-3$ edges. These counts do not imply global rigidity. Two triangles sharing
an edge satisfy these counts, but reflecting one triangle across the
common edge gives a noncongruent realization with the same edge lengths.

Hendrickson~\cite{Hend} proved in 1992 that a globally rigid graph
in $\R^d$ on at least $d+2$ vertices must be $(d+1)$-connected and
redundantly rigid. A separator of at most $d$ vertices permits a
reflection of one side across a hyperplane through the separator.
For the second condition, suppose that removing a bar from a generic
rigid framework makes it flexible. Hendrickson showed that one can
follow a motion of the resulting framework until the ends of the
removed bar regain their original separation in a realization
noncongruent to the original one.

In 2005 Connelly~\cite{Con05} and Jackson and Jordán~\cite{JJ}
established the sufficiency of these conditions in the plane. Together
with the planar rigidity theorem, this gives a combinatorial test for
global rigidity in the plane.

Connelly~\cite{Con91} had shown in 1991 that the conditions are
insufficient in three dimensions. The complete bipartite graph
$K_{5,5}$ is $5$-connected and redundantly rigid, yet a generic
realization is not determined up to congruence by its edge lengths.
This holds for every generic realization by \cite{GHT}.

One can decide global rigidity from a generic placement by a rank
test, but the test involves more than the rank of the rigidity matrix.
In arbitrary dimension, Connelly~\cite{Con05} proved that the existence
of an equilibrium stress matrix of
rank $n-d-1$ at a generic placement suffices for global rigidity
when $n\ge d+2$. Gortler, Healy and Thurston~\cite{GHT} proved the
converse in 2010.
An equilibrium stress assigns symmetric weights $\omega_{ij}$
to the edges so that $\sum_{j\in N_G(i)}\omega_{ij}(p_i-p_j)=0$
at each vertex $i$, where $N_G(i)$ denotes its neighbors. Its matrix
is the weighted graph Laplacian, with off-diagonal entries $-\omega_{ij}$
on edges, zero on nonedges and zero row sums. It annihilates the
constant column and the $d$ coordinate columns, which are independent at a generic placement, so $n-d-1$ is the
largest possible rank at a generic placement.

The problem in three dimensions was to replace this stress test by
conditions on the graph. Simply excluding $K_{5,5}$ from Hendrickson's
conditions does not suffice. In 2016 Jordán, Király and Tanigawa~\cite{JKT} constructed an infinite
family of counterexamples in three dimensions, including the
ring of six cliques in Figure~\ref{fig:rings}. In this ring, deleting
the four endpoints of two consecutive hinges isolates a red vertex.
In contrast, $K_{5,5}$ remains connected after any four vertices are
deleted. This distinction suggests strengthening the connectivity hypothesis. In 2022 Garamvölgyi, Gortler and Jordán~\cite[Question~4.2]{GGJ}
asked whether every $5$-connected redundantly rigid graph in $\R^3$
other than $K_{5,5}$ is globally rigid. Theorem~\ref{five} gives an
affirmative answer. Thus every counterexample to the sufficiency of
Hendrickson's conditions in three dimensions other than $K_{5,5}$
has a separator of order four.

The two rings in Figure~\ref{fig:rings} both have separators of order
four, yet only one is globally rigid. The size of a separator alone therefore cannot decide global rigidity. In their 2025 survey,
Cruickshank, Jackson, Jordán and \mbox{Tanigawa}~\cite[Conjecture~4.9]{survey}
conjectured a characterization in terms of the intersections of the
blocks of a cover of the edge set. They noted that their conjecture would imply
an affirmative answer to the question on 5-connected graphs.
Theorem~\ref{covergeneral} proves the conjecture with the convention
that each block has at least five vertices.

Our approach is to test local rigidity on a family of smaller graphs
obtained by deleting vertices and completing their neighborhoods.
To make these tests combinatorial we need a formula for the generic rank. The three-dimensional
case of Graver's 1991 conjecture~\cite{Graver} asserts that the generic
rigidity matroid in $\R^3$ is the unique maximal abstract $3$-rigidity
matroid. In 2022 Clinch, Jackson and Tanigawa~\cite{CJT} gave a
combinatorial rank formula for the maximal abstract
$3$-rigidity matroid. In 2026 Jackson and
Tanigawa~\cite[Theorem~1.1]{JT} proved Graver's conjecture in dimension
three, so this formula gives the rank of the rigidity matrix at a
generic placement.

We use the rank formula to test redundant rigidity combinatorially
on each graph so obtained with at least five vertices, including $G$
itself. These are precisely the torsos defined below. To prove the sufficiency
of these tests when $G$ is $4$-connected and $G\not\cong K_{5,5}$,
we adapt Jackson and Tanigawa's analysis of infinitesimal motions
on five vertices.

\subsection{The torso criterion}

We work in $\R^3$ from now on. In both rings the four neighbors of
a red vertex form a clique. Deleting the vertex thus preserves all
six distance constraints among its neighbors. Only in the larger ring
does the resulting graph fail to be redundantly rigid. In general,
we preserve these constraints by completing the neighborhood of a
vertex to a clique when we delete it. Our criterion requires redundant
rigidity of $G$ and of every graph on at least five vertices obtained
by successive deletions of this kind.

To see why we complete neighborhoods, consider how to extend a
placement of $B\subseteq V$ that preserves the edge lengths of $G[B]$.
Let $C$ be a component of $G-B$. Write $N_G(C)$ for
the vertices outside $C$ adjacent to at least one vertex of $C$. If a new
placement of $B$ preserves all distances among the neighbors of $C$
in $B$, an isometry takes these neighbors to their new positions.
Applying the same isometry to $C$ preserves the length of every edge
incident with $C$. The isometries can be chosen independently for the
different components. We therefore consider the graph
\[
       \Tor(G,B)=G[B]\ \cup\!
          \bigcup_{C\text{ component of }G-B} K_{N_G(C)\cap B},
\]
called the \emph{torso} of $G$ on $B$ by Marx, O'Sullivan and
Razgon~\cite[Definition~2.5]{MOR}. Here $K_X$ denotes the complete graph
on $X$ and $K_{X,Y}$ the complete bipartite graph with disjoint parts
$X,Y$. We identify a graph with its edge set when convenient.
Every placement equivalent to the restriction of a generic placement
to the torso extends by the isometries above to an equivalent placement
of $G$. Also, every generic placement of $B$ extends to a generic
placement of $G$ by choosing the remaining coordinates algebraically
independent over those on $B$. Thus global rigidity passes to the torso.

For nonempty $B$, the torso is the graph denoted by
$\operatorname{Clique}(G,B)$ in the work of Jordán and
Villányi~\cite[Section~4.2]{JV}. They used the global rigidity of this
graph to give a sufficient condition for a pair in $B$ to be weakly
globally linked in $G$, meaning that for some generic placement the
edge lengths determine the distance between the two vertices.
Our criterion tests the redundant rigidity of these graphs as $B$
varies.

To relate this definition to successive deletions, observe that distinct
$i,j\in B$ are adjacent in the torso if and only if some $ij$-path
has all its internal vertices outside $B$: a path of length one gives
an old edge, and otherwise its interior lies in one component of $G-B$.
Conversely, that component connects any two of its boundary vertices.
Call the deletion of a vertex followed by completion of its neighborhood an elimination.
Thus eliminating $V\setminus B$ in any order gives the torso, since
a step through an eliminated vertex is replaced by a single edge and
each new edge can be expanded back into such a step.

\begin{theorem}[Torso criterion]\label{tor}
Let $G$ be a graph on at least five vertices. Then $G$ is globally rigid
in $\R^3$ if and only if both of the following conditions hold.
\begin{enumerate}
\item $G$ is $4$-connected and $G\not\cong K_{5,5}$.
\item $\Tor(G,B)$ is redundantly rigid for every $B\subseteq V$ with $|B|\ge5$.
\end{enumerate}
\end{theorem}

A graph on at most four vertices is globally rigid if and only if it
is complete, since the edge lengths of a nondegenerate
simplex can be varied independently in a neighborhood of their given values.

In Figure~\ref{fig:torso}, the component outside $B$ has four neighbors in $B$, so the torso contains all six pairs among them.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[scale=.83,pt/.style={circle,draw,fill=white,inner sep=2pt}]
\foreach \x in {0,9}{
\begin{scope}[xshift=\x cm]
\coordinate (a) at (0,0);\coordinate (b) at (3,0);
\coordinate (c) at (3,3);\coordinate (d) at (0,3);
\coordinate (e) at (4.6,1.5);
\draw[thick] (a)--(b)--(e)--(c)--(d);
\ifnum\x=0
\draw[red!70!black,thick] (a)--(1,1.5)--(d) (1,1.5)--(2,1.5) (b)--(2,1.5)--(c);
\node[pt,draw=red!70!black,text=red!70!black,fill=white] at (1,1.5){$x$};
\node[pt,draw=red!70!black,text=red!70!black,fill=white] at (2,1.5){$y$};
\else
\draw[blue!75!black,thick] (a)--(d) (b)--(c) (a)--(c) (b)--(d);
\fi
\foreach \i in {a,b,c,d,e}{\node[pt] at (\i){$\i$};}
\end{scope}}
\draw[->,thick] (5.4,1.5)--(8.1,1.5);
\node at (2.3,-.75){$G$};
\node at (11.3,-.75){$\operatorname{Tor}(G,B)$};
\end{tikzpicture}
\caption{The torso on $B=\{a,b,c,d,e\}$. The neighbors of the component
$\{x,y\}$ are $a,b,c,d$. Two of the six pairs are already edges. Completing this set adds the four blue edges.}
\label{fig:torso}
\end{figure}

For $B=V$ the second condition reduces to redundant rigidity of $G$.
Both rings in Figure~\ref{fig:rings} pass this test, as we first verify.
We then show how a choice of $B\ne V$ distinguishes them.
Number the blue hinges counterclockwise from the top, writing
$h_i=\{2i,2i+1\}$ for $0\le i<k$, with the even vertex on the outside.
The clique $X_i$ consists of $h_i$, $h_{i+1}$ and the red vertex $2k+i$,
with hinge indices taken modulo $k$. For $k=4,6$ the ring has rank
$9k-6=3(3k)-6$, the full rank on $3k$ vertices. Each $K_5$ has rank
nine, and deleting any edge leaves two tetrahedra sharing a triangle,
hence a rigid graph. Thus the ten edges form a circuit: any one row
is spanned by the other nine. Every edge of the ring lies in such a
clique, so deleting it preserves the rank. The rank checks for both rings use nonzero minors at integer
placements, which certify lower bounds on generic rank (see \hyperref[repro]{Formal statements and reproducibility}).

\begin{figure}[htbp]
\centering\begin{tikzpicture}[font=\footnotesize,line join=round,
 link/.style={orange!80!black,line width=1pt},
 hinge/.style={blue!75!black,line width=1.15pt}]
\foreach \p in {0,1,2}{
\begin{scope}[xshift=\p*4.95cm]
\foreach \i in {0,...,5}{
 \pgfmathsetmacro{\a}{90+60*\i}
 \coordinate (o\i) at (\a:1.50);
 \coordinate (u\i) at (\a:.91);
 \coordinate (v\i) at (\a+30:1.94);
 \ifnum\p=0
 \node at (\a:.60) {$h_{\i}$};
 \ifnum\i>0 \node at (\a+30:2.25) {$X_{\i}$};\fi
 \fi
}
\foreach \i in {0,...,5}{
 \pgfmathtruncatemacro{\j}{mod(\i+1,6)}
 \ifnum\i=0 \def\edgecol{orange!85!black}\else\def\edgecol{accent!75}\fi
 \ifnum\numexpr3*\i-\p\relax<0
   \draw[link] (o0)--(u1)--(u0)--(o1);
   \ifnum\p=1 \draw[link] (o0)--(o1);\fi
 \else
   \foreach \s in {u,o}{
    \draw[\edgecol,thin] (\s\i)--(v\i)--(\s\j);
    \foreach \t in {u,o}{\draw[\edgecol,thin] (\s\i)--(\t\j);}
   }
   \fill[red!80!black] (v\i) circle (1.65pt);
 \fi
 \draw[hinge] (u\i)--(o\i);
 \foreach \s in {u,o}{\fill[blue!75!black] (\s\i) circle (1.55pt);}
}
\ifnum\p=0
 \node[orange!85!black] at (116:2.37) {$X_0$};
 \node[left,inner sep=2pt] at (v0) {$12$};
\else
 \node[above] at (o0) {$0$};
 \node[above left,inner sep=3pt] at (o1) {$2$};
 \node at (90:.60) {$1$};
 \node at (150:.60) {$3$};
\fi
\node at (0,-2.43) {\ifcase\p (a) \ifdefined\ringtitle\ringtitle\else Ring of six cliques\fi\or (b) torso $T=G-12$\or (c) $T-e,\ e=\{0,2\}$\fi};
\end{scope}}
\end{tikzpicture}
\caption{Opening the ring at $X_0$. In (a) the red vertex $12$ belongs
only to $X_0$. In (b) four orange edges join the end hinges of the
chain $X_1,\ldots,X_5$. Removing the outer edge $\{0,2\}$ leaves
the three orange edges in (c).}
\label{fig:chain}
\end{figure}

To find a torso that fails the test, take $k=6$ and delete the red
vertex $12$ in Figure~\ref{fig:chain}(a). Its four neighbors
already form a clique, so the torso $T$ on the remaining $17$ vertices
has no added edges. In Figure~\ref{fig:chain}(b) the chain from $h_1$
through $X_1,\ldots,X_5$ to $h_0$ contains all edges of the torso
except the four orange edges between $h_0$ and $h_1$.

Delete $e=\{0,2\}$ as in Figure~\ref{fig:chain}(c). Following
\cite[Section~4.3]{survey}, we bound the rank of the remaining edges
along the chain. The first clique has rank nine. Each of the next four shares a hinge
edge with its predecessor and hence adds at most eight to the rank.
The three remaining orange edges add at most three more. Thus
\[
 r(T-e)\le 9+4(9-1)+3=44<45=3\cdot17-6.
\]
So $T-e$ is not rigid, and $T$ violates the second condition of
Theorem~\ref{tor}.

Here the deleted vertex has just four neighbors. This matters because
a clique on four vertices loses rank upon deletion of an edge, whereas
one on five or more vertices does not. In a $5$-connected graph every component of $G-B$ has at least five
neighbors in $B$ whenever $|B|\ge5$. Otherwise deleting these at most
four neighbors separates the component from a remaining vertex of $B$.
Each edge added in forming the
torso therefore lies in a copy of $K_5$. As we show in the proof of
Theorem~\ref{five}, redundant rigidity then passes from $G$ to all
these torsos. In particular, $K_{5,5}$ passes every torso test and
must be excluded separately. The exclusion concerns only graphs isomorphic to
$K_{5,5}$, not graphs containing it as a proper subgraph. For example, the globally rigid graph $K_{10}$ contains
$K_{5,5}$ as a proper subgraph.

\paragraph{Relation to rigidity rank.}
For a torso $T$ on $m\ge5$ vertices, Theorem~\ref{tor} asks whether
$r(T)=3m-6$ and whether this rank persists after deleting any one
edge of $T$, including an edge added in forming the torso.
Jackson and Tanigawa~\cite[Theorem~1.2]{JT} give the following test
for computing these ranks. An edge set $F$ is independent in the three-dimensional rigidity matroid
if and only if
\[
       \left|\left(\bigcup_{i=1}^{k} K_{S_i}\right)\setminus F\right|\ge k
\]
for every sequence $S_1,\ldots,S_k$ of five-element vertex sets in which
each $K_{S_i}$ contains a pair absent from all the preceding cliques.
The rank $r(F)$ is the maximum cardinality of an independent subset
of $F$. We write $\cl F=\{ij:r(F+ij)=r(F)\}$ for its closure.
The row for $ij$ lies in the row space of $F$ exactly when it vanishes
on the kernel. Thus closure detects distances fixed to first order,
even when the pair is not an edge.

By Jackson and Tanigawa's theorem, we may also apply the cover
formula of Clinch, Jackson and
Tanigawa~\cite[Theorems~4.5 and~6.3]{CJT}. It expresses $r(F)$ in
terms of the maximal cliques of order at least five in $\cl F$,
their overlaps and the edges of $\cl F$ outside these cliques.
In Section~\ref{thin} we use this formula to recover redundant
rigidity from a condition on covers of the original graph.

\paragraph{An obstruction in the original graph.}
The torsos in Theorem~\ref{tor} may contain edges absent from $G$.
Can we recognize global rigidity from covers of $E$ without forming
these torsos? Theorem~\ref{covergeneral} in Section~\ref{thin} gives
such a criterion. For the two rings above, we need only
the following consequence.

Suppose that $G$ is $4$-connected and redundantly rigid and that
$G\not\cong K_{5,5}$. Then $G$ fails to be globally rigid precisely
when its edges can be covered by $k\ge2$ vertex sets $X_1,\ldots,X_k$
of size at least five satisfying the following conditions. Any two
sets meet in at most three vertices, each set meets the union of its
predecessors in at most four vertices, and
\[
         \sum_a(3|X_a|-6)-\sum_{ij:t_{ij}>0}(t_{ij}-1)=3n-6 ,
         \qquad t_{ij}=|\{a:i,j\in X_a\}|.
\]
Each summand $3|X_a|-6$ is the rank of the clique on $X_a$.
The second sum corrects for repeated pairs, including nonedges.

Theorem~\ref{covergeneral} also allows edges to be counted
individually. Since $G$ is rigid, the resulting upper bound on $r(G)$ cannot be below $3n-6$.
At equality, deleting an individually counted edge would lower the
bound by one, contradicting redundant rigidity. Thus only covers of all the edges need be considered here.

Order the cliques of either ring cyclically. Consecutive cliques share
two vertices and the last clique meets the preceding union in four,
so this is an admissible cover. Each block contributes nine and the only repeated pairs
are the $k$ hinges, each counted twice.
For the natural cover of a ring of $k$ cliques, the two sides are
$8k$ and $9k-6$. Equality for $k=6$ certifies the failure of global
rigidity. For $k=4$, the strict inequality $32>30$ rules out only this particular
cover. We prove global rigidity of the smaller ring by vertex elimination below.

The general cover criterion
(Theorem~\ref{covergeneral}) establishes the assertion of
\cite[Conjecture~4.9]{survey} with the minimum block size specified
in \cite[Lemma~4.8]{survey}.
A nontrivial cover attaining equality also explains why the graph fails the stress matrix test.
In Section~\ref{thin} we show that a cover with $k\ge2$ attaining
equality forces every equilibrium stress matrix at a generic placement
to have rank less than $n-4$. In fact, all these matrices have a common
vector in their kernels outside the span of the constant and coordinate columns.

\subsection{Vertex elimination}

The torso criterion appears to require a test for each of exponentially
many vertex sets. We show that it suffices to eliminate one suitably
chosen vertex at a time. Let $G*v$ denote the graph obtained by deleting $v$ and making its
neighbors into a clique. This is the torso on $V\setminus\{v\}$.
By the isometry argument above, global rigidity of $G$ implies global
rigidity of $G*v$. For the converse, two equivalent placements of $G$
may give different distances between neighbors of $v$. Their
restrictions are equivalent on $G-v$ but not on $G*v$, so global rigidity of $G*v$ cannot be applied directly.

In 2015 Tanigawa~\cite[Lemma~4.1]{Tan} proved that in any dimension $d$ the
converse holds if $v$ has at least $d+1$ neighbors and $G-v$ is rigid.
For a generic placement of a rigid $G-v$, the edge lengths leave only
finitely many possibilities for the distances among the neighbors.

\Needspace{16\baselineskip}
For the ring of four cliques in Figure~\ref{fig:eliminate}, eliminate
the eight hinge vertices $0,1,\ldots,7$ in order. At each step the
vertex has at least four neighbors, and its deletion leaves a rigid
graph even before we complete the neighborhood. The four red vertices
form a clique at the end. Applying Tanigawa's lemma in reverse order
proves global rigidity of the ring.
The deletion ranks, in order, are $27,24,21,18,15,12,9,6$:
\texttt{check\_torso.py} certifies the lower bounds by minors, and
after deleting vertex $i$ there are $11-i$ vertices, giving the matching
upper bound $3(11-i)-6$.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[font=\footnotesize]
\foreach \s in {0,1,2}{
\begin{scope}[xshift=\s*4.85cm]
\foreach \i in {0,...,3}{
 \pgfmathtruncatemacro{\a}{90+90*\i}
 \coordinate (o\i) at (\a:1.42);
 \coordinate (u\i) at (\a:.74);
 \coordinate (v\i) at (\a+45:1.96);
}
\ifnum\s=1
 \coordinate (o1) at (-1.43,.57);
 \coordinate (o3) at (1.43,.57);
 \coordinate (u1) at (-.65,.20);
 \coordinate (u3) at (.65,.20);
\fi
\ifnum\s<2
 \foreach \i in {0,...,3}{
  \pgfmathtruncatemacro{\j}{mod(\i+1,4)}
  \ifnum\i<\s\else
   \draw[blue!75!black,very thick] (u\i)--(o\i);
   \foreach \t in {u,o}{
    \draw[ink!55] (\t\i)--(v\i);
   }
  \fi
  \ifnum\j<\s\else
   \foreach \t in {u,o}{\draw[ink!55] (\t\j)--(v\i);}
   \ifnum\i<\s\else
    \foreach \t in {u,o}{\foreach \r in {u,o}{\draw[ink!55] (\t\i)--(\r\j);}}
   \fi
  \fi
 }
 \ifnum\s=1
  \foreach \a in {v0,u1,o1}{\foreach \b in {v3,u3,o3}{
    \draw[orange!85!black,semithick] (\a)--(\b);}}
 \fi
 \foreach \i in {0,...,3}{
  \ifnum\i<\s\else
   \pgfmathtruncatemacro{\a}{90+90*\i}
   \foreach \t/\b in {o/0,u/1}{
    \pgfmathtruncatemacro{\n}{2*\i+\b}
    \fill[blue!75!black] (\t\i) circle (1.7pt);
    \ifnum\s=1
     \ifnum\i=2
       \ifnum\b=0 \node at (0,-1.68){$4$};\else \node at (0,-.49){$5$};\fi
     \else
       \ifnum\b=0 \node at (\t\i) [above,xshift={(\i-2)*5pt},inner sep=1pt] {$\n$};
       \else \node[fill=white,inner sep=.6pt] at ({(\i-2)*.37},-.012){$\n$};\fi
     \fi
    \fi
    \ifnum\s=0
     \ifnum\b=0 \node at (\a:1.72) {$\n$};\else \node at (\a:.47) {$\n$};\fi
    \fi}
  \fi}
\else
 \draw[ink,thick] (v0)--(v1)--(v2)--(v3)--cycle (v0)--(v2) (v1)--(v3);
\fi
\foreach \i in {0,...,3}{
 \fill[red!80!black] (v\i) circle (2pt);
 \pgfmathtruncatemacro{\n}{8+\i}
 \node at (135+90*\i:2.28) {$\n$};}
\end{scope}}
\draw[->,thick] (1.96,0)--(2.91,0) node[midway,above] {$0,1$};
\draw[->,thick] (6.62,0)--(7.93,0) node[midway,above] {$2,\ldots,7$};
\end{tikzpicture}
\caption{Left: the smaller ring. Center: after eliminating $0$ and $1$, the nine new orange edges join $\{2,3,8\}$ to $\{6,7,11\}$. Right: eliminating the remaining hinge vertices leaves $K_4$.}
\label{fig:eliminate}
\end{figure}

The argument for this ring uses rigidity after each deletion. If deleting $v$ leaves even one degree of freedom, the distances
between its neighbors may vary continuously.
For $n\ge4$ write $s_v=s_v(G)=3(n-1)-6-r(G-v)$ for the number of infinitesimal degrees
of freedom of $G-v$ modulo rigid motions, before adding any edges.
In three dimensions we extend Tanigawa's lemma to $s_v=1$ under
Hendrickson's conditions, with a single exception.

\begin{theorem}[Elimination]\label{peel}
Suppose $G$ is $4$-connected and redundantly rigid, and $s_v\le1$.
Then $G$ is globally rigid if and only if $G\not\cong K_{5,5}$ and
$G*v$ is globally rigid.
\end{theorem}

To deduce Theorem~\ref{tor} we need to know that a suitable vertex exists. Indeed,
Theorem~\ref{sum} gives $\sum_v s_v\le 2n-10$ for every
$4$-connected redundantly rigid graph, so some vertex satisfies
$s_v\le1$. Suppose that $G$ is a smallest counterexample to the
sufficiency of the conditions in Theorem~\ref{tor}. It has at least six
vertices, since a $4$-connected graph on five vertices is complete.
By hypothesis $G$ is $4$-connected, and taking $B=V$ gives redundant rigidity.
Choose $v$ with $s_v\le1$. After deleting at most three other vertices,
paths through $v$ can still be shortened across its completed neighborhood.
Thus $G*v$ is $4$-connected, and by the path description its torsos
are exactly the torsos of $G$ on subsets of $V\setminus\{v\}$. Moreover, $G*v$
contains a clique of order at least four and so cannot be $K_{5,5}$.
By minimality $G*v$ is globally rigid, and Theorem~\ref{peel} gives
the desired contradiction.

Although Theorem~\ref{tor} quantifies over all vertex sets, this argument
requires only a single sequence of eliminations, testing connectivity and redundant rigidity at each step. In Section~\ref{algorithm}
we show that $O(n^2)$ rigidity rank queries suffice. The rank algorithm
of van Dobben de Bruyn and Tyomkyn~\cite[Theorem~3.2]{DBT} then gives
a deterministic polynomial-time algorithm for recognizing global rigidity.

\subsection{The geometry of a single elimination}
For the rest of this section and in Sections~\ref{apply}--\ref{mirror},
assume that $G$ is $4$-connected and redundantly rigid. The difficulty
in reversing an elimination is to recover the lengths of the added edges.
We first examine the effect of deleting $v$ and then ask what the lengths
of the edges incident with $v$ determine when we put it back. Put $H=G-v$,
$W=N_G(v)$. Which distances between vertices of $W$ can vary to first
order once $v$ is deleted? A pair $ij$ has this property precisely
when $ij\notin\cl H$. We denote the set of these pairs by
$D_v=K_W\setminus\cl H$. If $s_v=1$, then
$|W|\ge5$, since even after removing one incident edge the star must
increase the rank of $H$ by four:
$(3n-6)-[3(n-1)-7]=4$. Each remaining edge adds at most one.

The exceptional graph in Theorem~\ref{peel} suggests what to look for
when this lower bound is attained. Suppose $|W|=5$ and $W$ has four common neighbors in $\cl H$. These four vertices together with
$v$ form one side of a $K_{5,5}$ in $\cl H$ augmented by the edges at $v$,
with $W$ on the other side. We call this the \emph{bipartite obstruction}
at $v$ and write $B_v$ for the condition
\[
       |W|=5\qquad\text{and}\qquad
       \left|\bigcap_{i\in W}N_{\cl H}(i)\right|\ge4.
\]

Theorem~\ref{main} below shows that $B_v$ precludes global rigidity when $s_v=1$.

Suppose $s_v\le1$. Unlike $D_v$, which is defined by infinitesimal
motions of $H$, the set of pairs whose distances change between
two equivalent placements of $G$ depends a priori on both placements.
We use the equations at $v$ to relate the two sets.
Let $p$ be a generic placement of $G$ and let $Q$ be an equivalent
placement, normalized by an isometry as in Section~\ref{apply}.
We place one neighbor at the origin, a second on the first coordinate
axis and a third in the plane spanned by the first two coordinate axes, using a fourth to fix the orientation.
Write $x=p_v$ and $y=Q_v$. The edges incident with $v$ give
\[
         \|x-p_i\|^2=\|y-Q_i\|^2\qquad (i\in W).
\]
Subtracting one equation from the others eliminates the quadratic
terms. Four affinely independent neighbors suffice to express $y$
as an affine function of $x$. The remaining differences then impose
affine constraints on $x$.
Indeed, fixing $a\in W$ and writing
$c_i=\|Q_i\|^2-\|p_i\|^2$, we obtain
\[
 2(Q_i-Q_a)^\top y=2(p_i-p_a)^\top x+c_i-c_a.
\]
Choose three indices for which the vectors $Q_i-Q_a$ form a basis.
The existence of such a frame follows from rigidity and genericity
as shown in Section~\ref{apply}.

How many independent constraints can remain? The coordinates of $x$
are algebraically independent over the field
generated by the coordinates of $p$ on $H$. Adjoining the normalized
coordinates of $Q$ on $H$ increases the transcendence degree by at
most $s_v$ (the difference between the ranks of the complete graph
and $H$, as in Section~\ref{apply}). Over the enlarged field the
transcendence degree of $x$ is therefore at least $3-s_v$.
A point in an affine space of dimension $a$ defined over that field
has at most $a$ algebraically independent coordinates, by elimination.
Consequently the affine subspace cut out by the differences
has dimension at least $3-s_v$. When $s_v=0$, the original equations
hold identically after substitution, forcing the two placements of
$W$ to be congruent.
Indeed, the residual polynomials vanish at an algebraically
independent triple. Writing $y=Mx+b$, comparison of quadratic terms
gives $M^\top M=I$, and comparison of linear terms gives
$M^\top(Q_i-b)=p_i$ for each $i\in W$. When $s_v=1$, the subspace is either a plane or
all of $\R^3$. Theorem~\ref{main}, proved in Section~\ref{apply}, describes the
resulting restrictions on the distances in $W$.

\begin{theorem}[Neighbor distances]\label{main}
Suppose $s_v=1$. Let $p$ be a generic placement of $G$ and $q$ an
equivalent placement. If the distance between two vertices of $W$
differs between $p$ and $q$, then at least one of the following holds.
\begin{enumerate}
\item There is a partition $W=L\sqcup R\sqcup I$ with $|L|,|R|\ge2$ and
$|I|\le2$. Among pairs in $W$, those whose distances change are exactly $K_{L,R}$, and
$D_v\subseteq K_{L,R}$.
\item $B_v$ holds.
\end{enumerate}
In fact $B_v$ implies $D_v=K_W$ and precludes global rigidity of $G$.
If no partition with the stated sizes contains $D_v$ among its cross
pairs, as happens when $D_v$ contains an odd cycle, then $G$ is globally
rigid if and only if $B_v$ fails and $G*v$ is globally rigid.
\end{theorem}

In Figure~\ref{fig:branches} (left), the distances of the dashed pairs change between the two placements in the theorem. The infinitesimally flexible pairs $D_v$ satisfy $D_v\subseteq K_{L,R}$. The solid pairs need not be edges of $G$.
\begin{figure}[!ht]
\centering\begin{tikzpicture}[scale=.82,pt/.style={circle,draw,fill=white,inner sep=2pt}]
\begin{scope}[xshift=9.1cm]
\foreach \i in {1,...,5}{\foreach \j in {1,...,4}{
\draw[black!35] (0,\i)--(3.6,\j+.5);}\draw[blue!80!black,very thick](-2.2,3)--(0,\i);}
\node[pt] at (-2.2,3){$v$};
\foreach \i in {1,...,5}{\node[pt] at (0,\i){$\i$};}
\foreach \j in {1,...,4}{\node[pt] at (3.6,\j+.5){$a_\j$};}
\node at (0,.15){$W$};\node at (3.6,.15){$A$};
\end{scope}
\begin{scope}
\coordinate (a) at (0,2);\coordinate (b) at (0,4);
\coordinate (c) at (3.25,1.65);\coordinate (d) at (2.15,3);
\coordinate (e) at (3.25,4.35);\coordinate (f) at (4.8,3);
\foreach \i in {a,b}{\foreach \j in {c,d,e}{
\draw[red!75!black,dashed,very thick] (\i)--(\j);}}
\draw (a)--(b) (c)--(d)--(e)--cycle (c)--(f)--(e) (d)--(f);
\draw (a) .. controls (.35,.35) and (4.95,.15) .. (f)
      (b) .. controls (.35,5.65) and (4.95,5.85) .. (f);
\foreach \i/\t in {a/\ell_1,b/\ell_2,c/r_1,d/r_2,e/r_3,f/i}{
\node[pt] at (\i){$\t$};}
\draw[red!75!black,dashed,very thick](.85,.15)--(1.6,.15);\node[right] at (1.6,.15){$K_{L,R}$};
\end{scope}
\end{tikzpicture}
\caption{The two cases of Theorem~\ref{main}. Left ($|W|=6$, $I=\{i\}$): among pairs in $W$, precisely the dashed pairs $K_{L,R}$ change length. Right ($|W|=5$): the five edges at $v$ and the twenty pairs in $\cl H$ required by $B_v$.}
\label{fig:branches}
\end{figure}

\paragraph{Two graphs with the same flexible pairs.}
The two graphs in Figure~\ref{fig:flexible} show that $B_v$ cannot be determined from
$D_v$ alone. We take $v=2$ in (a) and $v=0$ in (b), identifying neighbor $i$ in (a)
with $i+5$ in (b) for $5\le i\le9$. Both graphs are $4$-connected
and redundantly rigid,
with $|W|=5$, $s_v=1$ and $D_v=K_W$. In each, a triangle in $D_v$ rules out the first alternative of
Theorem~\ref{main}.

\begin{figure}[!ht]
\centering\begin{tikzpicture}[font=\footnotesize,edge/.style={black!47,thin},
  hub/.style={blue!70!black,line width=1.1pt}]
\node at (3.1,5.35) {\textbf{(a)}\quad $K_{5,5}-h_0,\quad A=\{0,1,3,4\},\quad {\color{blue!70!black}h_5=\{1,6\}}$};
\foreach \i in {0,...,4}{
 \coordinate (u\i) at (.5+1.3*\i,4.55);
 \coordinate (w\i) at (.5+1.3*\i,3.05);}
\foreach \i in {0,...,4}{\foreach \j in {0,...,4}{
 \ifnum\numexpr\i+\j\relax>0 \draw[edge](u\i)--(w\j);\fi}}
\draw[hub](u1)--(w1);
\draw[red!75!black,densely dotted,thick](u0)--(w0);
\node[red!75!black,fill=white,inner sep=0pt] at (.5,3.8){$\times$};
\node[left] at (.5,3.8){$h_0$};

\foreach \i in {0,...,4}{
 \ifnum\i=2
 \draw[ink,fill=white,thick](u\i) circle(2.4pt) node[above=1pt]{$v=2$};
 \else \fill[ink](u\i) circle(2pt) node[above]{$\i$};\fi
 \fill[accent](w\i) circle(2pt) node[below]{$\the\numexpr5+\i\relax$};}
\foreach \i in {0,...,5}{
 \coordinate (a\i) at (.1+1.2*\i,1.38);
 \coordinate (b\i) at (.1+1.2*\i,.4);
 \node[below] at (b\i){$h_{\i}$};}
\foreach \i [evaluate=\i as \j using int(\i+1)] in {0,...,4}{
 \coordinate (r) at (.7+1.2*\i,2);
 \foreach \s in {a,b}{\foreach \t in {a,b}{\draw[edge](\s\i)--(\t\j);}
 \draw[edge](\s\i)--(r)--(\s\j);}
 \fill(r) circle(1.6pt) node[above]{$\the\numexpr18+\i\relax$};}
\foreach \i in {1,...,5}{\draw[hub](a\i)--(b\i);}
\draw[red!75!black,densely dotted,thick](a0)--(b0);
\node[red!75!black,fill=white,inner sep=0pt] at (.1,.89){$\times$};
\foreach \i in {0,...,5}{\foreach \s in {a,b}{\fill(\s\i) circle(1.6pt);}}
\begin{scope}[xshift=7.7cm]
\node at (3.1,5.35){\textbf{(b)}\quad $v=0,\quad W=\{10,\ldots,14\}$};
\foreach \i in {0,...,9}{
 \node[left] at (.1,4.28-.43*\i){$\i$};
 \node[above] at (.315+.43*\i,4.5){$\the\numexpr10+\i\relax$};
 \foreach \j in {0,...,4}{
  \pgfmathtruncatemacro{\k}{mod(\i+\j,10)}
  \fill[black!56] (.1+.43*\k,4.495-.43*\i) rectangle ++(.43,-.43);}}
\fill[accent] (.1,4.495) rectangle ++(2.15,-.43);
\draw[black!25,step=.43,shift={(.1,.195)}](0,0) grid (4.3,4.3);
\draw (.1,.195) rectangle (4.4,4.495);
\foreach \i in {0,...,4}{
 \draw[hub] (5.35,4.07-.86*\i)--(6.22,4.07-.86*\i);
 \fill (5.35,4.07-.86*\i) circle(1.7pt) node[left]{$\the\numexpr10+\i\relax$};
 \fill (6.22,4.07-.86*\i) circle(1.7pt) node[right]{$\the\numexpr15+\i\relax$};}
\end{scope}
\draw[black!35](6.95,5.5)--(6.95,0) (-.35,-.25)--(14.4,-.25);
\node at (0,-.75){\textbf{(c)}};
\foreach \i in {0,...,4}{\coordinate (p\i) at ({1.55+cos(90+72*\i)},{-1.6+sin(90+72*\i)});}
\foreach \i in {0,...,4}{\foreach \j in {0,...,4}{\ifnum\i<\j
 \draw[red!75!black,dashed,semithick](p\i)--(p\j);\fi}
 \fill[accent](p\i) circle(2pt);}
\node[right] at (2.75,-1.6){$D_v=K_W$};
\node at (9.65,-1.58){\renewcommand{\arraystretch}{1.35}\begin{tabular}{ccccc}
 & $W$ & $\bigcap_{i\in W}N_{\cl H}(i)$ & $B_v$ & \ifdefined\ringtitle 一般大域剛性\else Global rigidity\fi\\
\midrule
(a)&$\{5,\ldots,9\}$&$\{0,1,3,4\}$&\ifdefined\ringtitle 成立\else Yes\fi&\ifdefined\ringtitle なし\else No\fi\\
(b)&$\{10,\ldots,14\}$&$\varnothing$&\ifdefined\ringtitle 不成立\else No\fi&\ifdefined\ringtitle あり\else Yes\fi
\end{tabular}};
\end{tikzpicture}
\caption{Identifying $i$ in (a) with $i+5$ in (b) for $5\le i\le9$ gives the same $D_v$. (a) Identify the two copies of each of $h_0,h_5$, then delete $h_0$ (crosses). This pair still belongs to $\cl H$. (b) Shaded cells represent edges. The green row gives $W$ for $v=0$. The five edges on the right form a matching. (c) Dashed pairs lie outside $\cl H$. For the rank checks, see \hyperref[repro]{\texttt{check\_core.py}}.}
\label{fig:flexible}
\end{figure}
\Needspace{10\baselineskip}

In Figure~\ref{fig:flexible}(a), start with $K_{5,5}$ on $\{0,\ldots,4\}$ and $\{5,\ldots,9\}$.
Join the edges $h_0=\{0,5\}$ and $h_5=\{1,6\}$ by a chain of five
cliques on $h_{i-1}\cup h_i\cup\{17+i\}$ for $1\le i\le5$, where
$h_i=\{8+2i,9+2i\}$ for $1\le i\le4$. Finally delete the edge $h_0$
from the whole graph. The resulting graph has 23 vertices and contains
no $K_{5,5}$. Yet for $v=2$ the four vertices of $A=\{0,1,3,4\}$ are
common neighbors of $W$ in $\cl H$. Indeed, the five cliques and
$K_{A,W}$ satisfy the cover criterion of Theorem~\ref{coverthm} below,
where the twenty pairs of $K_{A,W}$ are counted individually.
Subtracting the six repeated pairs $h_0,\ldots,h_5$ gives the upper bound on $r(H+h_0)$, namely $20+5\cdot9-6=59=3\cdot22-7$. By Theorem~\ref{coverthm}, $B_v$ holds and the graph
fails to be globally rigid.

In Figure~\ref{fig:flexible}(b), join each $i\in\{0,\ldots,9\}$ to the five
vertices $10+((i+j)\bmod 10)$ for $0\le j\le4$, and add the matching
$\{i,i+5\}$ for $10\le i\le14$. Take $v=0$. Here $W$ has no common
neighbor in $\cl H$, as the rank checks below show. In $G*v$ we can eliminate $1,\ldots,15$ in
order, again with degree at least four and a rigid graph after each
deletion, ending with $K_4$. Thus $G*v$ is globally rigid. Since $B_v$ fails and $D_v$ contains a triangle,
Theorem~\ref{main} gives global rigidity of $G$.

Figure~\ref{fig:flexible}(c) shows that all ten pairs in $W$ lie outside
$\cl H$ in both examples. The examples differ in whether four vertices
outside $W$ are adjacent in $\cl H$ to every vertex of $W$.
For both graphs \texttt{check\_core.py} tests connectivity after
each deletion of three vertices and certifies $r(G-e)=3n-6$ for
every edge $e$. In (b) it also verifies the degrees and certifies rank
$3m-6$ immediately after each vertex deletion, with $m$ decreasing
from $18$ to $4$, before the next clique completion.

It remains to check the assertions about $s_v$, $D_v$ and $B_v$.
For this we need upper bounds on the rank of $H$. In (a) the
cover bounds $r(H+h_0)$ by $59$, since its six repeated pairs are
$h_0,\ldots,h_5$. In (b) $H$ has only $50=3\cdot19-7$ edges.
In both cases the minors in \texttt{check\_core.py} attain the bound
on $H$ and give one more upon adding any pair of $W$. In (b) they
also give this increase for at least one pair $ij$ with $j\in W$
for each $i$ outside $W$ in $H$. In (a), $r(H+h_0)\le59=r(H)$, so $h_0\in\cl H$,
restoring the missing pair of $K_{A,W}$ in the closure. In (b) the rank
increases just described show that each
candidate for a common neighbor lacks at least one required pair.

\paragraph{Outline of the proof.}
To prove Theorem~\ref{peel} it remains to show that a change in a
neighbor distance is incompatible with global rigidity of $G*v$ unless
$G\cong K_{5,5}$. Assume $s_v=1$ and suppose such a change occurs between a generic
placement $p$ and an equivalent placement, normalized as $Q$ above.
We return to the difference equations at $v$. First suppose the affine subspace
defined by the difference equations is a
plane. After a suitable isometry, the two positions of each neighbor
either coincide or are reflections of one another in that plane.
Reflecting all or none of the points off the plane preserves all
distances in $W$. Thus we have a partial reflection. Within $W$, exactly the pairs
between reflected and fixed points off the plane change length, giving
the first alternative of Theorem~\ref{main} as shown in Section~\ref{apply}.
If $G*v$ is globally rigid, this partial reflection would yield a vertex cut of
size at most two in $H$. Adding $v$ to this cut separates $G$ by at most three
vertices, contrary to $4$-connectivity
(Section~\ref{mirror}).

When the affine subspace is all of $\R^3$, the two placements of $W$
have the same affine dependencies. Indeed, substituting $y=Mx+b$
and comparing linear terms gives $M^\top(Q_i-Q_a)=p_i-p_a$,
and $M$ is invertible since both neighborhoods span space.
Four affinely independent points
and their images determine an affine map of $\R^3$. A fifth point
imposes the first consistency condition on that map.
To apply the results on infinitesimal motions of five points, we
differentiate with the original coordinates on $H$ held fixed.
We first need a pair in $D_v$. Every infinitesimal motion of $H+K_W$
restricts to a rigid motion on the clique $W$ and thus extends to $G$
by giving $v$ the same rigid motion. Since $G$ is rigid, so is $H+K_W$.
Thus $r(H+K_W)=r(H)+1$ by $s_v=1$, and some pair in $K_W$ lies outside $\cl H$.
Recall that at least one distance in $W$ differs between the two placements.
Under this hypothesis Section~\ref{apply} shows that for every $ij\in D_v$ the squared distance
$\|Q_i-Q_j\|^2$ is transcendental over the field generated by the original coordinates on $H$.
We may therefore choose a derivation $\partial$ over this field
sending one such squared distance to one. Thus $u_i=\partial Q_i$
is a nontrivial motion of $H$, without any assumption that a continuous
motion joins the placements.

To record both the affine relations and the corresponding identities
for squared norms, we add one coordinate to each point and velocity.
Using the homogeneous representation of Section~\ref{motions}, put
\[
 z_i=(1,Q_i^\top)^\top,\qquad r_i=(-Q_i^\top u_i,u_i^\top)^\top .
\]
These homogeneous points and velocities satisfy $z_i^\top r_i=0$.
Choose a basis of the common affine relations on $W$ over the field
of the original coordinates on $H$. The derivation annihilates these
coefficients. For a basis relation $a$ the difference equations give
$\sum_i a_i Q_i=0$ and $\sum_i a_i\|Q_i\|^2=\sum_i a_i\|p_i\|^2$.
Differentiating these identities and taking linear combinations gives $\sum_i a_i r_i=0$ whenever $\sum_i a_i z_i=0$
on $W$. The first coordinate of $r_i$ comes from differentiating
$-\|Q_i\|^2/2$. Trivial motions also preserve these relations.
Since $Q$ is congruent to a generic placement (Section~\ref{apply}),
the rank on $H$ is $r(H)$, so $s_v=1$ implies that $u$ spans the quotient by trivial motions.
Thus every motion preserves them. We choose five neighbors including
the pair whose squared distance has derivative one. To apply the
generic result below, in Section~\ref{apply} we first return from $Q$ to a congruent
generic placement $q$. We then multiply each homogeneous point and
its velocity by the same factor, choosing these factors jointly
algebraically independent over $\Q(q)$.

Suppose that at a generic homogeneous placement every infinitesimal
motion preserves the linear dependence, unique up to scale, among
five specified position vectors. By \cite[Theorem~4.4]{JT}, if one
distance among the five is fixed to first order under all motions,
then all ten are fixed. In our application some distance changes to
first order, so none of the ten distances is fixed.

Jackson and Tanigawa~\cite[p.~10]{JT} observed that every infinitesimal motion
preserves the linear dependence on the five-vertex part of $K_{4,5}$. Theorem~\ref{aff} proves a
converse under the hypothesis that some motion is nontrivial on the five vertices.
In the rigidity closure, the five specified vertices must
have four common neighbors. Section~\ref{apply} shows that the same
four vertices are joined in $\cl H$ to all of $W$. Since the velocities
respect the linear relations on $W$, a single matrix $A$ maps each
homogeneous point there to its velocity. As shown in Section~\ref{apply},
the corresponding matrix on the four common neighbors is $-A^\top$.
Each point is orthogonal to its velocity, so a sixth vertex in $W$
would make $z^\top A z$ vanish at ten generic points, hence identically
by the interpolation argument in the proof of Lemma~\ref{reduce}. Then $A$ would be skew-symmetric and the motion
trivial on $W$. Thus $|W|=5$,
as required for $B_v$.

To obtain this $K_{4,5}$ we adapt the
analysis of minimal counterexamples
in \cite[Sections~5--8]{JT}. We give the proof in
Sections~\ref{motions}--\ref{adjacency} and apply the result in
Section~\ref{apply} to prove Theorem~\ref{main}. Sections~\ref{cover} and~\ref{completion} translate $B_v$
into a cover and show that, when $s_v=1$ and $G*v$ is globally rigid, this
obstruction forces $G$ itself to be $K_{5,5}$. Section~\ref{mirror} rules out the partial reflection described above when $G*v$ is globally rigid.
Section~\ref{freedoms} bounds the sum of the
degrees of freedom over all vertex deletions. We combine the two
geometric cases in Section~\ref{algorithm} to prove Theorem~\ref{peel},
and use the sum bound to deduce Theorem~\ref{tor}.
Section~\ref{thin} derives the cover criterion, and
Section~\ref{outlook} considers higher dimensions.

The Lean~4 proofs of Theorems~\ref{tor} and~\ref{covergeneral}
establish the results used from the literature without taking them as
axioms. See \hyperref[repro]{Formal statements and reproducibility} for the precise statements and verification procedure.

\section{Affine motions on five vertices}\label{motions}

Four generic points in $\R^3$ determine an affine map by their images.
A fifth image is then prescribed by the unique affine dependence, up to
scale, among the five points. We ask when every infinitesimal motion of
a graph $F$ respects this dependence on a given five-set $S$ in the
homogeneous representation below. It is the homogeneous velocities
that must satisfy the dependence. If some motion is nontrivial on $S$,
Theorem~\ref{aff} shows that this condition forces four common neighbors
of $S$ in the rigidity closure.

\Needspace{16\baselineskip}
\subsection{Homogeneous coordinates and the extension test}

Let $z_i\in\R^3$ be the position of vertex $i$ and $u_i\in\R^3$ its
velocity. An edge $ij$ imposes the equation $(z_i-z_j)^\top(u_i-u_j)=0$.
To turn affine dependences into linear ones, we adjoin a leading
coordinate to each position. Following the spherical model of
\cite[Section~2]{JT}, we encode positions and velocities by
\[
 p_i=\binom{1}{z_i},\qquad q_i=\binom{-z_i^\top u_i}{u_i}.
\]
Indeed, $\sum_i\lambda_i p_i=0$ says exactly that
$\sum_i\lambda_i=0$ and $\sum_i\lambda_i z_i=0$.
The extra velocity coordinate is determined by $p_i^\top q_i=0$,
so each vertex still has three velocity components free. Moreover,
\[
\begin{aligned}
 p_i^\top q_j+p_j^\top q_i
 &= -z_j^\top u_j+z_i^\top u_j-z_i^\top u_i+z_j^\top u_i\\
 &= -(z_i-z_j)^\top(u_i-u_j).
\end{aligned}
\]
Thus the vertex and edge equations recover exactly the three-dimensional
motions. In particular, a translation combined with an infinitesimal
rotation, $u_i=t+Rz_i$ with $R^\top=-R$, becomes
$ q_i=Kp_i$ with $K=\left(\begin{smallmatrix}0&-t^\top\\t&R\end{smallmatrix}\right)$.

Multiplying both $p_i$ and $q_i$ by a nonzero scalar $c_i$ multiplies
the edge equation by $c_ic_j$ and the vertex equation by $c_i^2$.
This scaling also preserves any relation $q_i=Ap_i$ with the same
matrix $A$, in particular when $A$ is skew-symmetric.
We can therefore work with generic columns in $\R^4$: from
$c_i(1,z_i^\top)^\top$ we recover $c_i$ and $z_i$ by reading the first
entry and dividing the remaining entries by it. Hence generic $z_i$
and independent scales generic over their coordinates give jointly
generic columns, and conversely.

For Sections~\ref{motions}--\ref{adjacency}, $p|_X$ denotes the tuple
of columns indexed by $X$, or by $V(X)$ if $X$ is a graph. We write
$\Q(p|_X)$ for the field generated by all their entries. Genericity
over a field means algebraic independence of the specified entries
over that field. The span $\langle\cdot\rangle$ and all dimensions
are over $\R$ unless a different field is specified.

Take the entries of all $p_i\in\R^4$ jointly algebraically independent
over $\Q$. For $q_i\in\R^4$, put
\[
 \sig_{ij}(q)=p_i^\top q_j+p_j^\top q_i,\qquad
 \M(F)=\{q:p_i^\top q_i=0\ (i\in V(F)),\quad
                       \sig_{ij}(q)=0\ (ij\in E(F))\}.
\]
The trivial motions form the space $\T$ of assignments $q_i=Kp_i$
with $K^\top=-K$. We count dimensions of motion spaces modulo $\T$
unless specified otherwise. A pair $ij$ is \emph{fixed} if
$\sig_{ij}$ vanishes on $\M(F)$, or equivalently $ij\in\cl F$.

A motion is trivial on $X$ if it agrees there with a single trivial motion.
Equivalently, all pair forms on $X$ vanish on that motion. Indeed, take
a maximal independent set of columns in $X$ and complete it to a basis.
The prescribed velocities give the corresponding columns of the bilinear
form $(s,t)\mapsto s^\top Kt$ in this basis. The vertex and pair equations
make the prescribed square block skew-symmetric, so the form admits a
skew-symmetric completion. Any further velocities on $X$ are determined
by pairing with the four basis columns. For three vertices the unspecified
block has size one, so the completion is unique. Thus pinning a fixed
triangle means subtracting the unique trivial motion agreeing with the
given motion there. To use genericity after deleting vertices, we will need bases whose
entries do not involve the deleted positions. Gaussian elimination gives bases of the motion space
and representatives of a quotient basis over $\Q(p|_F)$.
In particular the quotient has dimension $3|V(F)|-6-r(F)$ for
$|V(F)|\ge3$: the vertex equations leave three components per vertex,
and the six-dimensional space of skew matrices acts injectively on
any three columns by the uniqueness just proved.

Any four generic columns form a basis of $\R^4$.
For a four-set $Y$, let $A_Y(q)$ be the unique matrix taking $p_i$ to
$q_i$ for $i\in Y$, and put $\ph_Y(y,q)=y^\top A_Y(q)y$.
We suppress the argument $q$ when it is clear.
A motion is \emph{affine on} a five-set $S$ if one matrix $A$ takes
$p_i$ to $q_i$ throughout $S$. Choose the coefficients of a nonzero
dependence of the five columns as rational functions of their entries,
for example the signed maximal minors of the $4\times5$ matrix.
We use the same coefficients whenever these five vertices recur.
Then
\[
  \sum_{i\in S}\lambda_i p_i=0,\qquad
  \alpha_S(q)=\sum_{i\in S}\lambda_i q_i,
\]
so $q$ is affine on $S$ precisely when $\alpha_S(q)=0$.

We shall repeatedly delete a vertex of degree five and ask which motions
extend when it is restored. The defect $\alpha_S$ enters this question
when $S$ is its neighborhood.
Let $S=Y\cup\{j\}$ with $|Y|=4$. Write $A=A_Y(q)$ and let $u$ be
the unknown velocity of a new vertex at $y$ joined to $S$.
For $i\in Y$ the edge equation reads
\[
  0=p_i^\top u+y^\top q_i=p_i^\top(u+A^\top y).
\]
The four columns $p_i$ form a basis, so $u=-A^\top y$.
We have $\alpha_S(q)=\lambda_j(q_j-Ap_j)$ by applying $A$ to the
dependence among the five columns. Thus
\[
 p_j^\top u+y^\top q_j=\lambda_j^{-1}y^\top\alpha_S(q),
 \qquad y^\top u=-y^\top A^\top y=-\ph_Y(y,q).
\]
The remaining edge and the vertex equation therefore give exactly
\[
       y^\top\alpha_S(q)=0,\qquad \ph_Y(y,q)=0 .                 \tag{1}
\]
Here $\lambda_j\ne0$ because the four columns on $Y$ are independent. Both tests are invariant under addition of a trivial motion. In Figure~\ref{fig:extension} the four solid edges determine the velocity,
and the dashed edge imposes the first of the two conditions.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[font=\small]
\filldraw[fill=accent!6,draw=accent,rounded corners=5pt] (-.38,-.15) rectangle (.38,2.35);
\foreach \i in {0,...,3}{
 \draw[accent,thick] (0,.6*\i+.2)--(2.3,.8);
 \fill[accent] (0,.6*\i+.2) circle (2pt);}
\node[left] at (-.4,1.1) {$Y$};
\draw[orange!80!black,thick,dashed] (0,-.65)--(2.3,.8);
\fill[orange!80!black] (0,-.65) circle (2.2pt) node[left] {$S\setminus Y$};
\fill[ink] (2.3,.8) circle (2.4pt) node[right] {$y$};
\node[draw=accent,fill=accent!5,rounded corners,inner sep=5pt] (vel) at (5.35,.8) {$u=-A_Y(q)^\top y$};
\draw[->,accent,thick] (2.95,.8)--(vel);
\node[draw=orange!75!black,dashed,inner sep=5pt] (edge) at (9.3,1.55) {$y^\top\alpha_S(q)=0$};
\node[draw=ink,inner sep=5pt] (vertex) at (9.3,.05) {$\ph_Y(y,q)=0$};
\node at (9.3,.8) {$\land$};
\draw[->,ink] (vel.east)--++(.55,0) |- (edge.west);
\draw[->,ink] (vel.east)--++(.55,0) |- (vertex.west);
\end{tikzpicture}
\caption{The four edges to $Y$ determine the velocity $u$ at the new vertex $y$. Both equations must hold: the upper one for the fifth edge (dashed) and the lower one for $y$ itself.}
\label{fig:extension}
\end{figure}

In particular, if every motion is affine on $S$, the fifth edge
imposes no further condition once the first four are satisfied.
Comparing $r(F+ij)$ with $r(F)$ tells us whether the pair $ij$ is fixed.
Here we ask whether the four components of $\alpha_S$ vanish on $\M(F)$.
Each involves the velocities of all five vertices. Adjoining a generic vertex $y$ with neighborhood $S$ increases the
rigidity rank by $3$ plus the rank of the two forms in (1) on $\M(F)$.
Indeed, the new vertex has three velocity parameters, and restriction
identifies the new motion space with the common kernel of the two
forms, since the extension is unique whenever it exists. This rank
increment counts the two tests together, whereas affineness makes
the first test redundant.
The next theorem characterizes affineness on $S$ when some pair in $S$ is not fixed.
\begin{theorem}[The five-point criterion]\label{aff}
Let $S$ be a set of five vertices of a graph $F$. The following are
equivalent.
\begin{enumerate}
\item[(i)] Every motion in $\M(F)$ is affine on $S$, and some motion is
nontrivial on $S$.
\item[(ii)] The closure $\cl F$ contains a $K_{4,5}$ with $S$ as its
five-vertex part, and $K_S\not\subseteq\cl F$.
\end{enumerate}
In this case the restrictions to $S$, modulo trivial motions, form a
one-dimensional space, and $K_S\cap\cl F=\varnothing$.
\end{theorem}

For the implication from (ii) to (i), let $D$ be the other part and
write $P_D,Q_D$ for the matrices with its positions and velocities as columns.
The cross edges give $P_D^\top q_i=-Q_D^\top p_i$, hence $q_i=-P_D^{-\top}Q_D^\top p_i$ for every $i\in S$.
Since some pair in $K_S$ lies outside $\cl F$, there is a motion that
changes its length to first order. Its restriction to $S$ is nontrivial.

The type A exclusion below gives both additional assertions of the theorem.
For the converse we use basis extension to add edges while retaining
(i) and reducing the graph to one degree of freedom. Although the closure may increase, we shall
prove that all the cross pairs of the resulting complete bipartite
graph belong to the original closure. In the next two sections we use
the adjacencies of low-degree vertices in a minimal counterexample to
derive incompatible bounds on the sum of the degrees in $S$.

\subsection{Two obstructions and a reduction to one degree of freedom}
We shall use the following two consequences of \cite[Theorem~4.4]{JT} at generic placements.
\begin{itemize}
\item (Type A exclusion.) If every motion is affine on five vertices and one pair among them
is fixed, every motion is trivial there. Consequently, under (i) of
Theorem~\ref{aff}, no pair in $S$ is fixed, and the restrictions have
dimension one modulo trivial motions. Indeed, if this dimension were
at least two, adding an edge in $S$ would leave a nontrivial restriction,
contrary to the first assertion.
\item (Type B exclusion.) Let $\Delta$ be a triangle in the closure and $a,b$ two other
vertices. Pin $\Delta$ by subtracting the unique trivial motion that
agrees with the given motion there. If all pinned motions satisfy
$q_b=\rho q_a$ for the same $\rho\ne0$, then $q_a=q_b=0$ for all of them.
\end{itemize}
In the terminology of \cite[Definition~4.1]{JT}, a space of
restrictions containing the trivial motions is of type A if it is
affine, contains a nontrivial restriction and fixes some pair.
It is of type B if it fixes a triangle and the remaining two velocities
after pinning have the common ratio above, with $q_a\ne0$ for some motion.
The exclusions concern the full motion space of a graph restricted to
five vertices. A proper subspace can still have either property.

\begin{lemma}\label{reduce}
Suppose $F$ satisfies (i) of Theorem~\ref{aff}. Add edges so that
(i) still holds and the resulting graph has one degree of freedom.
If its closure contains a $K_{4,5}$ with five-vertex part $S$, the
same copy lies in $\cl F$.
\end{lemma}
\begin{proof}
Choose a nontrivial motion $q$ of the enlarged graph over the rational
function field of the coordinates. On $S$ write $q_i=Ap_i$.
By (i) and the single degree of freedom, $q$ is nontrivial on $S$, so $A$ is not skew-symmetric.
On the opposite four-set $D$ the cross edges give $q_j=-A^\top p_j$.
The nonzero symmetric matrix $Q=A+A^\top$ thus defines a quadric
through the nine columns indexed by $S\cup D$.

We will vary the positions on $D$ while fixing those on $S$.
To detect a displacement of $p_j$ by differentiating the quadric
equation, we need $Qp_j\ne0$ for every $j\in D$.
For nine generic columns such a form is unique up to scale and
nonsingular. To see this, consider $x_1^2+x_2^2+x_3^2-x_4^2$.
Setting $x_4=1$ and comparing values on the unit sphere shows that
every quadratic form vanishing on this cone is a multiple of the given form.
Hence evaluations on the zero set span a nine-dimensional space.
Choose nine independent evaluations there. The nonvanishing of a
maximal minor and of the determinant of the form obtained by cofactors
now gives both assertions for generic columns.
We record a dimension count also used in Section~\ref{adjacency}:
any $m\le10$ generic columns impose $m$ independent
conditions on quadratic forms. For ten columns one can take the four
coordinate vectors and their six pairwise sums.

Every motion of $F$ differs from a multiple of $q$ by a trivial motion
and a motion $r$ vanishing on $S$, since the type A exclusion applied to $F$ shows that
the restrictions of $\M(F)$ to $S$ modulo trivial motions form a line spanned by the class of $q|_S$. It suffices to consider such $r$
over the rational function field. We claim that $r$ vanishes on $D$
as well. This will suffice, since $\sig_{ij}(r)=p_i^\top r_j$ for
$i\in S$, $j\in D$. The difficulty is that the quadric itself varies with the positions.
We show that the derivative of $Q$ along each of the following variations is a multiple of $Q$.
For a constant $a\in\Q^4$, let $\partial_r$ be the derivation
given by $\partial_r p_i=aa^\top r_i$, and define $\partial_q$
similarly. Genericity makes the equations identities of rational functions.
Differentiate the equations of $q$ along $\partial_r$ and
those of $r$ along $\partial_q$. By symmetry of $aa^\top$ the mixed
terms cancel on subtraction, so that $\partial_r q-\partial_q r\in\M(F)$.
Explicitly, set $C=aa^\top$. For an edge $ij$ the terms from
differentiating the positions are
\[
 r_i^\top C q_j+r_j^\top C q_i-q_i^\top C r_j-q_j^\top C r_i=0.
\]
The terms left over are $\sig_{ij}(\partial_r q-\partial_q r)$.
Taking $i=j$ gives twice the vertex equation.
In particular $r_i=0$ on $S$ is an identity, and there the difference
equals $(\partial_r A)p_i$. Since the restrictions modulo trivial
motions form a line, $\partial_r Q$ is a multiple of $Q$.
Indeed, on $S$ the difference has the form $c q_i+Kp_i$ with $K$
skew-symmetric. Comparing on a basis gives $\partial_r A=cA+K$,
so taking symmetric parts removes $K$.
Differentiating $p_j^\top Qp_j=0$ for $j\in D$ now gives $0=2(a^\top r_j)(a^\top Qp_j)+c\,p_j^\top Qp_j=2(a^\top r_j)(a^\top Qp_j)$
for every $a\in\Q^4$.
As $Q$ is nonsingular, $Qp_j\ne0$ and the polynomial identity forces $r_j=0$.
Thus every motion of $F$ preserves every cross pair.
\end{proof}

\subsection{A minimal counterexample}

Suppose that (i) holds but (ii) fails, and choose such a graph $F$
with as few vertices as possible. Replacing $E(F)$ by a basis of its
rigidity matroid preserves both the closure and the space of motions.
Since no pair in $S$ is fixed, we may add any one such pair to this
basis, extend the resulting independent set to a basis of the rigidity
matroid of the complete graph, and then delete the chosen pair.
Call the resulting graph $P$. The deleted pair lies outside $\cl P$.
Thus $P$ still satisfies (i), and Lemma~\ref{reduce} shows that it
still fails (ii). With $n=|V(P)|$ we have $|E(P)|=3n-7$.
Since no pair in $S$ is fixed and the quotient is a line, every
nontrivial motion of $P$ changes every pair in $S$. We shall use the
following count repeatedly. Deleting $t$ vertices and $e$ incident
edges leaves $1+e-3t$ degrees of freedom whenever at least three
vertices remain: the surviving edge rows are still independent, as
they were zero in the deleted columns.

To bound the degrees outside $S$, we compare the motions left after
deletion with the line of motions that extend back to $P$.
For $u\notin S$ put $J=P-u$ and $B=N_P(u)$. We record three
consequences of minimality and genericity.
\begin{enumerate}
\item[(M1)] Some motion of $J$ fails to be affine on $S$. Otherwise the
restriction of a nontrivial motion of $P$ would give (i) for $J$,
since it still moves pairs of $S$. Minimality would then give the required $K_{4,5}$ in
$\cl J\subseteq\cl P$.
\item[(M2)] $J+K_B$ is rigid. Suppose otherwise.
Every motion of $J+K_B$ agrees on $B$
with a trivial motion. Assign to $u$ the velocity prescribed by this trivial motion.
All edge equations at $u$ then hold, giving an extension to $P$. If the original motion is nontrivial,
so is its extension, which then spans
the motion space of $P$ modulo $\T$, whence $K_B\subseteq\cl P$.
Every motion of $J+K_B$ is then affine on $S$ and some restriction
is nontrivial. Minimality gives the same contradiction as in (M1).
\item[(M3)] Suppose $\deg_P(u)\ge4$. Restrict the motions of $P$
to $J$ and take their classes modulo $\T$. Only the zero class on the
resulting line admits a representative with entries in $\Q(p|_J)$.
Indeed, suppose a nonzero class admits such a representative. Choose
a motion of $P$ in this class and subtract a trivial motion so that its
restriction $q|_J$ is the given representative. Write
$q_i=Ap_i$ on four
neighbors. Then $q_u=-A^\top p_u$, so $p_u^\top Ap_u=0$.
Independence of $p_u$ forces $A$ to be skew-symmetric. At every other
neighbor the identity $p_u^\top(q_i-Ap_i)=0$ gives $q_i=Ap_i$.
The representative would then agree with a trivial motion on $B$
and hence belong to $\M(J+K_B)$, contrary to (M2).
\end{enumerate}
If $\deg_P(u)\le3$, every motion of $J$ extends, contrary to (M1).
Indeed, the coefficient rows in the equations for $q_u$ are the transposes of the columns for $u$ and its neighbors. There are at most four such columns, and they are independent.
At degree four, $J$ has two degrees of freedom. The motions affine on
$S$ form a proper subspace by (M1) and contain the restricted line, so they form precisely that line.
Since $\alpha_S=0$ has coefficients in $\Q(p|_J)$, the line would
be defined over this field, contrary to (M3).
Hence every vertex outside $S$ has degree at least five.

\section{Degree bounds and affine restrictions}\label{deg}

We first show that every vertex of $S$ has degree at least five in the minimal counterexample $P$.
For a vertex of degree five outside $S$, we then transfer the affine restriction from $S$ to its neighborhood.
In the next section this will rule out adjacent vertices of degree five outside $S$.

After deleting a vertex of $S$ we can no longer appeal to minimality,
since the remaining four velocities are always affine. Instead we
express the extension conditions as polynomial identities in the
position of the deleted vertex. We use the same argument below when
deleting two vertices outside $S$.

\begin{lemma}\label{inside}
Every vertex of $S$ has degree at least five in $P$.
\end{lemma}
\begin{proof}
Let $y\in S$ and $C=S\setminus\{y\}$. If $y$ has degree at most two, there is a
nonzero motion supported on $y$ alone. No linear map can vanish on the
four independent columns of $C$ and take a nonzero value at $p_y$,
contrary to (i).
If $y$ has degree three, $P-y$ has $1+3-3=1$ degree of freedom.
Choose a nontrivial motion over $\Q(p|_{P-y})$. The equations for
$q_y$ have the four independent coefficient rows given by $y$ and
its three neighbors, so the motion extends to $P$.
Since the extension is affine on $S$, we have $q_y=A_C(q)p_y$. The vertex
equation $p_y^\top A_C(q)p_y=0$ forces $A_C(q)$ to be skew-symmetric
since $p_y$ is generic over $\Q(p|_{P-y})$. Thus all distances in $C$ are fixed to first
order, whereas every nontrivial motion of $P$ changes each of them.

Suppose the degree is four. Then $D=N_P(y)$ is disjoint from $S$ because no pair in $S$ is fixed.
It remains to show that the sixteen pairs between $C$ and $D$ in Figure~\ref{fig:four} lie in $\cl P$.

\Needspace{15\baselineskip}
\begin{figure}[!hbt]
\centering\begin{tikzpicture}[font=\small]
\foreach \k in {0,1}{
\begin{scope}[xshift=\k*7.6cm]
\foreach \i in {1,...,4}{
 \draw[accent,thick] (0,1.6)--(2,.8*\i-.4);
 \ifnum\k=1 \foreach \j in {1,...,4}{
 \draw[ink!90,densely dashed,semithick] (2,.8*\i-.4)--(4.5,.8*\j-.4);}\fi}
\foreach \i in {1,...,4}{
 \fill[accent](2,.8*\i-.4) circle(2.3pt);
 \fill(4.5,.8*\i-.4) circle(2.3pt);}
\fill(0,1.6) circle(2.3pt) node[left]{$y$};
\node at (2,3.2){$D$};\node at (4.5,3.2){$C$};
\node at (2.2,-.18){\ifnum\k=0 $K_{\{y\},D}\subseteq E(P)$\else $K_{S,D}\subseteq\cl P$\fi};
\end{scope}}
\node at (6.05,1.6){$\Longrightarrow$};
\end{tikzpicture}
\caption{The four solid edges at $y$ and the sixteen dashed pairs shown to be fixed in the proof give $K_{S,D}$ in the closure, where $S=C\cup\{y\}$.}
\label{fig:four}
\end{figure}

Write $L$ for the two-dimensional motion space of $P-y$ modulo $\T$.
For $w\in D$ set $\beta_w(q)=q_w+A_C(q)^\top p_w$.
This vector records the four pairs we must check for $w$, since
$p_i^\top\beta_w=\sig_{iw}$ for $i\in C$. On a motion from $P$,
$q_y=A_C(q)p_y$, so the equation for $yw$ gives $p_y^\top\beta_w=0$.
At $z=p_y$ the forms $\ph_C(z,\cdot)$ and $z^\top\beta_w$ have a common
nonzero kernel vector in $L$, namely the restriction of a nontrivial
motion of $P$. It moves every pair in $C$. In a basis over
$\Q(p|_{P-y})$ the two-row minors are polynomials in $z$, so the forms
are dependent for all $z$. For distinct $i,j\in C$, substituting
$z=p_i\pm p_j$ gives
\[
            \ph_C(z,\cdot)=\pm\sig_{ij},\qquad
            z^\top\beta_w=\sig_{iw}\pm\sig_{jw}.
\]
As $\sig_{ij}\ne0$, both $\sig_{iw}$ and $\sig_{jw}$ are multiples of
$\sig_{ij}$. Thus all the $\sig_{iw}$ for $i\in C$ span at most a line,
since any nonzero one spans the others. These forms are obtained by pairing
$\beta_w$ with the four basis vectors. Its image therefore has
dimension at most one and is defined over $\Q(p|_{P-y})$.
Since $p_y$ is generic over this field, the only vector in the image
orthogonal to $p_y$ is zero. Hence $\beta_w=0$ on
the restrictions from $P$. All pairs between $C$ and $D$ are fixed,
and the pairs from $y$ to $D$ are edges. This gives the forbidden
$K_{S,D}$ in $\cl P$.
\end{proof}

\subsection{Deleting a vertex of degree five}

Deleting a vertex of degree five outside $S$ leaves three degrees of freedom.
The restrictions from $P$ form a line, but its definition involves the
deleted position by (M3). We enclose it in a plane defined without
that position by taking just one scalar consequence of $\alpha_S=0$.
Choose $x\in\R^4$ generic over $\Q(p)$ and use the same
linear form $\ell(q)=x^\top\alpha_S(q)$ for every deletion. This is
the first test in (1) for a vertex at $x$ joined to $S$. For a
vertex $u\notin S$ of degree five, write $J=P-u$ and $B=N_P(u)$.
We study the subspace $U=\ker(\ell|_{\M(J)})$ of motions of $J$.
The argument in (M3) above still applies after adjoining $x$ to the
coefficient field. We shall prove that the single equation $\ell=0$
implies affineness on both $S$ and $B$.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\expandafter\def\csname @captype\endcsname{figure}
\centering\begin{tikzpicture}[font=\small]
\draw[->,ink!55] (0,-1.28)--(0,1.6);
\draw[->,ink!55] (-3.3,0)--(3.3,0);
\draw[->,ink!55] (-1.7,-1.32)--(1.7,1.32);
\filldraw[draw=accent,fill=accent!10,fill opacity=.83]
 (-3,-.93)--(1.4,-.93)--(3,.93)--(-1.4,.93)--cycle;
\draw[very thick,orange!80!black] (-2.25,-.65)--(2.25,.65);
\fill[ink] (0,0) circle (1.8pt) node[below right] {$0$};
\node[accent] at (-.79,.55) {$U/\T$};
\node[above left,ink] at (-1.3,1.05) {$\M(J)/\T$};
\draw[orange!80!black] (1.65,.477)--(3.45,.68);
\node[right,orange!70!black] at (3.45,.68) {$\{[q|_J]:q\in\M(P)\}$};
\node[right,accent] at (3.45,-.62) {$\ell=0$};
\draw[accent] (2,-.23)--(3.45,-.62);
\end{tikzpicture}
\caption{In the three-dimensional motion space modulo trivial motions, $\ell=0$ cuts out a plane. The orange line consists of the restrictions of motions of $P$.}
\label{fig:motionflag}
\end{minipage}\par\medskip

\begin{lemma}\label{transfer}
Modulo trivial motions, $U$ has dimension two. This is the space of motions of $J$ affine on $S$.
It is also the space of motions affine on $B$. Every motion of $P$ is affine on $B$, and $K_B\cap\cl P=\varnothing$.
\end{lemma}
\begin{proof}
Put $k_0=\Q(p|_J)$ and $k=k_0(x)$. For a subfield $L$ of $\R$, an $L$-basis here means a real basis
whose vectors have coordinates in $L$, or, in a quotient by trivial
motions, whose classes have such representatives. A subspace is
defined over $L$ if it admits such a basis.
Deleting $u$ removes five independent rows and three velocity
coordinates, so the dimension modulo $\T$ rises from one to three.
By (M1) there is a motion over $k_0$ with $\alpha_S(q)\ne0$:
otherwise $\alpha_S$ would vanish on a $k_0$-basis of $\M(J)$.
Since $x$ is generic over $k_0$, $\ell(q)\ne0$. Thus $\dim(U/\T)=2$.

Let $R$ be the line of restrictions from $P$ in this plane
(Figure~\ref{fig:motionflag}).
The line $R$ is defined over $\Q(p)$ but not over $k_0$, by (M3). It cannot
be defined over $k$ either. In coordinates on $\M(J)/\T$ over $k_0$,
normalize a generator of $R$ by setting a nonzero entry to one.
If $R$ were defined over $k$, its normalized entries would belong to
$k\cap\Q(p)=k_0$, since $x$ is algebraically independent over $\Q(p)$.
Each component of $\alpha_S$ vanishes on $\T$ and on $R$.
If it induced a nonzero form on $U/\T$, its kernel would be a line
defined over $k$ and hence would have to equal $R$, a contradiction.
Thus $\alpha_S$ vanishes throughout $U$. Conversely, $\alpha_S=0$
implies $\ell=0$ by definition.

To transfer affineness to $B$ we need to know which pairs are fixed on $U$.
The type A and B exclusions apply to whole motion spaces, whereas $U$
is only a subspace. The following observation lets us pass from $U$ to $J$.
Any pair fixed on $U$ is fixed on $\M(J)$. Otherwise adding this pair
to $J$ cuts out a hyperplane containing $U$, hence exactly $U$.
This space is affine on $S$ and contains a restriction from $P$
nontrivial on $S$. Minimality therefore supplies a
$K_{4,5}$ with part $S$ in the new closure. The added pair is fixed on
$P$, so the same copy lies in $\cl P$, a contradiction.

A motion trivial on $B$ preserves $K_B$ and hence is trivial on $J$
by rigidity of $J+K_B$. Thus the restriction of $U/\T$ to $B$
is two-dimensional. To apply \cite[Lemma~4.2]{JT}, we show that the extension tests
are dependent on this space for every position of the new vertex.
In (1) use $B$ in place of $S$ and fix four
of its vertices. At $y=p_u$ both tests vanish on $R$, since these
motions extend to $P$. Their determinant on a $k$-basis of $U/\T$
is a polynomial in $y$ over $k$. It vanishes at $p_u$, whose entries
are independent over $k$, and hence vanishes identically.
The two forms thus remain dependent for every $y$ on the restriction
of $U$ to $B$, since both vanish on trivial motions. This restriction
contains all trivial motions on $B$ and has quotient dimension two.
By \cite[Lemma~4.2]{JT}, either
the restrictions are affine, four vertices are fixed relative to each
other, or the restrictions have type B. In the second case let $X$ be the four
vertices and take $v\in X$. Every pair in $X$ fixed on $U$ is fixed on $\M(J)$ as proved above.
Since $K_X\subseteq\cl J$ and the other
three edges from $u$ to $X$ remain in $P-uv$, every edge of
$K_{X\cup\{u\}}$ except $uv$ lies in $\cl(P-uv)$. As $K_5$ is a circuit,
$uv\in\cl(P-uv)$, contradicting independence of $P$.

To exclude the nonaffine type B case, follow the argument of
\cite[Lemma~6.2]{JT}. Pin a triangle $\Delta\subset B$ so that, for the
remaining vertices $a,b$, one has $q_b=\rho q_a$ on $U$ with
$\rho\ne0$. The vertex equations give $p_b^\top q_a=p_a^\top q_b=0$. The triangle and $ab$ are fixed on $U$ and thus on
$\M(J)$. On the pinned motions of $J$, the image of
$h(q)=q_b-\rho q_a$ has dimension at most one, since $h$ vanishes on the pinned subspace $U$ of codimension one. If it is zero,
\cite[Theorem~4.4]{JT} forces both velocities to vanish on every pinned
motion, contrary to injectivity of restriction to $B$ on $U/\T$. Thus the image is a line. If it is
orthogonal to all $p_c$ for $c\in\Delta$, the identity $(p_b-\rho p_a)^\top h(q)=-\rho\sig_{ab}(q)=0$
places $p_b-\rho p_a$ in the span of the triangle. The velocities on
$U$ then satisfy the dependence among the positions on $B$, so every motion
in $U$ is affine on $B$. Otherwise choose $c\in\Delta$ whose column pairs
nontrivially
with the line. Adding $ca,cb$ to $J$ forces $h=0$. On $U$ these two
conditions are proportional, so a nontrivial pinned motion survives.
By injectivity and the ratio condition it has $q_a\ne0$, again
contradicting \cite[Theorem~4.4]{JT}.

Thus $U$ is affine on $B$. If all of $\M(J)$ were affine there, (1)
would impose only one equation and $P$ would have at least two degrees
of freedom. Hence $U$ is the entire subspace affine on $B$.
Every motion of $P$ restricts to an element of $U$ and is therefore affine on $B$.
The nontrivial motion of $P$ is nontrivial on $B$ by rigidity of $J+K_B$.
Applying the type A exclusion in \cite[Theorem~4.4]{JT} to $P,B$ now rules
out every fixed pair in $B$.
\end{proof}

\section{Adjacency restrictions at vertices of degree five}\label{adjacency}

Let $Z$ be the set of vertices of degree five outside $S$. We allow
$N_P(u)=S$ for $u\in Z$. We shall prove three restrictions.
\begin{enumerate}
\item[(a)] $Z$ is independent.
\item[(b)] A vertex of $Z$ has at most one neighbor of degree six outside $S$.
\item[(c)] A vertex of degree seven outside $S$ has at most four neighbors in $Z$.
\end{enumerate}
By (a) and (b) there are at least four edges from each vertex of $Z$ to $S$
or to vertices of degree at least seven. By (c), at most four of these
edges can end at any one vertex of degree seven outside $S$. Counting
these edges will contradict the degree bound of Lemma~\ref{inside}.

The arguments in \cite[Sections~6--8]{JT} give related restrictions for
minimal counterexamples of types A and B. Our set $S$ has no fixed pair.
In the absence of a fixed pair we use Lemma~\ref{transfer}, and in (b)
we attach an extra vertex to $S$ to control the loss of freedom.

\subsection{Two adjacent vertices of degree five}

Following \cite[Lemma~6.7]{JT}, suppose $u,v\in Z$ are adjacent. The four-sets
$Y_u=N_P(u)\setminus\{v\}$ and $Y_v=N_P(v)\setminus\{u\}$ are disjoint
by Lemma~\ref{transfer}: a common neighbor $w$ would give an edge $vw$ inside $N_P(u)$. Deleting both vertices leaves $1+9-6=4$
degrees of freedom. Imposing $\ell=0$ leaves three, since the
restriction of a motion of $P-u$ on which $\ell\ne0$ survives.
For a motion of $P$, the velocity at $u$ must satisfy both the edge equations to $Y_u$
and the affine relation on $N_P(v)$ given by Lemma~\ref{transfer} applied to $v$. To compare these prescriptions
at $u$ and $v$ simultaneously, we use a single matrix.
Let $\mathcal D$ be the image of this three-dimensional space under
$q\mapsto A_{Y_u}(q)^\top+A_{Y_v}(q)$. Trivial motions contribute $K^\top+K=0$. With $k=\Q(p|_{P-\{u,v\}},x)$, the domain and the map are defined
over $k$, so $\mathcal D$ has a basis over $k$.
For a nontrivial motion of $P$ the resulting matrix $D$ satisfies
$Dp_u=D^\top p_v=0$. Indeed, the edges to $Y_u$ give
$q_u=-A_{Y_u}^\top p_u$, whereas the affine restriction to $N_P(v)$ gives
$q_u=A_{Y_v}p_u$. The same calculation applies at $v$.

Suppose $D\ne0$. In $\mathcal D$ the two subspaces given by $Mp_u=0$
and $M^\top p_v=0$ have nonzero intersection. We can choose a nonzero
matrix in the first by solving its equations over $k(p_u)$.
As $p_v$ is generic over this field, a nonzero column of the matrix
cannot be orthogonal to $p_v$, so the matrix lies outside the second. By symmetry,
neither subspace contains the other.
Their sum has dimension at least three and hence equals $\mathcal D$.
Thus $p_v^\top Mp_u=0$ for all $M\in\mathcal D$, which is impossible by
genericity applied to a nonzero matrix over its field of definition.

Hence $D=0$. With $A=A_{Y_u}(q)$, the velocities on $N_P(u)$
are $Ap_i$ and those on $N_P(v)$ are $-A^\top p_i$. The quadratic
form $p^\top Ap$ vanishes at all ten generic points, so $A$ is
skew-symmetric. Since $\M(P)/\T$ is a line, this would fix every pair in both neighborhoods,
contradicting Lemma~\ref{transfer} and proving (a).

\subsection{Deleting a neighbor of degree six}\label{v6}

For (b) we will compare the deletions of two degree-six neighbors of
the same vertex $u$. First consider just one such neighbor $v$.
We seek a relation among the velocities of motions satisfying $\ell=0$
in $P-\{u,v\}$ that persists after the second deletion.
Fix $u\in Z$ and let $v\in N_P(u)\setminus S$ have degree six. Put
\[
 \begin{aligned}
 J&=P-u,& J_v&=J-v,&Y&=N_P(u)\setminus\{v\},\\
 B&=N_J(v),& W_v&=\ker(\ell|_{\M(J_v)}),& U&=\ker(\ell|_{\M(J)}).
 \end{aligned}
\]
The sets $Y,B$ are disjoint and have sizes four and five respectively.
Indeed, $z\in Y\cap B$ would give an edge $vz$ inside $N_P(u)$,
contrary to Lemma~\ref{transfer}.
Modulo $\T$, the three motion spaces $\M(J_v),W_v,U$ have dimensions $3+5-3=5$,
four and two. Indeed, a motion of $J$ with $\ell\ne0$ restricts
to one on $J_v$ with the same value since $v\notin S$.
We identify $U$ with its image in $W_v$, since the
neighbors in $B$ determine the velocity at $v$. After deleting $u$, the five neighbors of $v$ are precisely
the vertices of $B$ (Figure~\ref{fig:neighbors}).

\par\medskip
\noindent\begin{minipage}{\linewidth}
\expandafter\def\csname @captype\endcsname{figure}
\centering\begin{tikzpicture}[font=\small]
\foreach \x/\n/\m/\col in {0/4/Y/accent,8/5/B/ink}{
 \filldraw[rounded corners=5pt,fill=\col!6,draw=\col]
 (\x-.46,-1.26) rectangle (\x+.46,1.26);
 \node[\col] at (\x,1.59) {$\m$};
 \pgfmathsetmacro{\a}{2.95+.2625*\x}
 \foreach \i in {1,...,\n}{
  \pgfmathsetmacro{\y}{2*(\i-1)/(\n-1)-1}
  \draw[\col,thick] (\x,\y)--(\a,0);
  \fill[\col] (\x,\y) circle (2pt);}
}
\draw[orange!80!black,very thick] (2.95,0)--(5.05,0);
\foreach \x/\t/\d in {2.95/u/5,5.05/v/6}{
 \node[circle,draw=ink,fill=white,inner sep=3pt] at (\x,0) {$\t$};
 \node[font=\footnotesize] at (\x,-.82) {$\deg_P(\t)=\d$};}
\node at (4,1.1) {$Y\cap B=\varnothing$};
\end{tikzpicture}
\caption{Only edges incident with $u$ or $v$ in $P$ are shown. The positions and velocities at the four vertices of $Y$ determine $A_Y(q)$, while the five vertices of $B$ give the extension test at $v$.}
\label{fig:neighbors}
\end{minipage}\par\medskip

For $w\in B$ write $\beta_w(q)=q_w+A_Y(q)^\top p_w$.
Take any four-set $X\subset B$. There are two ways to describe $U$
inside $W_v$, namely
\[
 \begin{aligned}
  U&=\{q:p_v^\top\alpha_B(q)=\ph_X(p_v,q)=0\}\\
   &=\{q:p_v^\top\beta_w(q)=0\ (w\in B),\ \ph_Y(p_v,q)=0\}.
 \end{aligned}\tag{2}
\]
The first line uses the extension test (1). The second uses the fact that
the extension must have $q_v=A_Y(q)p_v$ by Lemma~\ref{transfer}.
Conversely, with this choice of $q_v$ the second line gives exactly the five incident edge equations and the vertex equation. The value of $\ell$ is unchanged since $v\notin S$.
Every pair in $Y$ has a nonzero edge form on $U$, since $U$ contains the restrictions from $P$ and Lemma~\ref{transfer} applies.
To bound how many of the $\beta_w$ can vanish simultaneously, we show
that for $D\subseteq B$,
\[
       \dim\bigl(\{q\in U:\beta_w(q)=0\ (w\in D)\}/\T\bigr)\le 5-|D| .          \tag{3}
\]
For a trivial motion $q_i=Kp_i$, we have $\beta_w(q)=(K+K^\top)p_w=0$, so the quotient is well defined. To prove (3), note that the map $q\mapsto\ph_Y(\cdot,q)$ is injective on $U$ modulo
trivial motions. Indeed, $\ph_Y(\cdot,q)=0$ makes $A_Y$ skew-symmetric. By Lemma~\ref{transfer}
the extension to $v$ also agrees with $A_Y$, so the motion is trivial on
$N_P(u)$ and hence on $J$ by the rigidity of $J+K_{N_P(u)}$ in (M2). For $w\in D$, the identity $q_w=-A_Y^\top p_w$ gives $\ph_Y(p_w,q)=-p_w^\top q_w=0$. Thus on the indicated subspace the quadratic forms
vanish on the $5+|D|$ generic points of $Y\cup\{v\}\cup D$, which
impose independent conditions on a ten-dimensional space by the
argument in Lemma~\ref{reduce}. Thus the image and the quotient in
(3) have dimension at most $10-(5+|D|)=5-|D|$.

The next lemma lets us compare $U$ in (2) with the plane
obtained by placing $v$ at a second generic point, and later with a
space arising from a different deletion.
\begin{lemma}\label{span}
Let $k$ contain $\Q(p|_{J_v},x)$ and suppose the four coordinates of
$p_v$ are algebraically independent over $k$. Let $\T\subseteq L\subseteq W_v$ have
a basis modulo trivial motions represented over $k$, and assume
$\sig_{ij}|_L\ne0$ for all $ij\in K_Y$. If $L\cap U$ is nontrivial
then $L+U=W_v$.
\end{lemma}
\begin{proof}
Work modulo $\T$ and suppose $L+U\ne W_v$. Since $\dim W_v=4$
and $\dim U=2$,
\[
 \dim L-\dim(L\cap U)=\dim(L+U)-\dim U\le 3-2=1.
\]
Fix $w\in B$. At $z=p_v$ the forms $z^\top\beta_w$ and
$\ph_Y(z,\cdot)$ both annihilate $L\cap U$ by (2). Its annihilator
in $L^*$ has dimension at most one. On a $k$-basis of $L$ modulo $\T$,
all $2\times2$ minors of the matrix of these forms are polynomials in
$z$ over $k$. They vanish at $p_v$ and therefore vanish identically.

For distinct $i,j\in Y$, put $z=p_i\pm p_j$. Using $A_Yp_i=q_i$
and the vertex equations gives
\[
 z^\top\beta_w=\sig_{iw}\pm\sig_{jw},\qquad
 \ph_Y(z,q)=(p_i\pm p_j)^\top(q_i\pm q_j)=\pm\sig_{ij}(q).
\]
Since $\sig_{ij}|_L\ne0$, both the sum and the difference on the left
are multiples of $\sig_{ij}$ on $L$. Thus any two of the four forms
$p_i^\top\beta_w|_L=\sig_{iw}|_L$ are dependent. The $p_i$ form a
basis, so the coordinate forms of $\beta_w$ in the dual basis span
at most a line. Hence $\dim\beta_w(L)\le1$.

If the image is zero then $\beta_w(L\cap U)=0$. Otherwise the image
is a line with a nonzero generator $b\in k^4$. Now $p_v^\top b\ne0$
by genericity, so (2) again gives $\beta_w(L\cap U)=0$. This holds for every $w\in B$, so (3) with
$D=B$ gives $\dim((L\cap U)/\T)\le5-5=0$, a contradiction.
\end{proof}

In (2) the linear tests pair $p_v$ with $\alpha_B$ in one description
and with the five vectors $\beta_w$ in the other. In fact the vectors
themselves are proportional, even before we impose the tests.
\begin{lemma}\label{propbeta}
There are scalars $t_w$ such that $\beta_w=t_w\alpha_B$ on $W_v$
for all $w\in B$. At least two are nonzero.
\end{lemma}
\begin{proof}
For each $w$, we will show that the two rows $z^\top\alpha_B$ and
$z^\top\beta_w$ have rank at most one for generic $z$.
We follow the argument of \cite[Lemma~7.4]{JT}, adjoining $x$ to
the ground field. We take $z$ generic over $\Q(p|_{J_v},x)$, over which $W_v$ and the coefficients of the tests in (2) are defined. By (2), the linear forms $z^\top\alpha_B$ and
$\ph_X(z,\cdot)$ on $W_v$ are independent for generic $z$, since
their common kernel at $z=p_v$ is $U$ and has codimension two.

We first show that two jointly generic choices of $z$ give four
independent forms. Take $p_v$ and a second point $z'$ generic over
$\Q(p,x)$. Let $L$ be the common kernel of the two forms at $z'$.
As for $U$, genericity gives $\dim L=2$ and $\sig_{ij}|_L\ne0$ for
every $ij\in K_Y$. Indeed, adjoining the row $\sig_{ij}$ to the
two tests gives rank three at $p_v$ by its nonvanishing on $U$.
The same minor remains nonzero at $z'$.
If $L\cap U$ were nontrivial, Lemma~\ref{span}
with $k=\Q(p|_{J_v},x,z')$ would give $L+U=W_v$. Yet
$\dim(L+U)=4-\dim(L\cap U)<4=\dim W_v$, a contradiction. Hence
the four forms have trivial common kernel, as required.

Fix $w$ and suppose the two-row matrix
\[
 F(z)=\begin{pmatrix}z^\top\alpha_B\\ z^\top\beta_w\end{pmatrix}
\]
has generic rank two.
At $z=p_v$ the two rows are independent by genericity and
annihilate $U$ by (2). Their kernel in $W_v$ is therefore $U$.
Both $\ph_X(p_v,\cdot)$ and $\ph_Y(p_v,\cdot)$ vanish there.
Appending either quadratic row to $F(z)$ thus gives $3\times3$ minors
that vanish at $p_v$ and hence identically over $\Q(p|_{J_v},x)$.
Thus both quadratic rows lie in the row space of $F(z)$ wherever it has rank two.
For generic $z$ the two independent rows $z^\top\alpha_B,\ph_X(z,\cdot)$ therefore span the row space of $F(z)$. In particular the four rows of $F$ at two jointly generic points are independent.

To contradict generic rank two, we count the columns of $Y$ and $B$
where the rank must drop. This requires a polynomial expression for
the quadratic rows, valid also at those exceptional columns.
For $T\in\{X,Y\}$, we claim the polynomial identity
\[
                     \ph_T(z,\cdot)=h_T(z)F(z)
\]
for a \emph{linear} coefficient row $h_T$. Choose a generic basis,
solve for the coefficients at the four basis vectors, and extend them
linearly. Put $E(z)=\ph_T(z,\cdot)-h_T(z)F(z)$.
For distinct basis vectors $a,b$ the parallelogram identity gives
$E(a+b)+E(a-b)=2E(a)+2E(b)=0$. The change from $(a,b)$ to
$(a+b,a-b)$ is invertible over $\Q$, so the new pair is jointly
generic. By the four-row independence above, the row spaces of $F$
at these two points intersect trivially. Since each error lies in
its respective row space, both vanish.
The basis values determine the diagonal coefficients, and the six
sums then determine all mixed coefficients.

For $i\in Y$, $\ph_Y(p_i,q)=p_i^\top q_i=0$, so $h_Y(p_i)=0$
whenever $F(p_i)$ has rank two. Two such
vertices would give $\ph_Y(p_i+p_j,\cdot)=0$, contrary to
$\sig_{ij}|_U\ne0$. Thus the rank is at most one at three or more
points of $Y$. For $i\in B$, $\ph_X(p_i,\cdot)$ is a multiple of
$p_i^\top\alpha_B$. It vanishes on $X$, and the remaining case follows
from $p_i^\top\alpha_B=-\lambda_i\ph_X(p_i,\cdot)$ for $i\in B\setminus X$. The second component of
$h_X$ is a nonzero linear form by the independence in the first line
of (2). It vanishes whenever $i\in B$ and $F(p_i)$ has rank two.
At most three generic columns lie in its kernel, giving at least two
more points of rank at most one in $B$.

Of these five points take four as a basis. Their row spaces together
span dimension four by linearity of $F$ and the four-row independence
above. They therefore form a direct sum of lines. Expand the fifth
point in that basis. All four coefficients are nonzero, so any
nonzero left null vector at the fifth point annihilates each of the
four matrices separately. It would annihilate $F(z)$ identically,
contrary to generic rank two.

Thus the rows are proportional for generic $z$. Comparing their
ratios on a generic basis and on each pairwise sum gives one common
ratio, since the first rows at two generic points are independent.
This gives $t_w$. If $t_w=0$ for all $w$ in a four-set $D$, then (3) would give
$\dim(U/\T)\le1$, contrary to Lemma~\ref{transfer}.
\end{proof}

\subsection{A star on the five vertices}

To prove (b) we will compare $J-v_1$ and $J-v_2$ for two
degree-six neighbors $v_1,v_2$ of $u$ outside $S$. Completing $S$
to a clique could impose more than two independent conditions. We therefore add a single vertex at the
same generic point $x$ in both graphs and join it to the five vertices
of $S$. We denote this operation by $+xS$. By (1), a motion extends
uniquely if it satisfies two scalar equations, the first of which is
$\ell=0$. Thus the dimension drops by at most two. This modification
of the argument in \cite[Section~7]{JT} gives the following lemma.

\begin{lemma}\label{star}
The graph $J_v+xS+K_Y$ is rigid.
\end{lemma}
\begin{proof}
Pin $Y$. The motions restrict to $W_v$ and $A_Y=0$, so
$q_w=t_w\alpha_B(q)$ for $w\in B$. Choose two vertices with nonzero
coefficients. Their velocities have the same fixed ratio in every
motion. Pinning any three points of $Y$ already pins the fourth,
so the type B exclusion of \cite[Theorem~4.4]{JT} makes both velocities
zero. Hence all velocities on $B$ vanish. Set $q_v=0$ to extend
to $J$. The extension vanishes on $N_P(u)$, so rigidity of $J+K_{N_P(u)}$ by (M2) gives triviality on $J$. The velocity at $x$ is uniquely
determined by the velocities on $S$.
\end{proof}

\Needspace{17\baselineskip}
Suppose now that $u$ has two neighbors $v_1,v_2$ of degree six
outside $S$. For $i=1,2$ let
\[
 Y_i=N_P(u)\setminus\{v_i\},\qquad B_i=N_J(v_i),\qquad
 J_i=J-v_i,\qquad J_0=J-\{v_1,v_2\}.
\]
Write $W_i=\ker(\ell|_{\M(J_i)})$ for $i=0,1,2$.
Both paths in Figure~\ref{fig:restrictions} restrict motions to $J_0$. Each restriction is injective because the surviving neighbors determine the missing velocity.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[font=\small,
 space/.style={draw=ink,rounded corners=3pt,minimum width=31mm,minimum height=9mm,fill=ink!4},
 map/.style={->,thick,ink}]
\node[space] (u) at (0,0) {$J:\ 3\to 2\ (U)$};
\node[space] (a) at (4.8,1) {$J_1:\ 5\to 4\ (W_1)$};
\node[space] (b) at (4.8,-1) {$J_2:\ 5\to 4\ (W_2)$};
\node[space] (w) at (9.6,0) {$J_0:\ 7\to 6\ (W_0)$};
\draw[map] (u.north east)--node[above,accent] {$-v_1$} (a.west);
\draw[map] (u.south east)--node[below,orange!80!black] {$-v_2$} (b.west);
\draw[map] (a.east)--node[above,orange!80!black] {$-v_2$} (w.north west);
\draw[map] (b.east)--node[below,accent] {$-v_1$} (w.south west);
\end{tikzpicture}
\caption{Two deletion orders. Arrows between boxes restrict motions after deleting the indicated vertex. Within each box the dimensions modulo trivial motions are shown before and after imposing $\ell=0$, with the resulting space in parentheses.}
\label{fig:restrictions}
\end{figure}

The intersection
$\Delta=Y_1\cap Y_2$ has size three. By Lemma~\ref{transfer}, no edge lies inside $N_P(u)$. Thus the vertices $v_1,v_2$ are
nonadjacent and $B_i\subseteq V(J_0)\setminus\Delta$. Since the
extensions at $v_1,v_2$ can be made simultaneously, the images of
$W_1,W_2$ in $W_0$ intersect in $U$. Deleting the two nonadjacent
vertices from $J$ removes ten independent edge rows and six velocity
coordinates, so $\dim(\M(J_0)/\T)=3+10-6=7$. A motion of $J$ with
$\ell\ne0$ restricts to one with the same value of $\ell$ on $J_0$.
Thus $\dim(W_0/\T)=6$. Since $4+4-2=6$, we obtain
$W_1+W_2=W_0$.

\paragraph{Passing from one deletion to both.}
Lemma~\ref{propbeta} and $p_c^\top\beta_w=\sig_{cw}$ for $c\in Y_1$ give on $W_1$ the identity
\[
    \sig_{cw}(q)=t_w p_c^\top\alpha_{B_1}(q)
       \quad(c\in\Delta,\ w\in B_1).                               \tag{4}
\]
To use (4) after deleting both vertices we need it on $W_0$.
Since $W_1+W_2=W_0$, it suffices to prove it on $W_2$.
We will apply Lemma~\ref{span} to a subspace of $W_2$ defined without $p_{v_2}$.
On $U/\T$ the three forms
$p_c^\top\alpha_{B_1}$ have trivial common kernel. Indeed, we also
have $p_{v_1}^\top\alpha_{B_1}=0$, and the four columns form a basis.
Thus $\alpha_{B_1}=0$ on the common kernel, so every $\beta_w$ vanishes there by Lemma~\ref{propbeta}. Apply (3) with $D=B_1$.

To meet the nonvanishing hypothesis of Lemma~\ref{span}, choose a rational linear combination $f$ of the three forms that
is nonzero and independent of each edge form of $K_{Y_2}$ on $U$.
This is possible since the three forms span $(U/\T)^*$ and
only finitely many lines are excluded. Their inverse images are proper planes in coefficient space, so by density we may choose rational triples successively outside those planes and the span of the preceding choices. Let $f_w$ be the corresponding
combination on the left of (4), and let $L$ be the common kernel in
$W_2$ of $f$ and all $f_w$. The defining equations of $L$ do not involve the scalars $t_w$,
and $v_2\notin B_1$, so $L$ is defined over $\Q(p|_{J_2},x)$.
Its intersection with $U$ is the kernel of $f$ there, a line on which
each edge form of $K_{Y_2}$ is nonzero. Lemma~\ref{span} gives
$L+U=W_2$. The equation $f_w=t_w f$ holds on both summands. Taking
three independent choices of coefficient triples proves (4) on $W_2$
and hence on $W_0$.

\paragraph{Producing a forbidden ratio.}
The graph $P'=J_0+xS+K_\Delta$ has at least $7-2-3=2$ degrees of
freedom, and its motions restrict to $W_0$. Pin $\Delta$. Choose
$a,b\in B_1$ with $t_a,t_b\ne0$ and put
$\rho=t_b/t_a$, $D_\Delta=\langle p_c:c\in\Delta\rangle$. By (4),
\[
        q_b-\rho q_a\in D_\Delta^\perp,\qquad
        (p_b-\rho p_a)^\top(q_b-\rho q_a)=-\rho\sig_{ab}(q).
\]
The three forms $\sig_{cb}$ for $c\in\Delta$ have trivial common
kernel on these pinned motions. Indeed, if all vanish, (4) and $t_b\ne0$ give
$p_c^\top\alpha_{B_1}=0$ for all $c\in\Delta$, so $\sig_{cw}=0$ for
all $w\in B_1$. Thus
each $q_w$ for $w\in B_1$ is orthogonal both to $D_\Delta$ and to $p_w$,
so $q_w=0$. Extend by $q_{v_1}=0$ to $J_2+xS+K_{Y_2}$ and use
Lemma~\ref{star}.

It remains to force $q_b-\rho q_a$ to vanish without losing every
nontrivial motion. This difference already lies on a line, so we
need just one more independent orthogonality condition.
If $p_b-\rho p_a\notin D_\Delta$, add $ab$ to $P'$. A nontrivial motion
survives. Now $q_b-\rho q_a$ is orthogonal to $D_\Delta$ and to
$p_b-\rho p_a$, so it vanishes. If $q_b=0$, all three $\sig_{cb}$
would vanish. Thus $q_b\ne0$ in the surviving pinned motion, contrary
to the type B exclusion.

If $p_b-\rho p_a\in D_\Delta$, then $(p_b-\rho p_a)^\top(q_b-\rho q_a)=0$
already gives $\sig_{ab}=0$ throughout. We need a new pinned triangle
to supply a direction outside $D_\Delta$. Since the three forms have
trivial common kernel on a space of dimension at least two, we can
choose two independent ones $\sig_{c_1b},\sig_{c_2b}$. Join a
new generic vertex $z$ to $a,b,c_1,c_2$. The four independent columns at its neighbors determine the new velocity
from the edge equations, leaving only the vertex equation as
a possible constraint on the old velocities. Since the two chosen forms are independent, at least
one remains nonzero on the resulting space.
The identities $\sig_{c_i b}=\rho\sig_{c_i a}$ from (4) and $\sig_{ab}=0$ from the preceding calculation
are unchanged by subtracting a trivial motion. Pin the new triangle
$c_1,c_2,z$. Using also the edges $za,zb$, we see that $q_b-\rho q_a$ is orthogonal to
$p_{c_1},p_{c_2},p_z,p_b-\rho p_a$. The first two and the last
span $D_\Delta$ by independence of $p_a,p_b,p_{c_1},p_{c_2}$, and $p_z$ lies outside it. Hence
$q_b=\rho q_a$, with $q_b\ne0$ in some pinned motion since one of the
forms $\sig_{c_i b}=p_{c_i}^\top q_b$ is nonzero. This again
violates the type B exclusion and proves (b).

\subsection{A vertex of degree seven}\label{seven}

To prove (c), suppose that $w\notin S$ has degree seven and neighbors
$u_1,\ldots,u_5\in Z$. We adapt the dimension count in \cite[Section~8]{JT}
under the present hypotheses. Put
\[
 J=P-\{u_1,\ldots,u_5\},\quad J_0=J-w,\quad
 Y_i=N_P(u_i)\setminus\{w\},\quad D=N_J(w).
\]
By (a) and Lemma~\ref{transfer}, the $Y_i$ are four-sets in $J_0$
disjoint from the two vertices of $D$.
Figure~\ref{fig:seven} records the edges lost in the two deletions.

\begin{figure}[!htb]
\centering\begin{tikzpicture}[font=\small]
\foreach \i in {1,...,5}{
 \draw[ink] (1.5,2.47)--(3.35,1.05*\i-.68) coordinate (u);
 \draw[accent,fill=accent!5,rounded corners=5pt](5.13,1.05*\i-1.08) rectangle (5.87,1.05*\i-.28);
 \foreach \j in {0,...,3}{\draw[black!50](u)--(5.5,{1.05*\i-.98+.20*\j});
 \fill[accent](5.5,{1.05*\i-.98+.20*\j}) circle(1.6pt);}
 \node at (6.35,1.05*\i-.68){$Y_{\i}$};
 \node[draw,circle,fill=white,inner sep=1.8pt] at (u){$u_{\i}$};}
\foreach \y in {1.92,3.02}{\draw[ink](1.5,2.47)--(0,\y);\fill (0,\y) circle(2pt);}
\node at (-.35,2.47){$D$};
\node[draw,circle,fill=white,inner sep=2pt] at (1.5,2.47){$w$};
\node at (10.8,3.32){$P\xrightarrow{\ -u_1,\ldots,-u_5\ } J\xrightarrow{\ -w\ }J_0$};
\node at (10.8,2.47){$5\cdot5+2=27,\qquad 6\cdot3=18$};
\node at (10.8,1.62){$1+27-18=10$};
\end{tikzpicture}
\caption{Each $u_i$ has four neighbors in $Y_i$ besides $w$. The sets $Y_i$ may overlap. The deletions remove 27 edge equations and 18 velocity coordinates.}
\label{fig:seven}
\end{figure}

 Removing the five pairwise
nonadjacent $u_i$ deletes $25$ edges. Removing $w$ then deletes just
the two edges to $D$. All these rows were independent in $P$, and
six vertices account for $18$ velocity coordinates. Thus $\M(J_0)$
has $1+27-18=10$ degrees of freedom. A motion of $P-u_1$ on which
$\ell$ is nonzero restricts to $J_0$ without changing its values on
$S$. Hence $U_0=\ker(\ell|_{\M(J_0)})$ has dimension nine.

Restore $w$ first. The affine restrictions on the five neighborhoods
give five prescriptions for its velocity, which must agree. The two
edges from $w$ to $D$ must also be preserved. We collect these
conditions in $\Phi$ and keep the vertex equation separate.
Abbreviate $A_i=A_{Y_i}(q)$, and define on $U_0$
\[
 \begin{aligned}
 \Phi(y)q&=\big( ((A_i-A_1)y)_{i=2}^5,\
        (y^\top(q_b+A_1^\top p_b))_{b\in D}\big),\\
 W&=\{q:\Phi(p_w)q=0,\ \ph_{Y_1}(p_w,q)=0\}.
 \end{aligned}
\]
Here $W$ consists of the motions extending to $w$ with $q_w=A_i p_w$
simultaneously for all five neighborhoods. On $W$, imposing the five
equations $\ph_{Y_i}(p_{u_i},q)=0$ gives an extension to $P$ by
$q_{u_i}=-A_i^\top p_{u_i}$. This also satisfies the equation for $wu_i$
because $q_w=A_i p_w$. Conversely, Lemma~\ref{transfer}
gives every motion of $P$ this way, with injective restriction.

Their common kernel on $W/\T$ identifies with the line $\M(P)/\T$.
We claim that these five equations are independent on $W/\T$. If one followed from the others,
the remaining equations would define the same line over the field
$\Q(p|_{P-u_i},x)$, since neither $W$ nor the remaining equations involve $p_{u_i}$. Every class on that line satisfies all five equations, so it comes from $P$.
Extending a nonzero class over this field by the formulas for $q_w$ and $q_{u_j}$ ($j\ne i$) to
$P-u_i$ would contradict (M3) with $x$ adjoined. Thus
$\dim(W/\T)=6$. Moreover, if all $A_i$ are skew-symmetric, a motion in
$W$ extends to $P$ and preserves the pairs in $Y_1$, so is trivial.

For a trivial motion all $A_i$ equal the same skew matrix, so $\Phi(y)$
annihilates $\T$. We represent its rows in a basis of $U_0/\T$ over
$k=\Q(p|_{J_0},x)$. Since $W$ has codimension three and the vertex
equation adds at most one condition, $\Phi(p_w)$ has rank two or three. It is the maximum rank of $\Phi(y)$ since the minors have coefficients in $\Q(p|_{J_0},x)$ and $p_w$ is generic over this field.
We show in either case that the $A_i$ coincide on $W$.

To see why this suffices, suppose that they coincide. Then a single quadratic form, vanishing on
$Y_1\cup\{w\}$, determines the motion modulo $\T$. Such forms have
only five degrees of freedom, one fewer than we need.
\paragraph{Rank two.}
If all $A_i$ agree on $U_0$, they agree on $W$ as required.
Otherwise some $A_i-A_1$ is nonzero on $U_0$. Choose two generically
independent rows $F(y)$ of $\Phi(y)$, the first from this difference.
Let $d=|Y_i\cap Y_1|$. In a basis containing the $d$ common columns
the first row vanishes at those columns. Hence the common kernel
$V_0\subseteq U_0$ of $F(y)$ for all $y$ satisfies $\dim(V_0/\T)\ge9-(8-d)=d+1$. Indeed, linearity in $y$ reduces the kernel calculation to four basis
vectors. At a common column $p_j$ we have $(A_i-A_1)p_j=q_j-q_j=0$.
Thus the first row imposes at most $4-d$ independent conditions and the second at most four.

For $q\in V_0$ we have $\Phi(y)q=0$ identically, since the two rows
span the row space for generic $y$. It follows that all $A_j$ agree and $q_b=-A_1^\top p_b$ for $b\in D$.
The form $\ph_{Y_1}(\cdot,q)$ vanishes at the $10-d$ points of
$Y_1\cup Y_i\cup D$. If the form is zero, then $q\in W$ and every
$A_j$ is skew-symmetric, so $q$ is trivial. Thus $[q]\mapsto\ph_{Y_1}(\cdot,q)$ injects $V_0/\T$ into a
space of dimension at most $d$, a contradiction. Hence the $A_i$ agree on $U_0$.

\paragraph{Rank three.}
Choose three generically independent rows $F(y)$ of $\Phi(y)$.
At $p_w$ their rank is three by genericity, so
$\dim(\ker F(p_w)/\T)=9-3=6$. As $W\subseteq\ker F(p_w)$ and
$\dim(W/\T)=6$, equality holds. On $W$ we have $A_i p_w=A_1p_w$,
so $\ph_{Y_i}(p_w,\cdot)$ vanishes there for every $i$. Thus each $\ph_{Y_i}(y,\cdot)$ belongs to the row space
wherever $F(y)$ has rank three, by the identities of the four-row
minors. To find columns common to all the $Y_i$, we will locate the points
where the rank drops, as in Lemma~\ref{propbeta}. We first need the
analogue of the independence of four rows at two points.
We claim that the nine rows at three generic choices of $y$
are independent on $U_0/\T$. Take $p_w$ as the first point and choose the other two jointly generic
over $k(p_w)$. This triple suffices since the determinant is polynomial
over $k$. For a common
kernel vector $q$, linearity gives $F(y)q=0$ on the hyperplane spanned
by the three choices. Every $\ph_{Y_i}(y,q)$ vanishes on the dense
subset of rank three there and hence on the entire hyperplane.
It is divisible by the defining linear form of the hyperplane.
The rank-three locus is dense there because a maximal minor is
nonzero at $p_w$. By joint genericity over $k$, adjoining any one
of the four columns of $Y_i$ to the three choices gives a basis.
Thus these four columns are outside the hyperplane and are zeros
of the quadratic form. The remaining linear factor therefore vanishes
on a basis. All $A_i$ are skew-symmetric, and $q\in\ker F(p_w)=W$ is trivial.

As in Lemma~\ref{propbeta}, write $\ph_{Y_i}(y,\cdot)=h_i(y)F(y)$
with $h_i$ linear. The parallelogram argument applies because the six
rows at two generic points are independent. If $F$ has rank three at
two columns of $Y_i$, then $h_i$ vanishes there by the vertex equations. Evaluation at their
sum would give a zero edge form, contrary to Lemma~\ref{transfer}.
Each $Y_i$ therefore has at least three points of rank at most two.
Four distinct such points would be a basis, forcing all rows to lie
in a space of dimension at most eight. The nine independent rows rule
this out. Hence the same three points belong to all $Y_i$, and on $W$
the $A_i$ agree on those three columns and on $p_w$, which together form a basis.

In either case the common matrix gives an injection
$[q]\mapsto\ph_{Y_1}(\cdot,q)$ on $W/\T$. Adding a trivial motion
does not change this form. If it vanishes identically, all $A_i$ are
skew-symmetric and $q$ is trivial as shown above. The image of the map consists of quadratic
forms vanishing on the five points of $Y_1\cup\{w\}$ and has dimension
at most five. This contradicts $\dim(W/\T)=6$ and proves (c).

\subsection{The degree sum}

Write $d_S$ for the sum of the degrees in $S$ and $T$ for the vertices
of degree at least seven outside $S$. Since all vertices outside $S$ have degree at least five,
subtracting six at every vertex from the degree sum $6n-14$ gives
\[
                 |Z|=d_S-16+\sum_{w\in T}(\deg_P(w)-6).
\]
Counting edges from $Z$ to $S\cup T$ at their other ends gives the following bounds.
\begin{center}\small
\begin{tabular}{ll}
\toprule
Other endpoint & Upper bound\\\midrule
All vertices of $S$ & $d_S$\\
Each vertex of degree 7 in $T$ & $4$ \quad (c)\\
Each vertex of degree $d\ge8$ in $T$ & $d\le4(d-6)$\\\bottomrule
\end{tabular}
\end{center}
By (a) and (b), each vertex of $Z$ has at least four neighbors in
$S\cup T$. By (c) a vertex of degree seven in $T$ contributes at most four
such incidences, while $d\le4(d-6)$ for $d\ge8$. Consequently
\[
        4|Z|\le d_S+4\sum_{w\in T}(\deg_P(w)-6).
\]
Eliminating $|Z|$ cancels the entire contribution of $T$ and gives
$3d_S\le64$. Lemma~\ref{inside} gives $d_S\ge25$. This contradiction
proves Theorem~\ref{aff}.\hfill$\square$

\paragraph{Relation to the five-point argument of Jackson and Tanigawa.}
We use \cite[Lemma~4.2 and Theorem~4.4]{JT} directly. Compare \cite[Lemmas 5.3 and 6.6]{JT} for the
deletion and neighborhood properties, \cite[Corollary 7.8 and Lemma 7.9]{JT}
for the degree-six argument, and \cite[Proposition~5.10]{JT} for
the degree count. The remaining arguments require some modifications since no pair in $S$ is fixed.
In Lemma~\ref{reduce} we use the symmetry of the two rank-one perturbations
in \cite[Claim~5.5 in the proof of Lemma~5.4]{JT} to differentiate
the equations for the quadric through nine points.
Lemma~\ref{inside} identifies the four opposite vertices forced by a
degree-four vertex in $S$. Lemma~\ref{transfer} adapts the argument of
\cite[Lemmas~6.1, 6.2 and 6.4]{JT} without assuming that the restriction of $U$ to $S$
has dimension one modulo trivial motions. Section~\ref{v6} uses the linear algebra of
\cite[Lemmas~7.2--7.4]{JT}. From Lemma~\ref{star} onward the five-edge star
replaces $K_S$, so the proof can proceed without first determining the
dimension of that restriction. Section~\ref{seven} adapts the proof of
\cite[Lemmas~8.1--8.4]{JT} in this setting.

\section{Equivalent placements and the distances between neighbors}\label{apply}

To prove Theorem~\ref{main}, we subtract the squared length equations
at $v$ in pairs. When a distance in the neighborhood changes,
the resulting affine system leaves either a plane
of possible positions for $v$ or all of $\R^3$. In the first case we
obtain a partial reflection. In the second we use Theorem~\ref{aff} to deduce $B_v$.

Let $G$ be $4$-connected and redundantly rigid. As before, write
$H=G-v$ and $W=N_G(v)$, and put $n=|V(G)|$. Assume $s_v=3(n-1)-6-r(H)=1$.
Then $r(H)=3n-10$ and $r(G)=3n-6$.
Since $r(G)-r(H)=4$ and deleting any one edge at $v$ leaves $G$
rigid, the remaining $|W|-1$ edges must raise the rank by four.
Thus $|W|\ge5$. Although $H$ has one
degree of freedom, $H+K_W$ is rigid. Indeed, any infinitesimal motion
of $H+K_W$ restricts to a rigid motion on $W$ and hence extends to
$G$ by assigning the corresponding velocity to $v$. The extension is trivial by rigidity of $G$.
Thus $r(H+K_W)>r(H)$, so $D_v=K_W\setminus\cl H$ is nonempty.
We return to ordinary coordinates in $\R^3$. Here $p,q$ denote two
placements, whereas in Sections~\ref{motions}--\ref{adjacency} they
denoted positions and velocities. Adjoining a tuple of vectors to a
field means adjoining all their scalar coordinates.

Recall that $B_v$ means that
$|W|=5$ and the five vertices have at least four common neighbors
in $\cl H$. The pairs required by $B_v$ need not be edges of $H$.

Let $p$ be a generic placement of $G$ and let $q$ be an equivalent
placement in which some distance within $W$ differs from its value
in $p$. The two realizations of $H$ need not be joined by a continuous
motion. We fix both realizations of $H$ and determine the possible positions
of $v$ in each for which the incident edges have the same lengths.
As in Section~\ref{intro}, we subtract one squared distance equation
from each of the others. The dimension of the resulting affine
space of positions of $v$ in the first realization will distinguish the two cases.

\begin{proof}[Proof of Theorem~\ref{main}]
\emph{The field of the two realizations.}
We first show that at least two coordinates of $p_v$ remain algebraically
independent after we specify $p|_H$ and the shape of $q|_W$. Since $H$ has
one degree of freedom, specifying $q|_W$ up to isometry costs at most
one independent parameter beyond the coordinates of $p|_H$.
At a generic placement the transcendence degree over $\Q$ of the squared
lengths of any set of edges equals its rigidity rank. To see this,
choose a transcendence basis among the squared lengths. The partial
derivatives with respect to its members extend to the coordinate field,
by extending the basis and using separability in characteristic zero.
More explicitly, write the coordinates as $z_\ell$ and the chosen
squared lengths as $f_1,\ldots,f_r$. The extended derivations
$\partial_j$ satisfy
\[
 \sum_\ell \frac{\partial f_i}{\partial z_\ell}\,\partial_j z_\ell
 =\partial_j f_i=\delta_{ij}.
\]
Thus the corresponding Jacobian rows are independent. For each remaining
squared length $g$, differentiate its minimal polynomial over
$\Q(f_1,\ldots,f_r)$. The coefficient of $dg$ is nonzero by separability,
so $dg$ lies in the span of the $df_i$.

After applying an isometry we may assume that $q$ is generic. Indeed, its squared edge lengths agree with those at $p$ and so have
transcendence degree $r(G)=3n-6$. Put one point at the origin, a second
on the first axis and a third in the plane of the first two axes.
All squared edge lengths are polynomials in the remaining $3n-6$
coordinates, which must therefore be algebraically independent. In particular
the configuration spans space. Applying a translation and a rotation depending on six parameters
algebraically independent over the normalized coordinates gives a generic placement. For
instance, use the Cayley transform of
a skew-symmetric matrix for the rotation. The normalized configuration
and its orthonormal frame can be recovered algebraically from the
result, and hence so can the six parameters. This argument uses only
the rigidity of $G$ and applies also when $s_v=0$ in Section~\ref{algorithm}.

Set ${\mathbb K}=\Q(p_i:i\ne v)$. Normalize $q$ using a frame on four points of
$W$, denote the resulting placement by $Q$, and put
${\mathbb L}={\mathbb K}(Q_i:i\in W)$. The field
$E_0=\Q(\|Q_i-Q_j\|^2:ij\in E(H))$ lies in ${\mathbb K}$ by equivalence.
Let $E_1$ be the field of all squared distances on $Q|_H$.
Since $Q$ is congruent to the generic placement $q$, the transcendence
degrees of $E_0,E_1$ over $\Q$ are the ranks of $H$ and of the complete graph on its vertices, namely
$3(n-1)-7$ and $3(n-1)-6$, respectively. Hence
$\operatorname{trdeg}_{E_0}E_1=1$.

To recover the normalized coordinates, take the first frame point
as origin, indexed locally by $0$. Write $d_{ij}$ for the distance
between points $i,j$. The Gram entries of the displacement vectors are
$(d_{0i}^2+d_{0j}^2-d_{ij}^2)/2$. The three other frame vectors have
a nonsingular Gram matrix. Realizing them in triangular coordinates
uses only arithmetic and square roots. Inner products with these three
vectors then determine each remaining point by a linear system.
Thus $Q|_H$ is algebraic over $E_1$. If $\{t\}$ is a transcendence
basis for $E_1/E_0$, the coordinates are algebraic over $\mathbb K(t)$
as well, since $E_0\subseteq\mathbb K$. Consequently
\[
 \operatorname{trdeg}_{\mathbb K} {\mathbb L}\le1,\qquad
 \operatorname{trdeg}_{\mathbb L} {\mathbb L}(x)\ge2,\qquad x=p_v .
\]
The last inequality uses the independence of the three coordinates
of $x$ over ${\mathbb K}$.
Indeed, the tower law gives
\[
 3\le\operatorname{trdeg}_{\mathbb K}\mathbb L(x)
 =\operatorname{trdeg}_{\mathbb K}\mathbb L
 +\operatorname{trdeg}_{\mathbb L}\mathbb L(x).
\]
The arrows below denote inclusions. The field $M$ contains the normalized coordinates of all vertices of $H$, whereas only those of $W$ are adjoined to $\mathbb K$ in $\mathbb L$. We will differentiate in $M$ in Case~2 to obtain a motion of all of $H$.
\begin{center}
\begin{tikzpicture}[font=\small,>=stealth]
\node (e) at (0,0) {$E_0$};
\node (f) at (2,0.55) {$E_1$};
\node (k) at (2,-.55) {$\mathbb K$};
\node (l) at (4,-.55) {$\mathbb L$};
\node (x) at (6.1,-.55) {$\mathbb L(x)$};
\node[anchor=west] (m) at (5.4,.55) {$M=\mathbb K(Q_i:i\in V(H))$};
\draw[->](e)--(f);\draw[->](e)--(k);\draw[->](k)--(l);\draw[->](l)--(x);
\draw[->](f)--(m.west);\draw[->](l)--(m.west);
\end{tikzpicture}
\end{center}

Write $y=Q_v$. The incident edges give $\|x-p_i\|^2=\|y-Q_i\|^2$
for each $i\in W$. Fix $j\in W$ and put $d_i=\|Q_i\|^2-\|p_i\|^2$ for $i\in W$.
Subtracting the equation for $j$ gives
\[
 2(Q_i-Q_j)^\top y=2(p_i-p_j)^\top x+d_i-d_j .
\]
Three independent differences $Q_i-Q_j$ suffice to solve for $y=Tx+b$ over
${\mathbb L}$. Substitution into the remaining differences defines an affine subspace of $\R^3$
over ${\mathbb L}$ containing $x$. Its dimension is at least two by the lower
bound on $\operatorname{trdeg}_{\mathbb L} {\mathbb L}(x)$. Thus it is a plane or all of $\R^3$.

Before separating the two cases, we show that every pair in $D_v$
must change length between the two realizations.
If ${\mathbb L}/{\mathbb K}$ were algebraic, all three coordinates of $x$ would be
independent over ${\mathbb L}$. The original distance equations, after substitution,
would hold identically. Comparing quadratic and linear terms would give
$T^\top T=I$ and $Q_i=Tp_i+b$ for every $i\in W$, contrary to the
change of distance. Hence $\operatorname{trdeg}_{\mathbb K} {\mathbb L}=1$.
Moreover, for every $ij\in D_v$, the squared distance $\|Q_i-Q_j\|^2$
is transcendental over ${\mathbb K}$. Indeed, $ij\notin\cl H$ means that $r(H+ij)=r(H)+1$.
Thus adjoining this squared distance
to $E_0$ already raises the transcendence degree by one, so all
other squared distances in $Q|_H$ are algebraic over the enlarged
field. If this squared distance were algebraic over ${\mathbb K}$, the Gram matrix reconstruction above would
make ${\mathbb L}/{\mathbb K}$ algebraic as well, contradicting $\operatorname{trdeg}_{\mathbb K}\mathbb L=1$. In particular every unchanged pair in
$W$ belongs to $\cl H$, since its original squared distance lies in ${\mathbb K}$.

\medskip
\noindent\emph{Case 1. The difference equations define a plane.}
Choose affine coordinates $s,t$ on the plane over $\mathbb L$.
Since $\mathbb L(s,t)=\mathbb L(x)$ at $x$, the transcendence degree
bound makes $s,t$ algebraically independent. Each distance equation
is polynomial in these coordinates and hence holds on the whole plane.
Its quadratic terms
show that the restriction of $x\mapsto Tx+b$ is an isometry there.
Extend the inverse of this plane isometry to an isometry of $\R^3$
and apply it to $Q$. Then $Q_v=p_v$, and for $i\in W$ the points $p_i$ and $Q_i$ are equidistant from each
point of the plane. Their orthogonal projections onto the plane
coincide, as do their
unsigned distances from it.

Partition the neighbors off the plane into $L,R$ according as their
signed distances from the plane change sign or remain unchanged.
Let $I$ consist of the neighbors on the plane. Among pairs in $W$, exactly those across $L,R$ change length. The change
in squared distance is four times the product of the two original
signed heights. Both classes are nonempty since some length changes,
and $D_v\subseteq K_{L,R}$ since every unchanged pair lies in $\cl H$.
Figure~\ref{fig:reflection} shows this reflection in cross section.
Three points of $I$ together with $p_v$
would be coplanar, contrary to genericity. Thus $|I|\le2$.
If one class consisted of a single vertex $i$, every pair of
$W\setminus\{i\}$ would lie in $\cl H$. A nontrivial infinitesimal
motion of $H$ would therefore be rigid on this set. Extending that rigid
motion to $v$ would give a nontrivial motion of $G-vi$, contradicting
redundant rigidity. This proves the first alternative.

\medskip
\noindent\emph{Case 2. The difference equations hold throughout space.}
Comparison of linear and constant terms in the differences gives
\[
 p_i=T^\top Q_i+c,\qquad
 \|Q_i\|^2-\|p_i\|^2=2b^\top Q_i+d\qquad(i\in W),
\]
with $c,d$ independent of $i$. Both sets of points span space, so $T$
is invertible. In particular the two neighborhoods have the same
affine dependencies, and the difference of squared norms is an affine
function of $p_i$.

To apply Theorem~\ref{aff}, we need an infinitesimal motion that
respects these dependencies and changes at least one distance in $W$ to first order.
We obtain it by differentiating the second realization while keeping
the first realization of $H$ fixed.
We saw that $M$ is algebraic over $\mathbb K(t)$ and that $\mathbb L\subseteq M$
has transcendence degree one over $\mathbb K$. Thus any one of the
squared distances indexed by $D_v$ is a transcendence basis of $M/\mathbb K$.
Choose a derivation $\partial$ of $M=\mathbb K(Q_i:i\in V(H))$ over ${\mathbb K}$ sending the squared
distance of one pair in $D_v$ to $1$. This is possible by the
transcendence just proved, followed by extension along a transcendence
basis and then through an algebraic extension. All squared edge lengths of $H$ lie in $E_0\subseteq\mathbb K$,
so their derivatives vanish. Thus $u_i=\partial Q_i$ gives an
infinitesimal motion of $H$, nontrivial by the chosen derivative. For each affine
dependency $a$ of $p|_W$ defined over ${\mathbb K}$, differentiation gives
\[
        \sum_i a_i u_i=0,\qquad \sum_i a_i Q_i^\top u_i=0 .
\]
Indeed $\sum a_i=0$ and $\sum a_i p_i=0$ imply
$\sum a_i Q_i=0$ and $\sum a_i\|Q_i\|^2=\sum a_i\|p_i\|^2$ by the
two affine identities above. The derivation annihilates the coefficients $a_i$ and both
right-hand sides. If $Z$ has columns $(1,Q_i^\top)^\top$ and $R$ has
columns $(-Q_i^\top u_i,u_i^\top)^\top$, the two differentiated
equations say $Ra=0$ whenever $Za=0$ for $a$ over $\mathbb K$.
The relation space has a basis over $\mathbb K$ since it is also
the relation space of the lifted $p_i$. Thus $Za\mapsto Ra$ is well defined.
Hence on $W$ the
homogeneous velocities $(-Q_i^\top u_i,u_i^\top)^\top$ are the images of
$(1,Q_i^\top)^\top$ under a single linear map. Since $Q|_H$ is congruent
to the generic $q|_H$, the rigidity rank is unchanged. As $s_v=1$,
every motion is a multiple of this one plus a trivial motion.
By Section~\ref{motions}, a trivial motion takes each homogeneous
point to its velocity by a single skew-symmetric matrix. Thus every
motion is affine on the neighborhood.

The normalized coordinates of $Q$ are not generic. We must therefore
check that affineness survives the return to $q$.
For an isometry $x\mapsto Ox+t$, the matrices acting on homogeneous
points and velocities are respectively
\[
 P=\begin{pmatrix}1&0\\ t&O\end{pmatrix},\qquad
 P^{-\top}=\begin{pmatrix}1&-t^\top O\\0&O\end{pmatrix}.
\]
Indeed, the transformed velocity has last three entries $Ou_i$ and
first entry $-(OQ_i+t)^\top Ou_i$. A common map $A_0$ from points to
velocities is therefore replaced by $P^{-\top}A_0P^{-1}$. Undo the normalization and scale
each point and its velocity by the same $c_i$, with the $c_i$ jointly
algebraically independent over $\Q(q)$. This gives the generic
homogeneous coordinates required in Theorem~\ref{aff}.

Write $z_i=c_i(1,q_i^\top)^\top$ for the resulting points and $w_i$
for the transformed velocities, so $w_i=Az_i$
on $W$. Choose five vertices $S\subseteq W$ containing the pair of $D_v$
used to define $\partial$.
For this pair $ij$, we have $\partial\|Q_i-Q_j\|^2=1$,
so $z_i^\top w_j+z_j^\top w_i=-c_ic_j/2\ne0$. This motion is nontrivial
on $S$, and all motions are affine there. Thus Theorem~\ref{aff}
supplies four vertices $D$ on the opposite side of a
$K_{4,5}$ in $\cl H$. For $j\in D$, the edge equations make $w_j+A^\top z_j$
orthogonal to every $z_i$ with $i\in S$. These columns span $\R^4$,
so $w_j=-A^\top z_j$. For $i\in W$ and $j\in D$ with $i\ne j$, the pair form is then
$z_i^\top w_j+z_j^\top w_i=-z_i^\top A^\top z_j+z_j^\top Az_i=0$. Such pairs are fixed
since this motion spans the motion space modulo trivial motions.
For any pair in $W$, we can choose a five-element subset of $W$
containing both this pair and the pair used to define $\partial$.
The last assertion of Theorem~\ref{aff} shows that the chosen subset
contains no fixed pair. Thus no pair in $W$ is fixed. If $j\in D\cap W$, the pairs from $j$ to $S$ would be fixed
inside $W$, a contradiction. Hence $D\cap W=\varnothing$. If $|W|\ge6$, the
vertex equations on $W\cup D$ force $z^\top Az$ to vanish on at least ten
generic points, hence identically by the dimension count in the proof of Lemma~\ref{reduce}. This would make the motion trivial on $W$.
We conclude that $W=S$, giving $B_v$ and $D_v=K_W$.

\medskip
\noindent\emph{The obstruction $B_v$.}
We prove that $B_v$ precludes generic global rigidity when $s_v=1$.
We no longer assume that an equivalent placement changes a distance
within $W$. Suppose $B_v$ holds. Choose four common neighbors $D$ of $W$ in $\cl H$.
Adding $K_{W,D}$ to $G$ gives a graph $G^+$ containing $K_{5,5}$
with parts $W$ and $D\cup\{v\}$. Since $K_{W,D}\subseteq\cl H$, we have $r(G^+-v)=r(H)$,
so deletion of $v$ still leaves one degree of freedom. Since $H+K_W$ is rigid, $K_W\not\subseteq\cl H$.
Together with $K_{W,D}\subseteq\cl H$ this gives condition (ii) of
Theorem~\ref{aff} for $S=W$, whence
$D_v=K_W$.

It remains to exclude global rigidity. We shall show that the five edges at
$v$ force the $vv$ entry of every stress matrix of $G^+$ at a generic placement to vanish,
which rules out a positive semidefinite stress matrix of rank $n-4$.

We recall the stress notation used below. At a placement $p$ of a graph
$F$, an equilibrium stress is a system of symmetric edge weights
$\omega_{ij}$ satisfying
$\sum_{j\in N_F(i)}\omega_{ij}(p_i-p_j)=0$ at each vertex $i$.
These weights form the left kernel of the differential of the squared
edge-length map, of dimension $|E(F)|-r(F)$ at a generic placement.
The associated stress matrix has off-diagonal entries $-\omega_{ij}$
on edges and zero on nonedges. Its diagonal is chosen to give zero row
sums. The equilibrium equations then put the three coordinate columns,
as well as the constant column, in its kernel.

Fix any generic placement of $G^+$. The kernel of
restriction of equilibrium stresses to the star of $v$ consists of the
stresses of $G^+-v$ extended by zero. Thus the image has dimension
$5-r(G^+)+r(G^+-v)=1$. Let $\alpha$ and $\beta$ be nonzero affine
dependencies on $W$ and $D\cup\{v\}$, respectively. Set
$\omega_{ij}=\alpha_i\beta_j$ on the edges of this $K_{5,5}$, with
$i\in W$, and set all other weights to zero. The affine dependencies
give equilibrium at every vertex, and each sums to zero, so the stress
matrix has zero diagonal. Since any four points are affinely independent,
$\beta_v\ne0$. This stress therefore spans the image upon restriction,
and every stress matrix at this placement has zero $vv$ entry.

If $G^+$ were generically globally rigid, the theorem of Connelly, Gortler and
Theran~\cite[Theorem~2.10]{CGT} would give a generic placement with a
positive semidefinite stress matrix of rank $n-4$. Write this matrix as $\Omega$.
For each $i\ne v$ the principal minor on $\{i,v\}$ is nonnegative,
so $0\le\Omega_{ii}\Omega_{vv}-\Omega_{iv}^2=-\Omega_{iv}^2$.
Thus its $v$-column vanishes and the coordinate vector $e_v$ lies in its kernel. The other points span space,
so this vector is independent of the four columns of affine function
values already in the kernel. This contradicts the rank. Thus $G^+$,
and hence $G$, fails to be generically globally rigid.

Finally suppose that the partition in the first alternative is impossible.
If $B_v$ fails, the dichotomy just proved forces all distances in $W$
to agree in every pair of equivalent placements with the first generic.
Assume in addition that $H+K_W$ is generically globally rigid.
Its global rigidity at the restricted placement aligns the two copies of $H$. Distances to
four affinely independent neighbors then determine $v$, so $G$ is
generically globally rigid. Conversely,
given a counterexample on $H+K_W$, keep the generic placement
fixed and align the other placement with it on $W$. Place $v$ at the
same point in both, choosing its coordinates algebraically independent
over those of the first placement. This gives a counterexample on $G$.
Together with the obstruction $B_v$, this proves the equivalence.
\end{proof}

\section{A cover criterion for the bipartite obstruction}\label{cover}

The edges of the $K_{4,5}$ in the definition of $B_v$ belong to
$\cl H$ but need not belong to $H$. We characterize the graphs
satisfying $s_v=1$ and $B_v$ in terms of a cover of $E(H)$ by a
complete bipartite graph and a family of cliques. Counting pairs shared by these graphs gives an upper
bound on the rank of their union. We shall see that condition (C3)
forces equality and puts all twenty bipartite pairs in the closure. In Section~\ref{completion} we shall use the restrictions
on how these cliques meet to show that, if $G*v$ is globally rigid,
the bipartite graph alone covers $H$.

We retain $H=G-v$ and $W=N_G(v)$ but do not assume $s_v=1$ in
the cover test. Suppose $|W|=5$. Choose four vertices $A\subseteq V(H)\setminus W$,
and put $C=A\cup W\cup\{v\}$ and $P_0=K_{A,W}$. Consider a possibly
empty sequence $X_1,\ldots,X_k\subseteq V(H)$ with the following properties.
\begin{enumerate}
\item[(C1)] Each $X_i$ has at least five vertices and meets each of $A,W$
in at most one vertex. Also $|X_i\cap X_j|\le2$ for $i\ne j$ and
$|X_i\cap\bigcup_{j<i}X_j|\le4$.
\item[(C2)] $E(H)\subseteq P_0\cup\bigcup_i K_{X_i}$.
\item[(C3)] With $m_e=\mathbf1_{e\in P_0}+\sum_i\mathbf1_{e\in K_{X_i}}$,
\[
          20+\sum_i(3|X_i|-6)-\sum_{e:m_e>0}(m_e-1)
                  =3(n-1)-7.                                    \tag{5}
\]
\end{enumerate}
\Needspace{16\baselineskip}
Here $n=|V(G)|$. The twenty gray pairs common to both panels of Figure~\ref{fig:restore} form $P_0$. The pairs of $P_0$ need not be edges of $H$.
Restoring $v$ replaces $P_0$ by $K_{A\cup\{v\},W}$ on $C$, and the
resulting family covers $G$. Replacing $20=r(K_{4,5})$ by $24=r(K_{5,5})$ in (5) then gives
$3n-6$ on the right. To verify both ranks, use generic homogeneous
columns as in Section~\ref{motions}. On $A$ the four point columns $p_i$ form a basis, so the velocities
$q_i$ determine a matrix $M$ by $q_i=Mp_i$. The edge equations force
$-M^\top$ on the opposite part and hence $M$ on the fifth vertex
of $A\cup\{v\}$, if present. The vertex equations require the form
$z^\top Mz$ to vanish at all vertices. By the dimension count in the proof of Lemma~\ref{reduce}, this
leaves one or zero dimensions modulo skew matrices, respectively,
giving ranks $3\cdot9-6-1=20$ and $3\cdot10-6=24$.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[font=\small]
\foreach \k in {0,1}{
\begin{scope}[xshift=\k*6.7cm]
\foreach \i in {0,...,3}{
 \foreach \j in {0,...,4}{\draw[ink!45,thin] (.68*\i+.34,1.65)--(.68*\j,0);}
}
\ifnum\k=1
 \foreach \j in {0,...,4}{\draw[blue!75!black,thick] (-.58,1.65)--(.68*\j,0);}
 \fill[blue!75!black] (-.58,1.65) circle (2.1pt) node[above] {$v$};
\fi
\foreach \i in {0,...,3}{\fill[ink] (.68*\i+.34,1.65) circle (2pt);}
\foreach \j in {0,...,4}{\fill[accent] (.68*\j,0) circle (2pt);}
\node[above] at (1.36,1.65) {$A$};
\node[below] at (1.36,0) {$W$};
\node at (1.36,-.83) {\ifnum\k=0 $r(K_{A,W})=20$\else $r(K_{A\cup\{v\},W})=24$\fi};
\end{scope}}
\draw[->,thick] (3.55,.82)--(5.32,.82) node[midway,above] {$+v$};
\end{tikzpicture}
\caption{Restoring the star of $v$ adds five blue edges but increases the rank by four. The gray pairs belong to the cover and need not all be edges of $H$. In Figure~\ref{fig:flexible}(a), equation (5) reads $20+5\cdot9-6=59$.}
\label{fig:restore}
\end{figure}

\begin{theorem}\label{coverthm}
Let $v$ have degree five in a $4$-connected redundantly rigid graph $G$.
The following conditions are equivalent.
\begin{enumerate}
\item[(a)] $s_v=1$ and $B_v$ holds.
\item[(b)] There exist a four-element set $A$ and a sequence $X_1,\ldots,X_k$
satisfying (C1)--(C3).
\end{enumerate}
In this case $A$ is unique and $G$ fails to be generically globally rigid.
\end{theorem}

\begin{proof}
Assume (b). We bound $r(H+P_0)$ from above by the left side
of (5). Redundant rigidity will give the same number as a lower bound
for $r(H)$, so adding $P_0$ does not increase the rank.
Put $C_i=\bigcup_{j\le i}K_{X_j}$ with $C_0=\varnothing$
and $D_i=C_{i-1}\cap K_{X_i}$. All ends of $D_i$ lie among the at
most four old vertices of $X_i$ in (C1). The six edges of a generic
tetrahedron are independent, so $r(D_i)=|D_i|$. Submodularity gives
\[
 r(C_i)-r(C_{i-1})\le r(K_{X_i})-r(D_i)=3|X_i|-6-|D_i|.
\]
Each pair of $P_0\setminus C_k$ increases the rank by at most one.
A pair in $t>0$ cliques is counted in the $D_i$ exactly $t-1$ times.
It contributes one further repetition if it belongs to $P_0$. Hence
\[
 \sum_i|D_i|+|P_0\cap C_k|=\sum_{e:m_e>0}(m_e-1).
\]
By (C2), $H+P_0$ is contained in $C_k\cup P_0$. Summing gives
\[
 r(C_k\cup P_0)\le\sum_i(3|X_i|-6-|D_i|)+20-|P_0\cap C_k|.
\]
Using (5) and redundant rigidity yields
\[
  3n-6-4\le r(H)\le r(H+P_0)\le3(n-1)-7.
\]
For the first inequality, delete one edge incident with $v$ and then
remove its four remaining edges. Equality throughout gives $s_v=1$
and $P_0\subseteq\cl H$, which gives $B_v$.

Conversely, assume (a) and choose four common
neighbors $A$ in $\cl H$. We will use the maximal cliques of $\cl H$
on at least five vertices as our $X_i$. For (C1) we must first rule
out pairs of $\cl H$ internal to either $A$ or $W$. Since $H+K_W$ is rigid and $s_v=1$,
we have $D_v\ne\varnothing$. By Theorem~\ref{aff} no pair within $W$
is fixed. To see the same for $A$, take generic homogeneous columns
$p_i$ and a motion $q\in\M(H)$ nontrivial on $W$. The four columns on $A$ form a basis, so write
$q_a=Np_a$ for $a\in A$. For $i\in W$ the edge equations give
$p_a^\top(q_i+N^\top p_i)=0$ for all $a\in A$.
Thus with $M=-N^\top$ we have $q_i=Mp_i$ on $W$ and $q_a=-M^\top p_a$ on $A$. The nonzero quadratic form $z^\top Mz$
vanishes at all nine points. A fixed pair $a,b\in A$ would force
it to vanish also at $p_a+p_b$, since the cross term
$p_a^\top M p_b+p_b^\top M p_a$ is the negative of the left side
of the motion equation for $ab$. This extra evaluation is independent
for generic points. In the unit sphere example in the proof of Lemma~\ref{reduce},
normalize the nine columns to $x_4=1$ in the coordinate order of that lemma. This only rescales each
evaluation by a nonzero factor, so the form is still unique up to scale.
The midpoint of any two distinct points lies strictly inside the sphere.
Thus the determinant of the ten evaluations is nonzero in this example
and hence at generic points. Thus no pair in $A$ is fixed.
At a fifth common neighbor $j$, the equations with $W$ would again
force $q_j=-M^\top p_j$ since the columns on $W$ span $\R^4$.
Its vertex equation would make the form vanish at ten generic points. This proves uniqueness of $A$.

It remains to account for pairs outside these maximal cliques.
By \cite[Theorem~1.1]{JT}, the generic rigidity matroid is the maximal
abstract $3$-rigidity matroid. We may therefore apply
Clinch, Jackson and Tanigawa~\cite[Theorems~4.5 and~6.3]{CJT}.
The maximal cliques admit
an ordering as in (C1) and, writing
$F_0=\cl H\setminus\bigcup_i K_{X_i}$, we have
\[
 r(H)=|F_0|+\sum_i(3|X_i|-6)
       -\sum_{e:t_e>0}(t_e-1),\qquad t_e=\sum_i\mathbf1_{e\in K_{X_i}} .
\]
The restrictions on intersections with $A$ and $W$ follow from the
previous paragraph. Every edge of $F_0$ is a coloop in $\cl H$,
since deleting it lowers this rank upper bound by one.

To obtain (C2) it suffices to show that $F_0\subseteq P_0$.
Suppose $e\in F_0\setminus P_0$. Being a coloop, $e$ must belong to
$E(H)$, since $E(H)$ spans $\cl H$ and deleting a coloop lowers the rank.
Adding the star of $v$ to $\cl H$ raises the rank by four.
Even after removing $e$, the gain is at most four. Indeed, consider the $K_{5,5}$ with parts $W$ and $A\cup\{v\}$.
All its edges off the star lie in $P_0$, whereas $e\notin P_0$.
The affine dependence coefficients $\alpha_i,\beta_j$ on these parts give a stress $\omega_{ij}=\alpha_i\beta_j$ avoiding $e$
and nonzero on the star. Deleting the coloop lowers the rank by one, and the stress
expresses one row of the star as a linear combination of the other
four and the remaining rows of $\cl H$. Hence $r(G-e)\le (3n-10)-1+4=3n-7$,
contrary to redundant rigidity.
We conclude that $F_0\subseteq P_0$, giving (C2).
Each pair of $P_0$ with $t_e>0$ adds one repetition when $P_0$ is included.
The other pairs of $P_0$ are precisely $F_0$, so replacing $|F_0|$ by
$20-|\{e\in P_0:t_e>0\}|$ in the rank formula gives (5).
The last assertion about $G$ follows from Theorem~\ref{main}.
\end{proof}

The ordering condition here applies only to the $X_i$. The proof
counts the remaining bipartite edges individually. In particular it
requires no compatible position for $C$ in that ordering.

\section{When completion removes the bipartite obstruction}\label{completion}

Suppose that $s_v=1$ and $B_v$ holds. We show that $G*v=H+K_W$ can be
generically globally rigid only if $G\cong K_{5,5}$. In the cover of
Theorem~\ref{coverthm} replace $K_{A,W}$ by the clique on $A\cup W$.
This increases the rank of that block by one and leaves the repeated
pairs unchanged. The union of the resulting cliques contains $G*v$,
so it too must be globally rigid if $G*v$ is. We first use the
rank of a stress matrix to bound from below the number of repeated
pairs in a clique cover of a generically globally rigid graph.
The intersection conditions in Theorem~\ref{coverthm} give a strictly
smaller upper bound whenever $k>0$.

\begin{lemma}\label{count}
Let a rigid graph on $N$ vertices be the union of $b$ cliques $K_{Y_i}$,
each on at least four vertices. Suppose that at a generic placement its
equilibrium stress space is the direct sum of the stress spaces of
the cliques, extended by zero off their respective edge sets. Put
$h=\sum_i|K_{Y_i}|-|\bigcup_i K_{Y_i}|$.
If the graph is generically globally rigid, then $h\ge6(b-1)$.
\end{lemma}
\begin{proof}
For $N=4$ each clique is the whole graph and equality holds.
Suppose $N\ge5$. Bases of stress spaces can be chosen as rational
functions of the coordinates, so the direct sum property and all
dimensions hold at every generic placement. Put $u=\sum_i|Y_i|-N$ and $m_i=|K_{Y_i}|$. By rigidity the dimension of the stress
space of the union is $\sum_i m_i-h-(3N-6)$. By the direct sum
hypothesis it is $\sum_i(m_i-(3|Y_i|-6))$. Cancelling gives
\[
                 3N-6=\sum_i(3|Y_i|-6)-h,\qquad 3u-h=6(b-1).
\]
For each clique, all columns of its stress matrices lie in a common
space of dimension $|Y_i|-4$. They vanish off $Y_i$ and are orthogonal
there to the constant column and the three coordinate columns. By
\cite[Theorem~2.10]{CGT}, generic global rigidity gives a stress matrix
of rank $N-4$ at some generic placement. By the direct sum hypothesis, every column of this matrix lies in the
sum of the spaces described above. Hence
$N-4\le\sum_i(|Y_i|-4)$, or $u\ge4(b-1)$. Substitution proves the bound.
\end{proof}

\begin{theorem}\label{collapse}
Let $G$ be $4$-connected and redundantly rigid. Suppose $s_v=1$
and $B_v$ holds. If $H+K_W$ is generically globally
rigid, then $G\cong K_{5,5}$.
\end{theorem}
\begin{proof}
Take the ordered maximal cliques from the proof of Theorem~\ref{coverthm} and put
$Y_0=A\cup W$. The graph
$J=K_{Y_0}\cup\bigcup_{i=1}^k K_{X_i}$ contains $H+K_W$ and is
therefore generically globally rigid. Its number $h$ of repeated edges
is the correction term of (5), since each pair shared by $X_i$ and
$Y_0$ belongs to $P_0$. Replacing $20$ by $21=r(K_9)$ in (5) thus gives
$3(n-1)-6=r(J)$, since $J$ is rigid on $n-1$ vertices.

We verify the direct sum hypothesis of Lemma~\ref{count}. In a
vanishing sum of clique stresses, the stress on $K_{Y_0}$ must be
supported on $P_0$, since by (C1) only pairs in $P_0$ can occur in
both $K_{Y_0}$ and a clique $K_{X_i}$. But $r(P_0)=20=|P_0|$ by Section~\ref{cover}.
Thus this stress vanishes. In reverse order, the stress on $K_{X_i}$
can now be supported only on edges within
$X_i\cap\bigcup_{j<i}X_j$. These at most four vertices span an
independent complete graph, so each stress vanishes. Write
$\mathcal C=\{Y_0,X_1,\ldots,X_k\}$. By definition, the sum of the clique edge
counts exceeds $|E(J)|$ by $h$. The sum of the clique
ranks exceeds $r(J)$ by the same $h$ by (5) with $21$ in place of
$20$. Subtracting gives
\[
 \sum_{Z\in\mathcal C} (|K_Z|-r(K_Z))=|E(J)|-r(J).
\]
Thus the direct sum has the full dimension of the stress space.

Lemma~\ref{count} now gives $h\ge6k$. To see why the first few
cliques cannot contribute enough repetitions, suppose $k>0$. Start with $Y_0$ and add the $X_i$ in order. Set
\[
 a_i=\left|X_i\cap\bigcup_{j<i}X_j\right|,\qquad
 t_i=\left|(Y_0\cap X_i)\setminus\bigcup_{j<i}X_j\right|.
\]
The number of repeated edges at step $i$ is at most
$\binom{a_i}{2}+\mathbf 1_{t_i>0}$. The first term counts every
possible pair with both ends in earlier $X_j$'s. Any remaining
repetition must be the unique possible pair shared with $Y_0$
by (C1), and at least one of its ends is counted by $t_i$.
Now $a_1=0$, $a_2\le2$ when present, $a_i\le4$ throughout, and
$\sum_i t_i\le9$ since each vertex of $Y_0$ contributes only at its
first occurrence among the $X_i$. For $k=1$ use $\mathbf1_{t_1>0}\le1$.
For $k\ge2$ sum the bounds using $\mathbf1_{t_i>0}\le t_i$. This gives
\[
 h\le1\quad(k=1),\qquad
 h\le 1+6(k-2)+9=6k-2\quad(k\ge2).
\]
Both bounds contradict Lemma~\ref{count} with $b=k+1$. Hence $k=0$.
With no $X_i$, (C2) places every edge of $H$ in $K_{A,W}$.
Any vertex outside $A\cup W\cup\{v\}$ would be isolated in $G$.
Thus $n=10$, and adding the star puts $G$ inside $K_{A\cup\{v\},W}$. Redundant rigidity
requires at least $3n-5=25$ edges, proving equality.
\end{proof}

\par\medskip
\noindent\begin{minipage}{\linewidth}
\expandafter\def\csname @captype\endcsname{figure}
To see how the bound $h\ge6k$ fails in an example, take the five cliques in Figure~\ref{fig:flexible}(a) in chain order. Here $J$ is not globally rigid. Write $\delta_i$ for the number of repeated edges contributed by $X_i$. In Figure~\ref{fig:overlaps}, even $h_0$, deleted from $G$, occurs in two blocks.\par\medskip
\centering\begin{tikzpicture}[font=\small]
\foreach \i in {0,...,5}{\coordinate (x\i) at ({2.65*cos(150-60*\i)},{1.63*sin(150-60*\i)});}
\foreach \i [evaluate=\i as \j using {int(mod(\i+1,6))}] in {0,...,5}{
 \draw[ink,thick](x\i)--node[fill=white,inner sep=1pt]{$h_{\i}$}(x\j);}
\foreach \i in {1,...,5}{\node[draw=ink,fill=white,rounded corners=2pt] at (x\i){$X_{\i}$};}
\node[draw=accent,fill=accent!10,rounded corners=2pt] at (x0){$Y_0$};
\node at (7,0){\renewcommand{\arraystretch}{1.25}\setlength{\tabcolsep}{9pt}\begin{tabular}{cccccc}
$i$&1&2&3&4&5\\\midrule
$a_i$&0&2&2&2&2\\
$t_i$&2&0&0&0&2\\
$\delta_i$&1&1&1&1&2\\\midrule
\multicolumn{6}{c}{\makebox[0pt]{$h=\sum_{i=1}^5\delta_i=6<6k=30$}}
\end{tabular}};
\end{tikzpicture}
\caption{Each link denotes the shared pair $h_i$ of two blocks. The increment $\delta_i$ counts repeated edges when $X_i$ is added. Only $X_5$ repeats two edges, $h_4$ and $h_5$. Thus this example falls short of the $6k$ repetitions required for global rigidity of $J$.}
\label{fig:overlaps}
\end{minipage}\par\medskip

\section{A partial reflection forces a small separator}\label{mirror}

Section~\ref{completion} dealt with $B_v$. For the elimination theorem
we must still exclude the other geometric possibility when $G*v$ is globally rigid.
When the affine subspace in Section~\ref{apply} is a plane, reflection
in this plane partitions
the neighbors of $v$ into those that move and those that remain fixed.
The latter include all neighbors in the plane. To contradict
$4$-connectivity we extend this partition to a separation of the graph
using the one-dimensional space of infinitesimal motions of $G-v$
modulo rigid motions. After pinning the fixed class, we show that the
homogeneous velocities of all neighbors lie in a common two-dimensional
space. If $G*v$ were globally rigid, a positive semidefinite stress
would force the same conclusion at every vertex. At most two vertices with zero velocity would then have a neighbor with nonzero velocity.

\begin{theorem}\label{mirrorout}
Let $G$ be $4$-connected and redundantly rigid, with $s_v=1$. Suppose a
generic placement $p$ and an equivalent placement $q$ differ in some
distance within $W$, and the differences of the star equations in the
proof of Theorem~\ref{main} cut out a plane. Then $H+K_W$ fails to be
generically globally rigid.
\end{theorem}

\subsection{The pencil of planes}

Use the partition $W=L\sqcup R\sqcup I$ of that proof, where $|L|,|R|\ge2$.
After the alignment in Section~\ref{apply}, reflecting all of $q$ in the mirror plane fixes $v$ and the points of $I$
and interchanges $L$ and $R$. Since $|W|\ge5$, we may thus arrange that
$D=R\cup I$ contains at least three vertices. Put $F=H+K_D+K_{L\cup I}$. The first clique lets us pin $D$
by fixing three vertices. The second supplies the edges between
reflected vertices used when we differentiate the motion equations.
All added pairs belong to $\cl H$ and have equal lengths in the two
placements. Thus $F$ still has one degree of freedom and the
restrictions of $p,q$ are equivalent on $F$. Write $F^+$ for the graph
obtained by restoring $v$ and its star. In an infinitesimal motion of
$F$, pinning a triangle in $D$ pins the whole clique on $D$.

\Needspace{18\baselineskip}
Put $z_i=(1,p_i^\top)^\top$ for $i\in V(G)$ and ${\mathbb K}=\Q(p_i:i\ne v)$. The homogeneous
motions of $F$ vanishing on $D$ form a line. Indeed, the restriction
of any motion to a triangle in $D$ agrees with a unique trivial motion.
Subtracting it identifies the pinned space with the quotient by trivial motions. Choose a generator
$r=(r_i)$ over ${\mathbb K}$. Align $q$ with $p$ on $D\cup\{v\}$ so that on $L$
the two placements are related by reflection in the plane
$\pi^\top\xi=0$, where $\xi=(1,x^\top)^\top$ is a variable point and
$z=(z_i)_{i\in V(F)}$ denotes the configuration on $F$.
As Figure~\ref{fig:reflection} illustrates, the only pairs in $W$ that change length are those between $L$ and $R$, since points of $I$ lie in the mirror plane.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[font=\small,point/.style={circle,inner sep=1.6pt,fill=ink}]
\fill[accent!7] (-.24,-.22) rectangle (.24,2.28);
\draw[accent,thick] (0,-.22)--(0,2.28) node[above] {$\pi$};
\draw[ink!55,dashed] (-2,1.45)--(2,1.45);
\draw[accent] (0,1.62)--(.17,1.62)--(.17,1.45);
\draw[ink,thick] (-2,1.45)--(-.9,0);
\draw[orange!80!black,thick] (-.9,0)--(2,1.45);
\node[point,label=left:{$p_\ell$}] at (-2,1.45) {};
\node[point,fill=orange!80!black,label=right:{$q_\ell$}] at (2,1.45) {};
\node[point,label=below:{$p_s=q_s$}] at (-.9,0) {};
\node[left,ink] at (-1.55,.725) {$d_p$};
\node[below right,orange!80!black] at (.55,.725) {$d_q$};
\node[anchor=west] at (3.45,1.12){$\begin{aligned}
d_p&=\|p_\ell-p_s\|,\\
d_q&=\|q_\ell-q_s\|,\\[2pt]
d_q^2-d_p^2&=4h_\ell h_s\ne0.
\end{aligned}$};
\end{tikzpicture}
\caption{For $\ell\in L$ and $s\in R$, reflect $p_\ell$ across $\pi$ and keep $p_s$ fixed. Neither point lies on $\pi$, so their signed distances $h_\ell,h_s$ from $\pi$ are nonzero. Only the normal component changes, giving $(h_\ell+h_s)^2-(h_\ell-h_s)^2=4h_\ell h_s$.}
\label{fig:reflection}
\end{figure}
To relate the mirror plane to the velocities, we shall use two facts:
the plane itself has one free parameter, and $p_v$ is generic on it.
Normalize one component of $\pi=(\pi_0,\nu^\top)^\top$
to $1$. Since this plane is precisely the solution set for $p_v$ in
Section~\ref{apply}, it is cut out by affine equations over $\mathbb L$.
Any nonconstant equation among them defines this plane, so its
normalized coefficients lie in $\mathbb L$. Their transcendence degree
over $\mathbb K$ is at most one. Over $\mathbb K(\pi)$ the plane equation
leaves at most two independent coordinates of $p_v$. Since all three
are independent over $\mathbb K$, both upper bounds must be attained. Thus
\[
       \operatorname{trdeg}_{\mathbb K} {\mathbb K}(\pi)=1,\qquad
       \operatorname{trdeg}_{{\mathbb K}(\pi)}{\mathbb K}(\pi,p_v)=2 .                  \tag{6}
\]

\begin{lemma}\label{pencil}
For any two distinct vertices $a,b\in L$, the space
$V(z)=\langle r_a,r_b\rangle$ satisfies
\[
       \dim V(z)=2,\qquad \pi\in V(z),\qquad z_b^\top r_a\ne0.
\]
Moreover $r_i\in V(z)$ for every $i\in W$.
\end{lemma}

\begin{proof}
We compare two vectors on the star of $v$: the infinitesimal changes
of its squared lengths and the signed heights of the reflected neighbors,
extended by zero on $D$. Both annihilate the same stresses, which will
force them to be proportional.
Let $U\subseteq\R^W$ be the space of restrictions to the star at $v$
of equilibrium stresses of $F^+$ at $p$. The kernel of restriction is the
stress space of $F$, so $\dim U=|W|-4$.
Indeed $F$ has one degree of freedom and $F^+$ contains the rigid
spanning graph $G$. The rank gain is
$(3n-6)-(3(n-1)-7)=4$, while the edge count increases by $|W|$.
Their difference is exactly the gain in stress dimension.

We will compare equilibrium at $v$ in the two placements using the
same weights. This is possible because the stress spaces of $F^+$ at $p$ and $q$ coincide. To see this, choose a
transcendence basis among the squared edge lengths. For each remaining
edge, clear denominators in the minimal polynomial of its squared
length over the basis. By genericity these relations are identities in
the coordinates. Their gradients in squared-length space belong to the
left kernel of the differential of the squared-length map at both
placements. These gradients agree because the squared edge lengths agree.
Each has a nonzero entry in its own nonbasis coordinate
by separability and zero entries in all other nonbasis coordinates.
Thus they form a basis of the stress space at each placement. Here we
may make $q$ generic by an isometry as in Section~\ref{apply}, since
isometries preserve stresses.

Equilibrium at $v$ gives the three-dimensional subspace
\[
      T=\{(c^\top(p_i-p_v))_{i\in W}:c\in\R^3\}\subseteq U^\perp .
\]
One more vector in $U^\perp$ is $(z_v^\top r_i)_{i\in W}$, obtained
up to scale by differentiating the squared star lengths with $v$ held
fixed. Indeed, the derivative on $vi$ is $-2z_v^\top r_i$,
and the full derivative vector, zero on $F$, is orthogonal to every stress.
It lies outside $T$, since otherwise an appropriate velocity
at $v$ would extend the nontrivial motion to $F^+$. Subtracting the
equilibrium equations at $v$ in the two placements gives another
vector in $U^\perp$, namely $(\pi^\top z_i)_{i\in L}$ extended by zero
on $D$. Indeed, $q_v=p_v$ and $q_i-p_i=-2(\pi^\top z_i)\nu/(\nu^\top\nu)$
on $L$, while $q_i=p_i$ on $D$. Both vectors vanish on $D$. Only the zero vector of $T$ does
so, as three neighbors in $D$ and $v$ are affinely independent.
Thus restriction to $D$ has rank at least three on $U^\perp$,
because it is injective on $T$. Its kernel contains both nonzero
vectors and has dimension at most $4-3=1$.
Since $\dim U^\perp=4$, there is a nonzero scalar $c$ with
\[
                 z_v^\top r_i=c\,\pi^\top z_i\ne0\qquad(i\in L).
\]

In particular $r_a,r_b$ are nonzero. If proportional, they would have
the same fixed ratio in every motion pinning a triangle in $D$, since
that motion space is a line. Thus on the five vertices consisting of the pinned triangle and $a,b$,
the full motion space would have type B: the ratio is fixed and nonzero,
yet $r_a\ne0$. This contradicts \cite[Theorem~4.4]{JT}. Independent generic rescalings of the homogeneous
points and velocities only multiply the ratio by the corresponding
ratio of scales, so the homogeneous genericity hypothesis is available.

By (6), $z_v$ is generic on the plane over ${\mathbb K}(\pi)$. The relation
\[
               (\pi^\top z_b)\xi^\top r_a-(\pi^\top z_a)\xi^\top r_b=0
\]
holds at $z_v$ by $z_v^\top r_i=c\,\pi^\top z_i$ for $i=a,b$, hence throughout the plane. Its left side is a nonzero
linear form, by independence, and is therefore proportional to
$\pi^\top\xi$. This proves $\pi\in V(z)$. Since $z_b^\top r_b=0$
and $z_b^\top\pi\ne0$, we have $z_b^\top r_a\ne0$. For any other
$i\in L$ the same argument gives $\pi\in\langle r_a,r_i\rangle$.
As $z_a^\top\pi\ne0$, the vectors $\pi,r_a$ are independent, giving
$r_i\in V(z)$. On $D$ the assertion is immediate.
\end{proof}

The nonzero vectors $\eta\in V(z)$, up to scalar multiples, define
a pencil of projective planes $\eta^\top\xi=0$ in homogeneous coordinates.
The mirror plane corresponds to $\eta=\pi$.
All these planes contain the projective line $\mathbb P(V(z)^\perp)$ (Figure~\ref{fig:pencilaxis}, left).

\subsection{Differentiating the pencil}\label{diff}
Our aim is to extend $r_i\in V(z)$ from $W$ to all vertices of $F$.
For this we will differentiate the motion equations and pair them with
a stress of $F+K_W$. The difficulty is that the motion equations need
not hold on the added pairs. To control the terms on those pairs we
first study how the two generators of the pencil vary.

Fix distinct $a,b\in L$. At a generic homogeneous configuration $y_i\in\R^4$ of $F$,
let $r(y)$ be the unique motion satisfying $r_i(y)=0$ for all $i\in D$
and $y_b^\top r_a(y)=1$.
To see why this is possible for every generic $y$, first rescale the
columns $z_i$ of Lemma~\ref{pencil} by independent generic factors.
Scaling the velocities by the same factors preserves the pinned line
of motions and the nonvanishing of $y_b^\top r_a$. Thus appending the
row $y_b^\top r_a$ to the pinned system raises its rank by one to full
column rank. Both ranks are determined by minors with rational
coefficients, hence are the same at every generic $y$. The pinned line
therefore has a unique generator with the stated normalization.
The same holds at any generic affine lift, since it can be rescaled
to a generic homogeneous configuration. In either case a nonsingular maximal minor of the
coefficient matrix gives a rational formula for $r$ over $\Q$ valid
in a neighborhood of the configuration. The remaining equations hold
there as well, since clearing denominators gives polynomial identities
at a generic homogeneous point. At an affine lift the chosen minor is
still a nonzero polynomial, so the same argument applies.

Write $V(y)=\langle r_a(y),r_b(y)\rangle$. For a symmetric matrix $B$,
denote by $\partial_B$ differentiation of rational functions in the
direction $\dot y_i=Br_i(y)$. We apply this derivative to the rational map
assigning the normalized motion to each configuration. The direction
need not itself be an infinitesimal motion. We shall prove that the
two-dimensional space spanned by $r_a$ and $r_b$ is stationary to first order in each
such direction.

\begin{figure}[!htb]
\centering\begin{tikzpicture}[font=\small]
\foreach \x/\y/\col/\t in {1.25/1.35/ink/r_a,.25/1.85/accent/\pi,-1.25/1.35/orange!80!black/r_b}{
 \draw[draw=\col,fill=\col,fill opacity=.12] (-2.1-\x,-\y)--(2.1-\x,-\y)--(2.1+\x,\y)--(-2.1+\x,\y)--cycle;
 }
\draw[ink,<-] (2.85,1.35)--(3.25,1.92) node[above]{$r_a$};
\draw[orange!85!black,<-] (-2.85,1.35)--(-3.25,1.92) node[above]{$r_b$};
\node[above,accent] at (.25,1.85){$\pi$};
\draw[very thick](-3.5,0)--(3.5,0);
\node[fill=white,inner sep=1.5pt] at (0,0){$\mathbb P(V(z)^\perp)$};
\begin{scope}[xshift=7.65cm]
\draw[ink,rounded corners=8pt,fill=ink!4](-3.15,-1.4) rectangle (.35,1.4);
\draw[accent,rounded corners=8pt,fill=accent!5](1,-1.4) rectangle (3.15,1.4);
\draw[dashed,rounded corners=5pt](-.48,-1.13) rectangle (.19,1.13);
\foreach \d in {-1,1}{
 \draw[black!65](-2.15,.38*\d)--(-.15,.85*\d)--(2,.38*\d);
 \fill[ink](-2.15,.38*\d) circle(2pt);
 \fill[accent](2,.38*\d) circle(2pt);
 \draw[fill=white,thick](-.15,.85*\d) circle(3pt);}
\node at (-2.15,1){\ifdefined\ringtitle 零速度\else At rest\fi};\node at (2,1){\ifdefined\ringtitle 非零速度\else Moving\fi};
\node[below=2pt] at (-.15,.85){$i$};\node[right=1pt] at (2,.38){$j$};
\node at (-.15,1.89){$r_i=0,\quad y_i\in V(y)^\perp$};
\node at (-.15,-1.78){$\le 2$};
\end{scope}
\end{tikzpicture}
\caption{Left: three planes of the pencil at $z$, labelled by their defining covectors. Right: under the global rigidity assumption in the proof of Theorem~\ref{mirrorout}, each edge $ij$ of $F$ with $r_i=0$ and $r_j\ne0$ has $y_i$ on the axis $\mathbb P(V(y)^\perp)$. There are at most two such stationary endpoints (open circles).}
\label{fig:pencilaxis}
\end{figure}

\begin{lemma}\label{stationary}
At a generic homogeneous configuration $y$, for every real symmetric
$4\times4$ matrix $B$,
\[
          \partial_B r_a,\ \partial_B r_b\in V(y),\qquad
          \partial_B r_i\in V(y)\quad(i\in W).                   \tag{7}
\]
\end{lemma}

\begin{proof}
\emph{A variation at the reflected placement.}
We first prove (7) for $a,b$ and $B=J=\operatorname{diag}(0,1,1,1)$.
We will then change homogeneous coordinates to obtain the other symmetric directions.
The required variation comes from moving the mirror plane
while keeping $p|_H$ fixed. This gives a motion at $q$, and we shall see
that its velocities at $a,b$ continue to span the fixed space $V(z)$.
By (6) there is a derivation $d$ on the field generated by $p,q,\pi$
vanishing on ${\mathbb K}$ and satisfying $d\pi\ne0$. Include a transcendental
component of $\pi$ in a transcendence basis, prescribe its derivative
to be $1$, and extend through the algebraic extension in characteristic
zero. The normalization makes $\pi,d\pi$ independent. Lemma~\ref{pencil}
defines $V(z)$ over ${\mathbb K}$, so $\langle\pi,d\pi\rangle=V(z)$.

Set $u(x)=(-\|x\|^2/2,x^\top)^\top$. For $i\in V(F)$ define $w_i=d u(q_i)$.
For $i\in L$ the reflection formula gives
\[
 u(q_i)-u(p_i)=\lambda_i\pi,\qquad
 \lambda_i=-2\frac{\pi^\top z_i}{\nu^\top\nu}\qquad(i\in L).
\]
For the first coordinate, substitute $q_i=p_i+\lambda_i\nu$ to obtain
\[
 -\tfrac12(\|q_i\|^2-\|p_i\|^2)
 =-\lambda_i\nu^\top p_i-\tfrac12\lambda_i^2\nu^\top\nu
 =\lambda_i\pi_0.
\]
Thus $w_i=(d\lambda_i)\pi+\lambda_i d\pi$ belongs to $V(z)$
for $i\in L$. In fact $w_a,w_b$ are independent. Evaluation by $z_a,z_b$
on $V(z)$ gives independent functionals by Lemma~\ref{pencil} and
$z_i^\top r_i=0$. The evaluation matrix in the basis $\pi,d\pi$ is
therefore nonsingular. Put $s_i=z_i^\top\pi$ and
$f=-2/(\nu^\top\nu)$. Since $d z_i=0$ for $i\ne v$,
$d\lambda_i=s_i\,df+f z_i^\top d\pi$. The terms in $df$ cancel:
\[
 \lambda_a d\lambda_b-\lambda_b d\lambda_a
 =f^2(s_a\,d s_b-s_b\,d s_a)
 =f^2\det\begin{pmatrix}
 z_a^\top\pi & z_a^\top d\pi\\
 z_b^\top\pi & z_b^\top d\pi
 \end{pmatrix}\ne0 .
\]
Up to sign this is the determinant of the coordinates of $w_a,w_b$
in the basis $\pi,d\pi$.

Write $\widehat z_i=(1,q_i^\top)^\top$. The derivation annihilates the
squared lengths of $F$ and $dq_i=0$ on $D$. Thus
$w=(w_i)_{i\in V(F)}$ is a nontrivial homogeneous motion at
$\widehat z$ pinning $D$. Its values at $a,b$ span exactly $V(z)$,
which has a basis constant under $d$.

\medskip
\noindent\emph{From this variation to a rational identity.}
The reflected placement is aligned with $p$, whereas (7) concerns
generic homogeneous coordinates. We first remove the alignment by an
isometry constant under $d$ and then rescale the homogeneous columns.
Let $K_0=\Q(p,q,\pi)$ and let $E\subseteq K_0$ be the field over $\Q$
generated by the squared edge lengths of $F^+$. Apply a rotation and
translation to the whole placement $q$ of $F^+$, obtaining $q'$.
Choose the three Cayley parameters of the rotation and the three
translation coordinates algebraically independent over $K_0$ and
extend $d$ by zero on them. An isometry acts by a matrix $M$ on points
and by $M^{-\top}$ on homogeneous velocities, so the span of the two
velocities still has a basis constant under $d$. Comparing the oriented
orthonormal frames determined by three noncollinear points before and
after the transformation recovers the rotation and hence the translation
over an algebraic extension of $K_0(q')$. Thus
\[
 \operatorname{trdeg}_E E(q')\ge
 \operatorname{trdeg}_{K_0}K_0(q')=6.
\]
Since $E\subseteq\Q(q')$ and rigidity of $F^+$ at $p$ gives
$\operatorname{trdeg}_{\Q}E=3|V(G)|-6$, the tower formula gives
$\operatorname{trdeg}_{\Q}\Q(q')\ge3|V(G)|$. Thus $q'$ is generic,
and so is its restriction to $F$.

Retain the notation $\widehat z,w$ after the isometry. Now $w$ is a
nonzero multiple of $r(\widehat z)$. Since the span has a constant
basis, the derivatives of $r_a(\widehat z),r_b(\widehat z)$ stay in that
span. With $J=\operatorname{diag}(0,1,1,1)$ we have
$d\widehat z_i=Jw_i$. Write $w=\gamma r(\widehat z)$, where
$\gamma\ne0$, and let $D_j r_i$ denote the differential in the
four coordinates of the $j$th point. The chain rule gives
\[
 d(r_i(\widehat z))=
 \sum_{j\in V(F)}D_j r_i(\widehat z)\,[Jw_j]
 =\gamma\,\partial_J r_i(\widehat z).
\]
The factor $\gamma$ comes from linearity of the differential in its
argument, so no derivative of $\gamma$ occurs.
Dividing by it proves (7) for $i=a,b$ and $B=J$.

Choose the $c_i$ algebraically independent over $\Q(q')$ and set
$y_i=c_i\widehat z_i$. The normalization gives $r_i(y)=(c_i/(c_a c_b))r_i(\widehat z)$.
With the scalars fixed, the direction $Jr_j(y)$ pulls back to
$Jr_j(\widehat z)/(c_a c_b)$ at each $j$. Hence
\[
 \partial_J r_i(y)=\frac{c_i}{(c_a c_b)^2}\,\partial_J r_i(\widehat z),
 \qquad V(y)=V(\widehat z).
\]
Thus $\partial_J r_a,\partial_J r_b\in V(y)$ at a point with $4|V(F)|$ algebraically
independent coordinates. Each amounts to the vanishing of the minors
of order three of a matrix with three columns, and hence holds
identically over $\Q$.

\medskip
\noindent\emph{All symmetric directions.}
For every rational invertible matrix $M$, the normalization gives
$r_i(My)=M^{-\top}r_i(y)$. Put $B=M^{-1}JM^{-\top}$ and
$\dot y_i=Br_i(y)$. Write $D r_i$ for the differential of $r_i$ with respect to the entire configuration. Applying $M$ pointwise gives
\[
 M\dot y_i=JM^{-\top}r_i(y)=Jr_i(My),\qquad
 D r_i(My)[M\dot y]=M^{-\top}D r_i(y)[\dot y].
\]
The first equality identifies the direction at $My$. The left side
of the second identity therefore lies in $V(My)=M^{-\top}V(y)$
for $i=a,b$. Multiplying by $M^\top$ proves the assertion for $B$.
These matrices span the real symmetric matrices. Indeed, by letting
two of the last three columns of $M^{-1}$
tend to zero, we obtain $tt^\top$ in the closure of the span for any
rational vector $t$. A finite-dimensional subspace is closed, and these
rank-one matrices span the symmetric matrices. The derivative is linear
in $B$. Finally $r_i(y)\in V(y)$ for $i\in W$ is itself a rational
identity by Lemma~\ref{pencil} and rescaling. Differentiating its
expansion in $r_a,r_b$ gives the rest of (7).
\end{proof}

\subsection{Propagation by a positive semidefinite stress}

\begin{proof}[Proof of Theorem~\ref{mirrorout}]
Suppose $F+K_W=H+K_W$ is generically globally rigid. By
\cite[Theorem~2.10]{CGT}, it admits a generic placement with a positive
semidefinite equilibrium stress matrix of rank $|V(F)|-4$.
Homogenize and rescale by independent generic factors to obtain $y$.
If $C$ is the diagonal matrix of factors, multiplying the stress matrix
on both sides by $C^{-1}$ gives a positive semidefinite matrix $\Omega$.
Write $\Omega_0$ for the original stress matrix and $Y_0$ for the
matrix whose rows are the affine lifts. Since $\Omega_0Y_0=0$ and $\Omega_0$
has nullity four, $\ker\Omega_0=\operatorname{im}Y_0$. Thus
$\ker\Omega=C\ker\Omega_0=\operatorname{im}Y$, where $Y=CY_0$ has rows
$y_i^\top$. The support of $\Omega$ is contained in the diagonal and the edges of
$F+K_W$. Since (7) is a rational identity, it applies at this particular
generic placement.

To test whether every velocity lies in $V(y)$, we project the velocities
onto an arbitrary direction perpendicular to this space. We choose $B$ so that products of these components occur in the differentiated motion equations.
Fix $t\in V(y)^\perp$, and put $B=tt^\top$ and $h_i=t^\top r_i$.
Then $\dot y_i=Br_i=t h_i$ vanishes on $W$. Write
$\dot r_i=\partial_B r_i$. By (7), $\dot r_a,\dot r_b$ lie in $V(y)$.
The edge $ab$ gives $y_a^\top r_b=-y_b^\top r_a=-1$.
Differentiating $y_b^\top r_a=1$, $y_a^\top r_b=-1$ and the two vertex
equations shows that both derivatives are orthogonal to $y_a$ and $y_b$.
These evaluations are independent on $V(y)$, so $\dot r_a=\dot r_b=0$.
For each remaining $i\in L$, differentiate the equations of the two
edges $ia,ib$ of $F$ and use (7) again to get $\dot r_i=0$. On $D$
the velocities vanish identically. Hence $\dot r$ vanishes throughout
$W$.

Let $\dot R$ have rows $\dot r_i^\top$. Differentiating the edge and
vertex equations gives
\[
        (Y\dot R^\top+\dot RY^\top+2hh^\top)_{ij}=0
        \quad(i=j\text{ or }ij\in E(F)).
\]
Here the two terms arising from the change of
positions are $\dot y_i^\top r_j+\dot y_j^\top r_i=2h_i h_j$.
Since both $\dot r$ and $h$ vanish on $W$, the matrix identity extends to
all of $K_W$.
Thus the matrix on the left vanishes on the support of $\Omega$. Taking the
entrywise inner product with $\Omega$, using symmetry and $\Omega Y=0$,
gives
\[
 0=2\operatorname{tr}(\dot R^\top\Omega Y)+2h^\top\Omega h
   =2\|\Omega^{1/2}h\|^2 .
\]
The square root exists by positive semidefiniteness. Thus
$\Omega^{1/2}h=0$ and $h\in\ker\Omega=\operatorname{im}Y$.
Write $h=Yc$. For four vertices of $W$ we have $y_i^\top c=0$,
and the corresponding rows are independent. Hence $c=0$ and $h=0$.
This holds for every $t\in V(y)^\perp$, so each $r_i$ belongs to
$(V(y)^\perp)^\perp=V(y)$. This inclusion holds at a generic point and
hence is a rational identity. Since $y_b^\top r_a=1$ and
$y_a^\top r_b=-1$, the vertex equations give
\[
 r_i=(y_b^\top r_i)r_a-(y_a^\top r_i)r_b.
\]
Differentiating this rational identity by the product rule and applying
(7) to $r_a,r_b$ gives $\partial_B r_i\in V(y)$ at every vertex for every symmetric $B$,
now without the restriction $B=tt^\top$ with $t\in V(y)^\perp$.

We obtain a separator by considering the edges with exactly one
stationary end. Suppose
$ij\in E(F)$ with $r_i=0$ and $r_j\ne0$. By genericity $r_i=0$ is an
identity. Differentiate now with $B$ equal to the identity matrix.
The edge and vertex equations give
\[
        y_i^\top r_j=y_i^\top\partial_B r_j=0,\qquad
        y_j^\top\partial_B r_j=-r_j^\top r_j\ne0 .
\]
Since $y_j^\top r_j=0$ and $r_j\ne0$, the second equality makes
$r_j,\partial_B r_j$ independent. Both belong to $V(y)$, so they span it, forcing
$y_i\in V(y)^\perp$. Since any three of the $y_i$ are linearly
independent, at most two of them can lie in the two-dimensional
space $V(y)^\perp$.
These are the possible separating vertices in Figure~\ref{fig:pencilaxis} (right). Delete the vertices whose points
lie in $V(y)^\perp$. Among the remaining vertices, those of zero
velocity include at least one vertex of $D$, since $|D|\ge3$. The
vertices $a,b$ both survive and have nonzero velocity, since
$y_b^\top r_a=1$ and $y_a^\top r_b=-1$ by the edge equation for $ab$.
No remaining edge joins the zero-velocity class to its complement.
This contradicts the $3$-connectivity
of $F$, which contains $G-v$ and inherits that connectivity from the
$4$-connectivity of $G$.
\end{proof}

\section{A bound on the sum of the degrees of freedom}\label{freedoms}

So far we have fixed the vertex to be eliminated. To iterate Theorem~\ref{peel},
we need to know that every $4$-connected, redundantly rigid graph
has a vertex $v$ with $s_v\le1$.
Although deletion of a high-degree vertex may leave many degrees of
freedom, the mean of the $s_v$ is less than two. We obtain the following
bound by restricting equilibrium stresses to the stars of the vertices.

\begin{theorem}\label{sum}
Let $G$ be a $4$-connected, redundantly rigid graph on $n\ge5$ vertices.
Then
\[
                  \sum_{v\in V(G)}s_v(G)\le 2n-10.
\]
Writing $n_j=|\{v:s_v(G)=j\}|$, we have
\[
              2n_0+n_1\ge 10+\sum_{j\ge3}(j-2)n_j.
\]
In particular, at least five vertices satisfy $s_v(G)\le1$.
\end{theorem}

\begin{proof}
To compute the rank lost on deleting $v$, we count the independent
relations among the incident rows modulo the rows of $G-v$.
Fix a generic placement $p$ and let $S$ be the space of equilibrium
stresses, of dimension $t=|E|-3n+6$. Let $x_e\in S^*$ be evaluation at
the edge $e$, so $x_e(\omega)=\omega_e$. By redundant rigidity, each
row of the rigidity matrix is a linear combination of the other rows.
Moving all terms to one side gives a stress with coefficient one at
that edge. Thus every $x_e$ is nonzero.
For each $v$, let $U_v$ be the span of the $x_e$ for edges incident with
$v$, and put $k_v=\dim U_v$. Restriction of a stress to the star of $v$
has rank $k_v$. Its kernel is the stress space of $G-v$, of dimension
$|E|-\deg(v)-r(G-v)$. Subtracting this dimension from $t$ and using
$r(G-v)=3(n-1)-6-s_v(G)$ gives the first identity in (8).
Summing over $v$ and using $\sum_v\deg(v)=2|E|$ gives the second.
\[
   k_v=\deg(v)-3-s_v(G),\qquad
   \sum_v k_v-2t=3n-12-\sum_v s_v(G).                         \tag{8}
\]
It therefore suffices to prove $\sum_v k_v-2t\ge n-2$.

The spaces $U_v$ span $S^*$. In any vertex order the successive
increments in dimension therefore sum to the dimension of $S^*$,
namely $t$. Each generator $x_e$ of $U_v$ also belongs to the space
at the other end of $e$. Hence the intersections of $U_v$ with the
preceding and succeeding spans together span $U_v$. By the dimension
formula, subtracting the increments
in the forward and reverse orders from the dimension at each vertex
leaves the dimension of the intersection of its space with both the
preceding and the succeeding spans. These dimensions sum to $\sum_v k_v-2t$. To obtain the term $n-2$, we seek
a contribution of at least one from each vertex except the two ends.
The spans of the functionals on edges to earlier and later neighbors
may, however, have zero intersection. We split the stars to prevent this.
Each resulting component will have its own two ends, which we count separately.

\paragraph{Splitting the stars.}
Figure~\ref{fig:split} contrasts the decomposition at a vertex of $G$ with the ordering argument on the resulting graph.
Partition the edges at each $v$ into as many nonempty parts as possible
subject to the spans of the parts forming a direct sum. Replace $v$ by
one vertex for each part, all at $p_v$, attaching each edge to the copy
corresponding to its part. Write $J$ for the resulting graph, $n'$ for
its order and $c$ for its number of connected components. If $U'_a$ is
the span at a vertex $a$ of $J$, then $\sum_a\dim U'_a=\sum_v k_v$.

Identifying the edges of $J$ with the original edges, we claim that the
new placement has stress space $S$. The equilibrium equation
$\sum_{e=vw}(p_w-p_v)x_e=0$ at $v$ gives three relations in $S^*$.
By the direct sum property these relations hold separately in each
part. Conversely, summing the equilibrium equations at the copies
recovers the equation at $v$. Each part satisfies its own equilibrium
relation, so it has at least four edges. Indeed, by
genericity, any three or fewer vectors from $p_v$ to distinct neighbors
are linearly independent, and each $x_e$ is nonzero. Thus each component will contain at least five distinct original vertex labels.

\begin{figure}[!htb]
\centering\begin{tikzpicture}[font=\small]
\foreach \k in {0,1,2}{
\begin{scope}[xshift=\k*5.55cm]
\foreach \d/\col in {-1/ink,1/accent}{
 \coordinate (c) at ({.55*\d*mod(\k,2)},0);
 \foreach \i in {-1.2,-.4,.4,1.2}{
 \ifnum\k=2 \ifnum\d=1 \def\col{orange!80!black}\else\def\col{black}\fi\fi
 \draw[\col,thick](c)--(1.75*\d,\i);
 \fill[\col](1.75*\d,\i) circle(1.9pt);}}
\ifnum\k=1
 \node[draw,fill=white,circle,inner sep=2pt] at (-.55,0){$v_1$};
 \node[draw,fill=white,circle,inner sep=2pt] at (.55,0){$v_2$};
 \node at (0,-1.65){$U_v=U'_{v_1}\oplus U'_{v_2}$};
\else
 \ifnum\k=0
 \node[draw,fill=white,circle] at (0,0){$v$};
 \node at (0,-1.65){$G$};
 \else
 \node[draw,fill=white,circle] at (0,0){$a$};
 \node at (-1.75,1.6){$\prec a$};\node at (1.75,1.6){$\succ a$};
 \node at (0,-1.65){$U'_a\cap A_a\cap B_a\ne0$};
 \fi
\fi
\end{scope}}
\node at (2.78,0){$\longrightarrow$};
\draw[black!30](8.33,-1.94)--(8.33,1.75);
\end{tikzpicture}
\caption{Left and center: splitting the star at $v$. The two copies coincide in space. Right: a separate example at a vertex $a$ other than the first or last in its component order. Black edges go to earlier neighbors ($\prec a$), orange edges to later ones ($\succ a$). The spans $A_a,B_a$ over earlier and later vertices have a common nonzero vector in $U'_a$.}
\label{fig:split}
\end{figure}

To compare the two increments we need an order with neighbors on
both sides of each interior vertex. We first rule out cut vertices
so that we can construct such an order in each component.
Each component of $J$ is $2$-connected. Suppose to the contrary that
$a$ is a cut vertex of a component $K$. For each component $C$ of $K-a$, retain the stress coefficients on the internal
edges and on the edges to $a$, setting all other coefficients to zero. Equilibrium holds away from $a$, and hence
also at $a$, since the total force is zero. These restrictions split
the stress space on the component as a direct sum on disjoint edge
sets. This also splits $U'_a$ as a direct sum. Indeed, suppose $\sum_C f_C=0$, where $f_C$ is a linear
combination of the $x_e$ on edges from $a$ to the component $C$.
Evaluating on the restriction of any stress $\omega$ to $C$ and its
edges to $a$ leaves only $f_C(\omega)$. Thus every $f_C$ vanishes,
giving a direct sum that further splits the part at $a$, a contradiction.

\paragraph{Counting in two directions.}
Order the vertices of each component so that every vertex except the
first and last has both an earlier and a later neighbor. To construct
such an order, start with the vertices of a cycle in cyclic order.
Each component induced by the unordered vertices has at least two
distinct neighbors in the ordered set by $2$-connectivity. Join two of them by
a path through that component and insert its internal vertices, in
order from the earlier end to the later one, between the two ends. Repeat until all vertices are used.

Concatenate these orders. Let $A_a$ and $B_a$ be the sums of the spaces
at the vertices preceding and following $a$, respectively. The increments
in dimension on adding $U'_a$ in the forward and reverse orders are
\[
 \delta_a^+=\dim U'_a-\dim(U'_a\cap A_a),\qquad
 \delta_a^-=\dim U'_a-\dim(U'_a\cap B_a).
\]
Each edge functional at $a$ also belongs to the space at the other
end of the edge. Hence, by the dimension formula,
\[
   (U'_a\cap A_a)+(U'_a\cap B_a)=U'_a,\qquad
   \dim U'_a-\delta_a^+-\delta_a^-=\dim(U'_a\cap A_a\cap B_a).
\]
At each interior vertex of a component, the edges to earlier neighbors
and those to later neighbors form two nonempty sets. The corresponding
spans lie in $U'_a\cap A_a$ and $U'_a\cap B_a$, respectively,
and intersect nontrivially by maximality of the splitting. Thus the
dimension on the right is at least one. The edge functionals span $S^*$,
so the increments sum to $t$ in either order. Since there are
$n'-2c$ interior vertices, we obtain
$\sum_v k_v-2t\ge n'-2c$.

\paragraph{Accounting for the components.}
If $c=1$, then $n'\ge n$ gives $n'-2c\ge n-2$. Suppose $c\ge2$. Project the
vertices of each component of $J$ back to their original labels in
$G$. Every image contains at least five labels, since a vertex and
four of its neighbors project to distinct vertices. Each image meets
the union of the others in at least four labels. Otherwise deleting the shared labels
would leave at least one vertex on each side and no edge between the
two sides in $G$, contrary to $4$-connectivity. Indeed, both ends of each edge of $G$ lie in the image of the component containing that edge in $J$.

Let $m_v$ count the components whose image contains $v$. Two copies
of $v$ may lie in a single component. Thus
\[
        n'-n\ge\sum_v(m_v-1)
             \ge\tfrac12\sum_{v:m_v\ge2}m_v\ge2c.
\]
The last sum counts each shared label once for each component
containing it, hence at least four labels per component. Thus $n'-2c\ge n$ when $c\ge2$. This proves $\sum_v k_v-2t\ge n-2$ in all cases.
Equation~(8) gives the first assertion. Grouping the terms of
$\sum_v(2-s_v)\ge10$ by $s_v$ gives the second, and
$2(n_0+n_1)\ge 2n_0+n_1\ge10$ proves the last.
\end{proof}

\section{Elimination and the torso criterion}\label{algorithm}

Vertex elimination preserves global rigidity. When $v$ has at least four neighbors, the converse depends
on whether the original edge lengths determine all distances between
neighbors of the eliminated vertex.

\begin{proof}[Proof of Theorem~\ref{peel}]
Write $H=G-v$ and $W=N_G(v)$, so $G*v=H+K_W$.
We first prove necessity. Suppose $G*v$ is not generically globally rigid. As in the proof of
Theorem~\ref{main}, two equivalent noncongruent placements of $G*v$,
the first generic, extend to such placements of $G$. Align the copies
of $W$ by an isometry and place $v$ at the same point in both, chosen
generically over the first placement. Since $K_{5,5}$ is not generically
globally rigid \cite[Section~3.4]{GHT}, necessity follows.

Conversely, suppose $G*v$ is generically globally rigid but $G$ is not.
Take a generic placement of $G$ and a noncongruent placement with the
same edge lengths. Some distance in $W$ must change. Otherwise the two
restrictions to $H$ would be congruent by global rigidity of $G*v$, and distances to four affinely
independent neighbors would determine $v$ uniquely.

Theorem~\ref{main} assumes $s_v=1$. We first rule out $s_v=0$ by
showing that rigidity of $H$ and genericity of the position of $v$
together preclude any change of distance in $W$.
Suppose $s_v=0$. Write $p$ for the generic placement and put ${\mathbb K}=\Q(p_i:i\ne v)$.
The argument in the proof of Theorem~\ref{main} for choosing the
second placement generic up to isometry uses only the rigidity of $G$
and hence applies also when $s_v=0$.
Write $q$ for the second placement. In its
generic representative the squared edge lengths of $H$ and the
squared distances of all pairs in $H$ generate nested fields over
$\Q$ of the same transcendence degree, since
$r(H)=r(K_{V(H)})=3|V(H)|-6$. The smaller field lies in $\mathbb K$
by equality of the edge lengths. Thus all these squared distances,
and hence the coordinates of $q$ on $H$ after normalization, are
algebraic over $\mathbb K$. The coordinates of $p_v$ remain
algebraically independent over this extension.
As in the proof of Theorem~\ref{main}, subtracting the squared distance
equations for four affinely independent neighbors gives $q_v=Mp_v+b$
over this extension. Substitution and algebraic independence give
the polynomial identities
\[
  \|Mx+b-q_i\|^2=\|x-p_i\|^2\qquad(i\in W).
\]
Comparing quadratic and linear terms gives $M^\top M=I$ and
$M^\top(q_i-b)=p_i$. Thus $q_i=Mp_i+b$ for every neighbor, contrary
to the change in distance. Since $0\le s_v\le1$ is integral, $s_v=1$.
Subtracting one squared distance equation at $v$ from the others
and eliminating the position of $v$ in the second placement gives
an affine space of possible positions of $v$ in the first placement, of dimension at least $3-s_v=2$ by Section~\ref{apply}.
It is therefore a plane or the whole space. Theorem~\ref{mirrorout} rules out the plane, since
$G*v$ is generically globally rigid. In the remaining case the proof
of Theorem~\ref{main} yields $B_v$: the five vertices of $W$ have
four common neighbors in $\cl H$. Thus Theorem~\ref{collapse} forces
$G\cong K_{5,5}$, the stated exception.
\end{proof}

Theorem~\ref{sum} supplies a vertex to eliminate, and Theorem~\ref{peel}
reduces the problem to a smaller graph. To carry the torso condition
through this induction, we identify the torsos of the smaller graph.
\begin{proof}[Proof of Theorem~\ref{tor}]
Figures~\ref{fig:torso} and~\ref{fig:eliminate} illustrate the two ways of constructing a torso: completing component boundaries and eliminating vertices one at a time.
Two distinct vertices $i,j\in B$ are adjacent in $\operatorname{Tor}(G,B)$
precisely when there is a path from $i$ to $j$ all of whose internal
vertices lie outside $B$. Eliminating a vertex replaces each two-edge subpath through it by
a single edge. Conversely, we can expand each new edge into a path
through the eliminated vertex and remove repetitions from the resulting
walk. Thus eliminating $V\setminus B$ in any order gives the torso. In particular,
\[
       \operatorname{Tor}(G*v,B)=\operatorname{Tor}(G,B)
               \qquad(v\notin B).
\]

Generic global rigidity passes to every torso. Indeed, take a generic
placement of the torso and extend it generically to $V$. In any
equivalent placement of the torso, the neighbors in $B$ of a given
component of $G-B$ form a congruent copy of the original clique.
For each component, choose an isometry taking its boundary vertices
to their new positions and apply it to the entire component. Distinct
components can be moved independently since no edge joins them.
A noncongruent equivalent placement on $B$ would therefore yield one
on $V$. Hendrickson's necessary conditions \cite[Theorem~2.5]{survey},
applied to $G$ and to each torso of order at least five, give the
necessary connectivity and redundancy conditions. Finally, $K_{5,5}$ is not globally rigid \cite[Section~3.4]{GHT}.

For sufficiency, induct on $n$. A $4$-connected graph on five vertices
is complete. Let $n\ge6$. Taking $B=V$ gives redundant rigidity, so
Theorem~\ref{sum} supplies a vertex $v$ with $s_v\le1$. The graph $G*v$
is $4$-connected, since even after deleting at most three other vertices
we can replace any two-edge subpath through $v$ by an edge. It contains a clique on at least
four vertices, namely $N_G(v)$, so it cannot be $K_{5,5}$. By the torso
identity, all its torsos of order at least five are redundantly rigid.
Hence $G*v$ is generically globally rigid by induction. Since $G\not\cong K_{5,5}$ by hypothesis, Theorem~\ref{peel} gives global rigidity of $G$.
\end{proof}

The six pairs on a boundary of four vertices are independent in the
rigidity matroid, so redundancy need not pass to such a torso (Figure~\ref{fig:chain}). On a larger boundary each edge of the clique belongs
to a $K_5$ circuit. If every boundary has at least five vertices, as holds for torsos on at least five vertices of a $5$-connected graph, redundant rigidity passes to the torso, giving the following consequence of Theorem~\ref{tor}.

\begin{theorem}\label{five}
A $5$-connected graph is generically globally rigid in three dimensions
if and only if it is redundantly rigid and is not isomorphic to $K_{5,5}$.
\end{theorem}
\begin{proof}
Necessity follows from Hendrickson's conditions and the failure of
global rigidity for $K_{5,5}$. For sufficiency fix $B\subseteq V$ with $|B|\ge5$
and put $T=\operatorname{Tor}(G,B)$.
Each component of $G-B$ has at least five neighbors in $B$, since a
smaller boundary would separate it from a vertex of $B$. At a generic
placement, an infinitesimal motion of $T$ restricts to a rigid motion
on each boundary clique. Extend the placement generically and assign
the corresponding rigid motion to each component. Since $G$ is rigid,
the extended motion is trivial, and hence $T$ is rigid.

Each edge of a boundary clique belongs to a $K_5$ circuit and can
therefore be deleted without lowering the rank. Any edge $e$ outside the
boundary cliques belongs to $G[B]$, and
deleting it changes neither the components of $G-B$ nor their
boundaries. Thus $T-e=\operatorname{Tor}(G-e,B)$.
Applying the same extension argument to the rigid graph $G-e$ gives
rigidity of $T-e$. Every such $T$ is thus redundantly rigid, and
Theorem~\ref{tor} applies.
\end{proof}

\subsection{Deciding global rigidity by local rank queries}

Although Theorem~\ref{tor} quantifies over all vertex subsets, a single
chain of torsos suffices for recognition. For at most four vertices,
test completeness. On larger graphs repeat the following steps.
\begin{enumerate}
\item Reject if the current graph fails $4$-connectivity or redundant
rigidity, or is isomorphic to $K_{5,5}$.
\item Accept if five vertices remain.
\item Compute $r(G-v)$ for each vertex. Choose any $v$ with $s_v\le1$
and replace $G$ by $G*v$.
\end{enumerate}
Theorem~\ref{sum} ensures that there is always an eligible vertex,
and after step 1 Theorem~\ref{peel} shows that each replacement preserves the answer.
For a deterministic algorithm, choose the eligible vertex of least
label.

The first round tests rigidity of the input graph and of each
single-edge deletion. Repeating these tests from scratch would take
$O(n^3)$ rank queries in total. In fact, at most six edge deletions
need to be tested after each elimination. To see this, suppose that
$G$ has passed step 1, put $W=N_G(v)$ and let $T=G*v$. As in the
proof of Theorem~\ref{five}, every infinitesimal motion of $T$ extends
to $G$, since it is trivial on the clique $W$. Thus $T$ is rigid.
For $e\in E(T)\setminus E(K_W)$ we have $T-e=(G-e)*v$, so rigidity
of $G-e$ gives rigidity of $T-e$ by the same argument. If $|W|\ge5$,
each edge of $K_W$ belongs to a $K_5$ circuit and its deletion
preserves rank. Since $G$ is $4$-connected, the only remaining case is
$|W|=4$, when we test the six edges of $K_W$, including any that
already belonged to $G$.

The initial rigidity and redundancy tests use at most $1+\binom n2$
queries. Each elimination uses at most $n$ vertex-deletion queries
and at most six further queries as above. Hence at most
$1+\binom n2+n(n+6)=O(n^2)$ rank queries suffice.
The connectivity test, comparison with $K_{5,5}$ and completion of
the neighborhood all take polynomial time. The deterministic algorithm
of van Dobben de Bruyn and Tyomkyn~\cite[Theorem~3.2]{DBT} answers each
rank query in polynomial time. Thus the entire algorithm runs in
deterministic polynomial time. The finite checks for the examples in
Section~\ref{intro} are independent of this complexity bound.

\section{Thin covers of the original graph}\label{thin}

In the introduction we covered all the edges of each ring by cliques.
In general the maximal cliques of order at least five in the rigidity
closure may leave edges uncovered. To use the rank formula of
\cite{CJT}, we count such edges individually and cover
the others by vertex sets. The single block $V$ gives the rank bound $3n-6$.
Theorem~\ref{covergeneral} asks whether every other admissible cover
gives a strictly larger bound.

Let $\mathcal X$ be a family of subsets of $V$, each of size at least
five, called blocks. It covers an edge set if each edge has both ends
in some block. It is \emph{$3$-thin} if distinct blocks intersect in
at most three vertices, and \emph{$4$-shellable} if the blocks admit
an order in which each meets the union of its predecessors in at most
four vertices. Put $t_{ij}=|\{X\in\mathcal X:i,j\in X\}|$ and define
\[
       \operatorname{val}(\mathcal X)
          =\sum_{X\in\mathcal X}(3|X|-6)
                -\sum_{ij:t_{ij}>0}(t_{ij}-1).
\]
The first sum adds the ranks of the block cliques. The second corrects for
repeated pairs, including nonedges of $G$. We allow the empty family, of value zero.

\begin{theorem}\label{covergeneral}
Suppose $n\ge5$ and $G\not\cong K_{5,5}$. Then $G$ is generically
globally rigid in three dimensions if and only if for every
$F_0\subseteq E$ and every $3$-thin, $4$-shellable cover $\mathcal X$
of $E\setminus F_0$,
\[
           |F_0|+\operatorname{val}(\mathcal X)\ge 3n-6,
\]
with equality only for $F_0=\varnothing$ and $\mathcal X=\{V\}$.
\end{theorem}
We call a pair $(F_0,\mathcal X)$ attaining equality \emph{tight}. It is nontrivial if
$(F_0,\mathcal X)\ne(\varnothing,\{V\})$.

The key step in passing from Theorem~\ref{tor} to this criterion is the following. Suppose $G$ is $4$-connected and redundantly rigid. If a torso on at
least five vertices fails to be redundantly rigid, it is still rigid by the motion extension argument above. We count a rank-lowering edge individually and use the rank formula for the remaining edges. We shall lift the resulting tight cover of the torso to a nontrivial one attaining
equality on $G$, even though some torso edges may be absent from $G$.
The total
$|F_0|+\operatorname{val}(\mathcal X)$ increases by three for each
vertex restored, exactly the increase in the rank required for rigidity.

Conjecture~4.9 of \cite{survey} proposes this cover criterion but states no lower bound on block size.
Following Lemma~4.8 there, we interpret it as requiring at least five
vertices per block. Theorem~\ref{covergeneral} proves this version. The same criterion
holds if we allow blocks of size four. To see this, it suffices to remove all four-vertex blocks from a violating cover while preserving the violation. Removing such a block decreases
the value of the cover by the number of pairs unique to the block.
Placing any newly uncovered edges in $F_0$ therefore cannot increase
the total. The remaining order still witnesses $4$-shellability, and $3$-thinness is inherited. By $3$-thinness, a four-vertex block cannot coexist with
the block $V$, so this reduction cannot turn a nontrivial equality
into the trivial one.
Allowing triples, on the other hand, would let us adjoin a triangle after the block $V$ at zero net cost and thereby violate the equality condition.

\begin{proof}
For necessity, let $X_1,\ldots,X_k$ be a shelling order and put
$C_i=\bigcup_{j\le i}K_{X_j}$, with $C_0=\varnothing$.
The edges in $K_{X_i}\cap C_{i-1}$ are supported on at most four
vertices, hence independent. Rank submodularity gives
\[
 r(C_i)-r(C_{i-1})\le 3|X_i|-6-|K_{X_i}\cap C_{i-1}|.
\]
Each pair $uv$ in the blocks is subtracted $t_{uv}-1$ times.
Summing and using $E\subseteq C_k\cup F_0$ gives
$r(G)\le |F_0|+\operatorname{val}(\mathcal X)$.
Generic global rigidity gives $r(G)=3n-6$ and redundant rigidity.
In case of equality, any $e\in F_0$ would give $r(G-e)\le3n-7$
by omitting $e$ from $F_0$, contrary to redundant rigidity. Thus
$F_0=\varnothing$. By \cite[Lemma~4.8]{survey}, a cover of all edges
of a globally rigid graph satisfying these overlap and order conditions
has value greater than $3n-6$ if it has at least two blocks.
This leaves a single block, necessarily $V$
since every vertex has an incident edge.

\paragraph{Recovering connectivity and redundant rigidity.}
Assume the cover condition. For any edge set $A$ let $\mathcal X_A$
consist of the maximal cliques of size at least five in $\cl A$, and put $D_A=\cl A\setminus\bigcup_{X\in\mathcal X_A}K_X$.
By \cite[Theorems~4.5 and~6.3]{CJT} and \cite[Theorem~1.1]{JT},
$\mathcal X_A$ is $2$-thin (distinct blocks meet in at most two
vertices, so in particular it is $3$-thin) and $4$-shellable, and
\[
                 r(A)=|D_A|+\operatorname{val}(\mathcal X_A).
\]
To use $D_A$ as the set of individually counted edges, we must check
that it contains no pair added in taking the closure.
For $e\in D_A$ the same blocks cover $(\cl A)\setminus\{e\}$
apart from $D_A\setminus\{e\}$. The submodularity bound above gives
$r((\cl A)\setminus\{e\})\le |D_A|-1+\operatorname{val}(\mathcal X_A)=r(A)-1$.
In particular $e$ is a coloop of $\cl A$ and must belong to $A$,
since otherwise $(\cl A)\setminus\{e\}$ would contain $A$.

Taking $A=E$, $F_0=D_E$ and $\mathcal X=\mathcal X_E$ gives $3n-6\le r(E)\le3n-6$, so $G$ is rigid.
If deleting $e$ lowers the rank, put $A=E\setminus\{e\}$. Then
$F_0=D_A\cup\{e\}$ gives total value $r(A)+1=3n-6$, contrary to
the equality clause since $F_0$ is nonempty. Thus $G$ is redundantly
rigid. Its minimum degree is at least four, since a vertex of degree
at most two in a rigid graph on $n\ge5$ vertices would admit a
nonzero infinitesimal motion fixing all other vertices, and deleting
an incident edge at a vertex of degree three would produce such a vertex.
A separating set $S$ of
at most three vertices would give a cover by two blocks, one on each
side with $S$ included in both. Each has size at least five by the
degree bound. Their value is
\[
                 3n+3|S|-12-\binom{|S|}{2}\le3n-6,
\]
contradicting either the inequality or its equality clause. Hence $G$
is $4$-connected.

\paragraph{Lifting a tight cover from a torso.}
By Theorem~\ref{tor} it remains to prove redundant rigidity of each torso of order at least five.
Fix $B\subseteq V$ with $|B|\ge5$ and let $T=\operatorname{Tor}(G,B)$.
For each component $C$ of $G-B$, put $S_C=N_G(C)\cap B$.
We have $|S_C|\ge4$ by $4$-connectivity. The motion extension in
Theorem~\ref{five} works already for boundary cliques of order four,
so $T$ is rigid. Suppose $T-e$ is flexible. Then for
$A=E(T)\setminus\{e\}$ we have $r(A)=3|B|-7$ and $e\notin\cl A$,
where closure is taken on $B$. Applying the argument for $D_A\subseteq A$ on $B$, we see that $D_A$ consists of edges of $T$. Hence $\mathcal X_A$ together with
$D_A\cup\{e\}$ has value $r(A)+1=3|B|-6$. These individual pairs
are precisely the edges of $T$ outside the blocks, and no block
contains $B$ since none contains both ends of $e$.

If $|S_C|\ge5$, every edge
of $K_{S_C}$ belongs to a $K_5$ circuit in $T$. Hence none can be the
rank-lowering edge $e$, and $K_{S_C}\subseteq A$. It follows that
$S_C$ lies in a block of $\mathcal X_A$. Whenever the boundary lies in
a block, including when it has size four, add all of $C$ to one such
block. The new vertices occur nowhere else. The intersections and
shelling order are preserved, and the increase in value is $3|C|$.

\Needspace{18\baselineskip}
Every remaining boundary is a four-set $S$ contained in no block of
$\mathcal X_A$. Append a single block consisting of $S$ and the $m$ vertices
of all components with that boundary. Two separate
blocks would share all four vertices of $S$. Each enlarged old block
meets the new one in at most three vertices, since it still omits a
vertex of $S$. Two appended blocks have distinct four-set boundaries and thus meet in at
most three vertices, and the new block meets the entire preceding union
only within $S$. Figure~\ref{fig:boundary} shows the grouping for two components.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[font=\small]
\foreach \i in {0,1}{
\begin{scope}[xshift=\i*6.8cm]
\ifnum\i=0
 \draw[accent,thick,fill=accent!6,rounded corners=10pt] (-2.5,-1.08) rectangle (.65,1.08);
 \draw[orange!80!black,thick,dashed,rounded corners=10pt] (-.65,-.94) rectangle (2.5,.94);
\else
 \draw[accent,thick,fill=accent!6,rounded corners=10pt] (-2.5,-1.08) rectangle (2.5,1.08);
\fi
\foreach \x/\n in {-1.62/1,1.62/2}{
 \node[draw=ink!50,rounded corners=4pt,fill=white,minimum width=12mm,minimum height=9mm] at (\x,0) {$C_{\n}$};}
\foreach \x in {-.33,.33}{\foreach \y in {-.34,.34}{
 \ifnum\i=1 \foreach \u in {-.33,.33}{\foreach \v in {-.34,.34}{
 \draw[blue!65!black,thin] (\x,\y)--(\u,\v);}}\fi}}
\foreach \x in {-.33,.33}{\foreach \y in {-.34,.34}{\fill[blue!75!black] (\x,\y) circle (2pt);}}
\node at (0,.66) {$S$};
\ifnum\i=0 \node at (0,-1.49) {$(S\cup C_1)\cap(S\cup C_2)=S$};
\else \node at (0,-1.49) {$S\cup C_1\cup C_2$};\fi
\end{scope}}
\node at (3.4,0) {$\Longrightarrow$};
\end{tikzpicture}
\caption{The two proposed blocks on the left would share four vertices, violating $3$-thinness. Merging them gives a block of size $4+m$, where $m=|C_1|+|C_2|$. Each blue pair is a torso edge. Correcting an overlap or dropping an individually counted edge subtracts one per pair, giving $3(4+m)-6-6=3m$.}
\label{fig:boundary}
\end{figure}

Each of the six pairs of $S$ is an edge of $T$. If already covered,
it increases the overlap correction by one. Otherwise it is still
counted individually, and we remove that individual charge. Thus each of the six pairs contributes a correction of one,
and the net increase is $3(4+m)-6-6=3m$.
Every edge incident with a vertex of $C$ is covered by the block
containing $C\cup S_C$, and the original edges within $B$ remain
covered or counted individually.
All edges added in forming $T$ now lie in covered boundary cliques, so
every remaining individual pair is an original edge. We have obtained
an admissible cover of $G$ with total value
$3|B|-6+3|V\setminus B|=3n-6$. This cover is nontrivial, since no
block contains all of $B$. The contradiction proves redundant rigidity
of every torso, and Theorem~\ref{tor} completes the proof.
\end{proof}

\subsection{Tight covers and cancellation}

Suppose $G$ is $4$-connected and redundantly rigid. Rigidity already
rules out a value below $3n-6$ in Theorem~\ref{covergeneral}. If equality
held with $e\in F_0$, the
rank bound for $G-e$ would be at most $3n-7$, contrary to redundant rigidity. Consequently, apart from
$K_{5,5}$, the only obstruction is a cover of all edges by at least
two blocks with value $3n-6$.

Such a cover also exhibits a separator of order four. In every shelling order the last block
meets the union of its predecessors in exactly four vertices. Indeed, the shelling condition bounds the intersection by four,
whereas the last block and the union of its predecessors each contain
at least five vertices. Each therefore contains a vertex outside the other. Since every edge is covered, the intersection separates
the two sides. Thus $4$-connectivity gives the matching lower bound.

We now relate tight covers to the stress matrix test for global rigidity.
At a generic placement the test asks whether some stress matrix has rank $n-4$. Expressing a
stress in a basis and expanding a principal minor of order $n-4$ row by row
leads to determinants whose rows may come from different basis stresses.
Different choices of rows can give the same monomial in the stress
coefficients. Thus a zero determinant polynomial would by itself tell
us only that the corresponding terms sum to zero. Can nonzero terms
cancel in this way when global rigidity fails? The common stress kernel
rules this out. Theorem~\ref{covergeneral} then identifies the graphs
for which every choice of rows gives zero.

At a placement $p$ we call a vector affine if it has the form
$(a+b^\top p_i)_{i\in V}$ for $a\in\R$ and $b\in\R^3$.
Fix a generic placement and a basis $B_0$ of the rigidity matroid
restricted to $E$. For each $e\in E\setminus B_0$, let $\Omega_e$
be the stress matrix of its fundamental circuit, normalized to give
$e$ stress one. This circuit is the unique circuit in $B_0\cup\{e\}$.
The resulting stresses form a basis: their restrictions to $E\setminus B_0$
are the unit vectors, and no nonzero stress is supported on $B_0$.
Fix four vertices as roots and let $U$ consist of the
remaining vertices. For every map $f:U\to E\setminus B_0$, form the
determinant
\[
                \Delta_f=\det\bigl((\Omega_{f(i)})_{ij}\bigr)_{i,j\in U}.
\]
The rows may come from different stresses. For $G$ as above, $4$-connected and redundantly rigid, we claim that \emph{all}
these determinants vanish identically as rational functions of the placement coordinates precisely when $G\cong K_{5,5}$
or a nontrivial tight cover as above exists.

By Theorem~\ref{covergeneral} and the characterization above, it suffices to show
that all $\Delta_f$ vanish exactly when generic global rigidity fails.
For a generically globally rigid graph there is a stress
matrix $\Omega$ of rank $n-4$ \cite[Theorem~1.14]{GHT}. Its principal submatrix on
$U$ is nonsingular. Indeed, the constant column and the three coordinate
columns lie in $\ker\Omega$ and form a basis by affine independence
and the rank of $\Omega$. Extend a vector in the kernel of the principal
submatrix by zeros at the roots. Its image under $\Omega$ is supported
on the roots and orthogonal to the four affine coordinate columns.
Affine independence of the roots forces the image to vanish. The
extended vector is then affine and zero on the roots, hence zero.
Writing $\Omega=\sum_{e\in E\setminus B_0}c_e\Omega_e$ and expanding
by multilinearity in the rows gives
\[
 0\ne\det\Omega[U,U]=
 \sum_{f:U\to E\setminus B_0}\left(\prod_{i\in U}c_{f(i)}\right)\Delta_f.
\]
Thus at least one $\Delta_f$ is nonzero.

Conversely, if generic global rigidity fails, the intersection of the kernels of all stress matrices
contains a nonaffine vector \cite[Theorem~4.4]{GHT}. Subtract the affine
function agreeing with it at the four roots. Every stress matrix
annihilates affine functions, so the resulting vector still lies in
the common kernel of all stress matrices. It is nonzero because the original vector is not affine. It
vanishes at the roots, so its restriction to $U$ is a nonzero vector
in the right kernel of each matrix defining a $\Delta_f$. Hence all $\Delta_f$ vanish.

For a nontrivial tight cover the blocks themselves give an extra
kernel vector. Complete each block $X$ to a clique. In a shelling order
the repeated edges at each step lie on at most four vertices and are
independent. Thus the sum of the clique ranks less the ranks of the
overlaps equals the cover value $3n-6$, the rank of the union since
it contains $G$. By the row space argument for (9) in
Section~\ref{outlook}, every stress of $G$, extended by zeros, is a
sum of stresses on the block cliques. Hence every vector that is
affine on each block belongs to the common kernel. Each block imposes
$|X|-4$ linear conditions. The second block adds at least $|X|-3$
vertices and each subsequent block adds at least $|X|-4$, so
$\sum_X(|X|-4)<n-4$. The common kernel therefore has dimension at
least five.

Finally, the normalized stresses are rational functions of the generic
coordinates, obtained by solving the equilibrium equations on a basis.
Choose a common polynomial denominator $d$ over $\Q$ for the entries of all
these matrices. It is nonzero at a generic placement. By algebraic
independence, $\Delta_f$ vanishes there if and only if every coefficient
of $d^{|U|}\Delta_f$ is zero, that is, the signed contributions to each
monomial cancel. Thus simultaneous cancellation for all $f$ occurs precisely when
$G\cong K_{5,5}$ or there is a nontrivial tight cover. Individual choices
of rows may still give zero even when the graph is generically globally
rigid.

\section{Higher dimensions}\label{outlook}

We ask which parts of Theorem~\ref{tor} extend to $\R^d$ for $d\ge4$.

\paragraph{How many degrees of freedom can a deletion leave?}
The induction in Section~\ref{algorithm} starts by choosing a vertex
whose deletion leaves at most one degree of freedom. Can we still
make this choice in dimension four?
Let $d\ge3$ and let $G$ be a $(d+1)$-connected graph on $n\ge d+2$
vertices, redundantly rigid in $\R^d$. Write $r_d$ for generic rigidity
rank in $\R^d$ and put
\[
 s_v^{(d)}=d(n-1)-\binom{d+1}{2}-r_d(G-v).
\]
Then
\[
 \sum_v s_v^{(d)}\le (d-1)(n-d-2).
\]
In particular, at least $d+2$ vertices satisfy $s_v^{(d)}\le d-2$.

In the terminology of Jackson, Jordán and Villányi~\cite[Section~4]{JJV},
$r_d(G)-r_d(G-v)=d+s_v^{(d)}$ is the rank contribution of $v$ in
an ordering that puts $v$ last. Their average is over vertex orders.
Here we put each vertex last in turn and sum over the vertices.

We adapt the proof of Theorem~\ref{sum}. Write $x_e$ for evaluation
at edge $e$ on the equilibrium stress space. With $t=|E|-dn+\binom{d+1}{2}$ and $k_v$ defined by stress
restriction as before, the calculation in (8) gives
\[
 k_v=\deg(v)-d-s_v^{(d)},\qquad
 \sum_v k_v-2t=dn-d(d+1)-\sum_v s_v^{(d)}.
\]
Split the star at each vertex into as many parts as possible whose
spans of edge evaluations form a direct sum. Let $n'$ and $c$ be the
numbers of vertices and components of the resulting graph.
The equilibrium equation now gives $d$ relations, each of which still
holds separately on every part of a split star. Since any $d$ edge
directions at a vertex are independent and redundant rigidity makes each $x_e$ nonzero,
each part has at least $d+1$ edges. The cut vertex argument and the
two orders use only equilibrium and the direct sum property, so
$\sum_v k_v-2t\ge n'-2c$ as before. If $c\ge2$, each component
projects to at least $d+2$ labels, of which at least $d+1$ are shared
with other components by $(d+1)$-connectivity. Hence
$n'-n\ge (d+1)c/2\ge2c$. For $c=1$ we have $n'\ge n$.
Thus $n'-2c\ge n-2$ in either case, giving the bound.
Each vertex with $s_v^{(d)}\ge d-1$ contributes at least $d-1$ to
the sum, so there are at most $n-d-2$ such vertices.

Equality holds whenever $t=1$, since then every $k_v=1$ and
$\sum_v k_v-2t=n-2$. Examples include $K_{d+2}$ in dimension $d$
and $K_{5,5}$ in dimension three, where $t=25-30+6=1$.

For $d=4$ the bound guarantees a vertex with $s_v^{(4)}\le2$.
The constant two is best possible. Consider the Harary graph
$H_{7,18}$~\cite{Harary} on the residues modulo $18$, with two vertices
adjacent if their difference is $\pm1,\pm2,\pm3$ or $9$.
It is $7$-regular with $63$ edges. To see that it is $5$-connected,
delete at most four vertices. In the cyclic order of the surviving
vertices, at most one gap can contain three or more deleted vertices.
All other consecutive pairs are adjacent, giving a spanning path.

For each edge $e$ the rigidity matrix of $H_{7,18}-e$ has rank $62$
modulo $101$ at the placement
\[
      p_{ij}=(4i+j)^5\bmod 101
      \qquad(0\le i<18,\;1\le j\le4).
\]
The computation is reproduced by \path{checks/check_c18.py}.
A nonzero minor modulo $101$ certifies the same lower bound over the
rationals and hence at a generic placement. Since $62=4\cdot18-10$,
the graph is redundantly rigid. Moreover, the $62$ rows left by any
edge deletion are independent. Deleting a vertex $v$ removes seven
edges, so the remaining $56$ rows are a subset of such an independent
set. Thus for every $v$,
\[
       s_v^{(4)}=4\cdot17-10-56=2.
\]
The sum is $36=3(18-6)$, attaining the bound. In particular, an
elimination argument covering all $5$-connected redundantly rigid
graphs in dimension four cannot always begin with a deletion leaving
at most one degree of freedom.

\paragraph{What do the proper torsos detect?}
Global rigidity
passes to every torso by the same isometry argument as in
Section~\ref{algorithm}. Hence, for $n\ge d+2$, global rigidity implies
$(d+1)$-connectivity and redundant rigidity of every torso on at least
$d+2$ vertices. Connelly's examples~\cite{Con91} show that these two conditions do not suffice. If $a,b\ge d+2$ and $a+b=\binom{d+2}{2}$, then
$K_{a,b}$ is redundantly rigid but fails to be globally rigid
\cite[Theorem~5]{FJ}. Its connectivity is $\min(a,b)\ge d+2$.
No proper torso detects this failure of global rigidity.
Indeed, eliminating any vertex makes the opposite
part a clique. Once this clique is fixed, the distances from each remaining
point to the vertices of the clique determine that point uniquely: subtracting one squared distance from
the other $d$ for $d+1$ affinely independent anchors gives a nonsingular
linear system. The graph after elimination is therefore globally rigid.
For any proper torso, eliminate one vertex outside the
retained set first. The torso is now a torso of the globally rigid
graph just obtained, hence is itself globally rigid. In dimension
four the two possibilities are $K_{6,9}$ and $K_{7,8}$.

\paragraph{An infinite family with globally rigid proper torsos.}
For fixed $d$ the list of complete bipartite examples above is finite.
Could a finite list of exceptions play the role of $K_{5,5}$ in
Theorem~\ref{tor}? We show that even testing every proper torso
does not suffice to make such a list finite.
Infinite families satisfying Hendrickson's conditions but failing global
rigidity were given by Frank and Jiang~\cite{FJ} for $d\ge5$ and by
Jordán, Király and Tanigawa~\cite{JKT} for $d\ge3$.

The five-dimensional attachments of Frank and Jiang~\cite[Theorem~20]{FJ}
illustrate what a proper torso can detect. Take four disjoint sets
$A_1,A_2,A_3,A_4$ of sizes $2,3,5,4$, respectively, and join all pairs
between consecutive sets. Identify $A_1\cup A_4$ with six vertices of a
$6$-connected redundantly rigid graph $J$ in $\R^5$, for instance
$K_n$ with $n\ge7$. The torso $T$ on the fourteen vertices of the chain
is the chain together with a clique on $A_1\cup A_4$.
Indeed, each component of $J-(A_1\cup A_4)$ has all six vertices as
neighbors by $6$-connectivity and no other neighbors on the chain.

As observed in~\cite[following Proposition~21]{FJ}, $T$ consists of
$K_{7,7}$ with parts $A_1\cup A_3$ and $A_2\cup A_4$, together with
the seven edges internal to $A_1$ or $A_4$. At a generic placement the
two parts admit nonzero affine dependences $\alpha$ and $\beta$.
Their products $\alpha_i\beta_j$ give a nonzero stress on $K_{7,7}$,
since $\sum_j\beta_j(p_j-p_i)=0$ and similarly on the other side.
Writing $r_5$ for generic rigidity rank in $\R^5$, we obtain for each of
the seven internal edges $e$
\[
 r_5(T-e)\le (49-1)+6=54<55=5\cdot14-15.
\]
The torso therefore fails the redundant rigidity test.

For each $d\ge4$ we construct arbitrarily large $(d+1)$-connected,
redundantly rigid graphs that fail to be globally rigid although every
proper torso is globally rigid.

We first construct an auxiliary graph $H$ whose vertices represent
bodies and whose edges represent hinges. Eliminating a vertex on a hinge
will correspond to contracting the associated edge. We want only the partition
into singletons to attain equality in the tree-packing inequality below.
Contracting any edge will then eliminate the only equality case.
Put $D=\binom{d+1}{2}$. Start with a cycle of length $D$.
Repeatedly replace an edge $xy$ by two internally disjoint $xy$-paths
of lengths $2$ and $D-1$, using fresh internal vertices (Figure~\ref{fig:paths}).

\begin{figure}[htbp]
\centering\begin{tikzpicture}[font=\small]
\draw[ink,thick] (0,0)--(2,0);
\node at (3.35,0) {$\Longrightarrow$};
\draw[accent,very thick] (4.7,0)--(7.2,1)--(9.7,0);
\draw[blue!65!black,thick] (4.7,0)--(5.26,-.63)--(5.94,-.95)--(8.46,-.95)--(9.14,-.63)--(9.7,0);
\foreach \x in {0,4.7}{\fill[ink] (\x,0) circle (2pt) node[left] {$x$};}
\foreach \x in {2,9.7}{\fill[ink] (\x,0) circle (2pt) node[right] {$y$};}
\foreach \x/\y in {7.2/1,5.26/-.63,5.94/-.95,6.444/-.95,6.948/-.95,7.452/-.95,7.956/-.95,8.46/-.95,9.14/-.63}
 \filldraw[fill=white,draw=ink,thick] (\x,\y) circle (2pt);
\node[above] at (7.2,1) {\ifdefined\ringtitle 長さ\else length\fi\ $2$};
\node[below=3pt] at (7.2,-.95) {\ifdefined\ringtitle 長さ\else length\fi\ $D-1=9$};
\end{tikzpicture}
\caption{One replacement for $d=4$. Open circles mark the new vertices, one on the upper path and eight on the lower. Removing the old edge gives a net gain of nine vertices and ten edges.}
\label{fig:paths}
\end{figure}
Each resulting
graph $H$ satisfies
\[
 (D-1)|E(H)|=D(|V(H)|-1),\qquad
 (D-1)|E(H[X])|<D(|X|-1)\quad(2\le |X|<|V(H)|).
\]
\par\Needspace{10\baselineskip}
Indeed the cycle satisfies both conditions, and each replacement adds
$D$ edges and $D-1$ vertices. For the strict inequality consider the
potential $(D-1)|E(H[X])|-D(|X|-1)$. With at most one old vertex the
induced graph is a forest. Otherwise compare with the potential on
the old vertices of $X$ before replacement. If all vertices of a new path, including both endpoints, lie in $X$, the path of length
$\ell$ contributes $(D-1)\ell-D(\ell-1)=D-\ell$.
On an incomplete path each retained segment meets at most one old
endpoint. Thus $r$ retained new vertices account for at most $r$
edges and contribute at most $(D-1)r-Dr=-r$. If both endpoints
belong to $X$, the two paths together can at most recover the $D-1$
lost on deleting $xy$, with equality only for two whole paths.
If $X$ omits an old vertex the old potential was already negative.
If it contains all old vertices, properness forces at least one path
to be incomplete, so the potential drops strictly from zero.

Replace each edge of $H$ by a disjoint set of $d-1$ vertices, its
hinge. At each vertex of $H$ make the union of its incident hinges a
clique, called a body. Write $S_H$ for the resulting graph. For a
partition $\mathcal P$ of $V(H)$ into $t\ge2$ parts, write
$e_H(\mathcal P)$ for the number of edges joining different parts.
The body-hinge graph of \cite{JKT} enlarges each body clique by
$d+1$ new vertices belonging only to that body, called its core.
For $d\ge3$ and minimum degree at least two in $H$, the skeleton
lemma \cite[Lemma~3.1]{JKT} says that deleting the cores of the bodies
to obtain $S_H$ preserves both rigidity and global rigidity in either
direction. Hence the body-hinge theorems \cite{JKT} (with the corrected
sufficiency proof in \cite{JKTfix}) and the tree-packing criterion
\cite[Section~2]{JKT} give the following test. The graph $S_H$ is rigid if and only if
$(D-1)e_H(\mathcal P)\ge D(t-1)$ for every such partition, and it is
globally rigid if and only if all these inequalities are strict.
Indeed, replace each edge of $H$ by $D-1$ parallel copies. Rigidity
is equivalent to the existence of $D$ edge-disjoint spanning trees in
this multigraph, and global rigidity to their existence after deletion
of any one copy. If every inequality is strict, deleting a copy decreases each crossing
count by at most one, so the weak inequalities still hold. If equality
holds for a partition, deleting any copy crossing it violates its inequality.

Subtracting the internal edges of the parts from the total and using
$(D-1)|E(H)|=D(|V(H)|-1)$, we obtain
\[
 (D-1)e_H(\mathcal P)-D(t-1)
 =\sum_{X\in\mathcal P}\bigl[D(|X|-1)-(D-1)|E(H[X])|\bigr].
\]
A singleton contributes zero, whereas each larger part contributes
strictly positively since $t\ge2$. Thus equality holds precisely for
the partition into singletons. Hence $S_H$ is rigid and fails to be globally rigid.

To prove redundant rigidity we use $d\ge4$. Each body has at least $2(d-1)\ge d+2$ vertices, so every edge lies in a
copy of $K_{d+2}$. Deleting any edge of this clique leaves two
$d$-simplices sharing a facet. Their infinitesimal rigid motions agree
on $d$ affinely independent points and hence coincide. Thus the deleted
row is spanned by the remaining rows, proving redundant rigidity.

We next verify $(d+1)$-connectivity. The graph $H$ is bridgeless
and connected by construction. Deleting at most $d$ vertices of $S_H$
can empty at most one hinge since $2(d-1)>d$. Delete the corresponding
edge of $H$ if necessary. The graph remains connected, and along any
path its consecutive edges correspond to surviving hinges joined
completely within a body. Thus $S_H$ remains connected after any such deletion.

It remains to prove global rigidity of every proper torso. As in the
bipartite examples it suffices to eliminate one arbitrary vertex.
Here this operation corresponds to contracting an edge of $H$.
Let $P_e$ be the hinge corresponding to $e=xy$. Eliminating a vertex $u\in P_e$ merges the two incident
bodies. The result is $S_{H/e}$ with the other $d-2$ vertices of that
hinge attached to the merged clique and joined to one another.
Figure~\ref{fig:merge} illustrates this for $d=4$ when $x$ and $y$ both have degree two. Write $A,B$ for the other two hinges.

\begin{figure}[!htb]
\centering\begin{tikzpicture}[font=\small]
\foreach \k in {0,1}{
\begin{scope}[xshift=\k*8cm]
\foreach \i in {0,1,2}{
 \coordinate (a\i) at (0,1.1*\i);
 \coordinate (b\i) at (5,1.1*\i);
 \coordinate (p\i) at (2.5,{1.55*\i-.45});}
\foreach \i in {0,1,2}{
 \foreach \j in {0,1,2}{
 \ifnum\k=1 \draw[accent,dashed,semithick](a\i)--(b\j);\fi
 \ifnum\numexpr\k*\j\relax=1\else
 \draw[black!45](a\i)--(p\j)--(b\i);\fi}}
\foreach \t in {a,b,p}{
 \draw[ink,thick](\t0) to[bend left=28] (\t2);
 \ifnum\k=1\if\t p\else\draw[ink](\t0)--(\t2);\fi\else\draw[ink](\t0)--(\t2);\fi
 \foreach \i in {0,1,2}{
 \ifnum\k=1\if\t p\else\fill[ink](\t\i) circle(2pt);\fi\else\fill[ink](\t\i) circle(2pt);\fi}}
\foreach \i in {0,2}{\draw[ink,fill=white,thick](p\i) circle(3pt);}
\ifnum\k=0
 \node[draw=red!80!black,circle,fill=white,inner sep=2pt] at (p1){$u$};
 \node at (2.5,-1.02){$K_{A\cup P_e}\ \cup\ K_{P_e\cup B}$};
\else
 \node at (2.5,-1.02){$K_{A\cup B\cup(P_e\setminus\{u\})}$};
\fi
\node at (0,3.16){$A$};\node at (5,3.16){$B$};
\node at (2.5,3.16){\ifnum\k=0 $P_e$\else $P_e\setminus\{u\}$\fi};
\end{scope}}
\node at (6.5,1.1){$\xrightarrow{\ \textstyle *u\ }$};
\end{tikzpicture}
\caption{Eliminating $u$ adds the nine dashed edges between $A$ and $B$. The merged body in $S_{H/e}$ is the $K_6$ on $A\cup B$. The two remaining vertices of $P_e$ (open circles) enlarge it to a $K_8$.}
\label{fig:merge}
\end{figure}

Each replacement lengthens cycles through the old edge and creates
a cycle of length $D+1$. Thus $H$ has girth at least $D$, so both
$H$ and $H/e$ are simple. The contraction has minimum degree at least two. Every partition of
$H/e$ into at least two parts lifts to a partition of $H$ in which $x,y$
are together. Neither the number of parts nor the number of crossing
edges changes, and the part containing $x,y$ is not a singleton.
The strict inequalities therefore hold, so $S_{H/e}$ is globally
rigid. The merged clique has at least $2(d-1)$ vertices even before
the attachment and hence determines the added points by their distances
to $d+1$ affinely independent vertices. Thus $S_H*u$ is globally rigid.
For any proper torso, choose $u$ outside its vertex set and eliminate
it first. Further eliminations preserve global rigidity.

\paragraph{A cover condition.}
Neither connectivity, redundant rigidity nor inspection of the proper
torsos detects the failure of global rigidity in $S_H$. The overlaps
between its bodies, however, constrain the rank of a stress matrix.
This gives a further necessary condition analogous to the cover test
in Theorem~\ref{covergeneral}.
Let $d\ge3$, put $D=\binom{d+1}{2}$, and let $T$ be a rigid graph on $m\ge d+2$
vertices. Cover $E(T)$ by an ordered family of edge sets $A_1,\ldots,A_k$
on $V(T)$. We allow nonedges of $T$ in the sets and make no rigidity
assumption on the individual graphs. Write $X_i$ for the endpoints of
$A_i$, require $|X_i|\ge d+2$, and put $F_i=A_i\cap\bigcup_{j<i} A_j$.
Let $r_d$ denote generic rigidity rank in $\R^d$. Consider the implication
\[
 \sum_i\bigl(r_d(A_i)-r_d(F_i)\bigr)=dm-D
 \quad\Longrightarrow\quad
 \sum_i(|X_i|-d-1)\ge m-d-1 .                                  \tag{9}
\]

The hypothesis of (9) says that the rank bound obtained by correcting
for overlaps is exact. This will let us decompose stresses over the
sets $A_i$. The conclusion asks whether the summands can supply enough
rank for a stress matrix of rank $m-d-1$.
Every globally rigid $T$ satisfies (9). Indeed, submodularity bounds
the rank increase at step $i$ by $r_d(A_i)-r_d(F_i)$. The final rank
is $dm-D$ by rigidity. Equality on the left of (9) thus gives equality
at each step. At a generic placement the row spaces of $A_i$ and
the preceding union then intersect precisely in the row space of $F_i$.
Indeed, the intersection contains the shared rows and its dimension is
$r_d(A_i)$ minus the rank increase, hence $r_d(F_i)$.
Consequently every stress on the union is a sum of stresses supported
on the individual $A_i$. To see this, split a row dependence between
the new and old edges. The two partial sums are opposites in the
common row space, so subtracting a combination of the shared rows from
one side and adding it to the other gives two separate dependences.
Induction on the number of sets gives the decomposition. A stress matrix of rank $m-d-1$ exists on $T$
by \cite[Theorem~1.14]{GHT}. Extend its stress by zero to the union.
Each summand has a stress matrix of rank at most $|X_i|-d-1$, since
its restriction to $X_i$ annihilates the affine coordinate columns.
Subadditivity of matrix rank gives (9).

For the graphs $S_H$ constructed above with $d\ge4$, take the edge sets of the bodies in any order. Write
$h=|V(H)|$ and $b=|E(H)|$, so $m=(d-1)b$. Each overlap consists of disjoint hinge
cliques, each counted once over the whole order. These cliques have
independent rows on disjoint vertex sets, so the total overlap rank is
$b\binom{d-1}{2}$. Each vertex belongs to two
bodies, so the body ranks sum to $2dm-Dh$. Since
$d(d-1)-\binom{d-1}{2}=D-1$, the left sum is
$2dm-Dh-b\binom{d-1}{2}=dm-D$ by $(D-1)b=D(h-1)$.
The sum on the right is $2m-(d+1)h<m-d-1$, since
\[
 \frac{m}{h-1}=\frac{(d-1)D}{D-1}
 =\frac{d(d+1)}{d+2}<d+1.
\]
Thus every graph $S_H$ in this family violates (9).

To recover the three-dimensional criterion, let $T$ be $4$-connected
and redundantly rigid, with $T\not\cong K_{5,5}$. Suppose (9)
holds for every ordered cover of $T$ as above. As shown in Section~\ref{thin}, any nontrivial
equality case in Theorem~\ref{covergeneral} then has $F_0=\varnothing$
and at least two blocks. Take $A_i=K_{X_i}$ in a shelling order. Each $F_i$
lies on at most four vertices and is independent, so the left sum
is the cover value $3m-6$. The second block shares at most three
vertices with the first and each later block shares at most four
with the preceding union. Since $F_0=\varnothing$ and $T$ has no isolated
vertices, the blocks cover all $m$ vertices. Writing $b_i=|X_i\cap\bigcup_{j<i}X_j|$, we have
$\sum_i(|X_i|-4)=m-4+\sum_{i=2}^k(b_i-4)<m-4$, since $b_2-4<0$.
Thus (9) excludes every nontrivial equality for $T$. Rigidity gives
the weak cover inequality, so Theorem~\ref{covergeneral} gives global
rigidity. Conversely, every torso of a globally rigid graph is globally
rigid and hence satisfies (9) whenever it has at least five vertices.
This proves the three-dimensional analogue of the following conjecture
with $\mathcal E_3=\{K_{5,5}\}$.

In dimension three the sufficiency argument used (9) only for $T=G$.
In higher dimensions a failure of global rigidity may be easier to detect
after eliminating vertices. We therefore test every torso, so that an
exceptional graph can obstruct global rigidity even when it occurs only
as a torso of a larger graph.

\begin{conjecture}\label{higher}
For each $d\ge4$ there is a finite family $\mathcal E_d$ of graphs
such that a graph $G$ on at least $d+2$ vertices is globally rigid
in $\R^d$ if and only if $G$ is $(d+1)$-connected and, for every
$B\subseteq V(G)$ with $|B|\ge d+2$, the torso $\Tor(G,B)$ is
redundantly rigid in $\R^d$, satisfies (9) for every ordered cover of its
edge set as described above, and
is isomorphic to no member of $\mathcal E_d$.
\end{conjecture}

To isolate the finiteness assertion, fix $d\ge4$. The conjecture in
dimension $d$ is equivalent to the existence of a constant $c_d$ with
the following property. Suppose $G$ has at least $d+2$ vertices and is
not globally rigid, but every torso of $G$ on at least $d+2$ vertices
(including $G$ itself) is $(d+1)$-connected, is redundantly rigid and
satisfies (9) for every admissible ordered cover. Then some torso on
between $d+2$ and $c_d$ vertices fails to be globally rigid.

By the path description, torsos compose and inherit $(d+1)$-connectivity
on sets of size at least $d+2$. First suppose such a bound exists.
For $\mathcal E_d$ take one representative of each isomorphism class
of graphs on $d+2$ through $c_d$ vertices that fail global rigidity.
This family is finite. None of its members can be a torso of a globally
rigid graph. Conversely, the bound gives such a torso for every graph
that passes the three tests but fails global rigidity.

Now assume the conjecture. Every member of $\mathcal E_d$ of order
at least $d+2$ fails global rigidity, since it is a torso of itself.
Let $G$ satisfy the hypotheses of the bound. Among its torsos on at
least $d+2$ vertices that fail global rigidity, choose one, $T$, of
minimum order. Such a choice is possible since $G$ itself qualifies.
All torsos of $T$ on at least $d+2$ vertices pass the three tests by
composition. Applying the conjecture to $T$ gives a torso of $T$
isomorphic to a member of $\mathcal E_d$. By minimality it must be $T$
itself. Thus we may take
$c_d=\max(\{d+2\}\cup\{|V(J)|:J\in\mathcal E_d\})$.
The first dimension covered by Conjecture~\ref{higher} is $d=4$.

\section*{Formal statements and reproducibility}\label{repro}

\paragraph{The two characterizations.}
The file \path{Rigidity/Euclidean3.lean} contains the Lean declarations
\texttt{global\_iff\_torsos} and \texttt{global\_iff\_cover} in the
namespace \texttt{Rigidity.E3}. Both quantify over a finite simple graph
on $n$ labelled vertices. Their common left-hand side expresses generic global rigidity as follows.
\begin{center}
\texttt{$\forall$ p : Config n 3, AlgebraicGeneric p $\to$ Global G 2 p}.
\end{center}
Here $3$ is the dimension and $2$ is the exponent in the sum of powers
of absolute coordinate differences. Only $p$ is required to be generic.
Every real placement with the same squared edge lengths must be the
image of $p$ under a Euclidean isometry.

For $n\ge5$ the right-hand sides are the torso and cover conditions of
Theorems~\ref{tor} and~\ref{covergeneral}, respectively. In the latter
declaration the exclusion of $K_{5,5}$ is part of the right-hand side,
and every block has at least five vertices. For $n\le4$ both tests reduce
to completeness. The file \path{CheckEuclidean3.lean} restates the two
equivalences for $n\ge5$ and checks them against the proofs.

\paragraph{Scope of the proofs.}
The proofs of the two characterizations use results on local rigidity.
These too are proved in Lean. In particular, the formalization includes a proof of Theorem~4.4 of Jackson and
Tanigawa~\cite{JT} in \texttt{Bad.jt44}. The declarations \texttt{jt12} and
\texttt{jt11} then give their independence test and maximality theorem (Theorems~1.2 and~1.1 of \cite{JT}).

In Section~\ref{algorithm}, the decision tree \texttt{Queries.Fast.solve}
retests at most six edges after each elimination. The Lean theorem
\texttt{quadratic\_queries} proves that the tree decides generic global
rigidity with the rank oracle and uses at most $1+\binom n2+n(n+6)$
queries on every branch. The theorem \texttt{quadratic\_algorithm}
gives the same result with the verified rank procedure in place of the
oracle. The extension of Theorem~\ref{sum} to higher dimensions and
the results of Section~\ref{outlook} are proved on paper.
For the bit complexity of a single query we rely on
\cite[Theorem~3.2]{DBT}.

\Needspace{8\baselineskip}
\paragraph{Reproducing the checks.}
The Lean proofs and Python scripts are available at
\begin{center}\url{https://github.com/tomo0608/generic-global-rigidity-3d}\end{center}
The file \href{https://github.com/tomo0608/generic-global-rigidity-3d/blob/84601d0662a757d2f26639485e97550657971f54/PROOF_MAP.md}{\texttt{PROOF\_MAP.md}} at commit \texttt{84601d0} links the results to their proofs.
The project uses Lean 4.19.0 and mathlib at the following revision.
\begin{center}\small \texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}\end{center}

The numerical examples and the general theorems have separate checks.
From the repository root at commit \texttt{84601d0}, run \texttt{python3 checks/check\_torso.py}
to check the ranks of the rings in Figure~\ref{fig:rings} for $k=4,6$
and the deletion ranks in Figure~\ref{fig:eliminate}.
To check connectivity and redundant rigidity in Figure~\ref{fig:flexible}, together with the degrees and ranks used in the elimination in (b), run \texttt{python3 checks/check\_core.py}.
The latter script also checks the rank of $H$ and the rank increases on adding pairs used to determine $s_v$, $D_v$ and $B_v$.
Both scripts evaluate the rigidity matrix at integer coordinates and
reduce modulo the prime $1000003$. A minor nonzero modulo this prime
comes from an integer determinant that is nonzero at this placement.
The determinant polynomial therefore does not vanish at a generic
placement. This certifies a lower bound only. The upper bounds are
given in Section~\ref{intro}.

To verify the Lean proofs, install Git, Python 3.9 or later and the Lean
toolchain manager, then run \texttt{python3 verify.py} from the repository root at commit \texttt{84601d0}.
The script checks the input hashes, builds the library, checks the
statements and compares the axiom audit with \path{euclidean3-audit.log}.
The audit covers the safe declarations in 500 Euclidean modules,
including private helpers. For each of the two equivalences it reports
only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The SHA-256 digest of \path{PROOF-SHA256SUMS} identifies the proof inputs.
\begin{center}\footnotesize\ttfamily
d9cd8f1ebd5c55e3ef14c76e7a714544e0d6d9e299ff322e54b7c627b61be453
\end{center}

\Needspace{15\baselineskip}
\section*{Use of artificial intelligence}
The author posed the research questions and directed the investigation. The author questioned proposed arguments, identified gaps in the exposition, and requested further work on counterexamples and higher-dimensional extensions. The author assessed which results to include and repeatedly called for revisions to the proofs, notation, figures, and organization of the paper.

OpenAI's \mbox{GPT-6.3 Astra}, used through Codex, developed the proofs, constructed examples and counterexamples, helped formulate Conjecture~\ref{higher}, and wrote the Lean formalizations and Python verification scripts. It assisted with the literature search and drafted and revised both language versions in response to the author's comments. Separate Codex agents and Anthropic's Claude reviewed the mathematics and exposition.

The author checked that the definitions in the main theorems agree with their Lean counterparts and examined the overall structure of the proofs. The author has not independently verified every proof step.

\clearpage
\newcommand{\compactrefs}{}

\end{document}